\documentclass[11pt]{article}
\newcommand{\LeanReleaseURL}{https://github.com/cdslabamotong/ultrametric-potentials-lean/releases/tag/v0.32.0}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1in]{geometry}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,array,booktabs,titlesec,tikz}
\usepackage[hidelinks,pdfencoding=auto,psdextra]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={Simultaneous Lipschitz Extension of Ultrametric Potentials in the Euclidean Plane with an Application to Steiner Ratio},
  pdfauthor={Guangmo (Amo) Tong},
  pdfsubject={Draft 22 for independent review. Simultaneous extension, the exact square mixture, the planar Steiner ratio and polygon comparison in Lean.},
  pdfkeywords={ultrametric, Lipschitz extension, Steiner ratio, Gilbert-Pollak inequality, CAT(0), polygon comparison, square mixture, planar stress, Lean 4}
}

\title{Simultaneous Lipschitz Extension of Ultrametric Potentials\\in the Euclidean Plane with an Application to Steiner Ratio}
\author{Guangmo (Amo) Tong}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \newpage%
  \begingroup\centering
    {\fontsize{16.5}{20}\selectfont\@title\par}%
    \vskip .85em%
    {\small\@author\par}%
  \endgroup
  \vskip .85em}
\makeatother

\titleformat{\section}{\Large\bfseries}{\thesection}{.8em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{8pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt}{4pt}
\theoremstyle{definition}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{remark}[thm]{Remark}
\newtheorem{insThm}{Theorem}[subsection]
\newtheorem{insLem}[insThm]{Lemma}
\numberwithin{equation}{section}
\newcommand{\lead}[1]{\textbf{#1.}\enspace}
\newcommand{\fig}[3]{%
  \par\noindent\begin{minipage}{\linewidth}
    \centering\includegraphics[width=#2\linewidth]{#1.pdf}\par\vspace{3pt}
    \raggedright\small\refstepcounter{figure}\textbf{Figure \thefigure.}\enspace #3\par
  \end{minipage}\par}
\DeclareMathOperator{\Lip}{Lip}
\newcommand{\cat}{\ensuremath{\operatorname{CAT}(0)}}
\newcommand{\R}{\mathbb R}
\newcommand{\Ct}{\mathcal C_t}
\newcommand{\Pa}{\mathcal P}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\one}{\mathbf 1}
\begin{document}
\pdfbookmark[0]{Simultaneous Lipschitz Extension of Ultrametric Potentials in the Euclidean Plane with an Application to Steiner Ratio}{title}
\maketitle
\setlength{\parskip}{2.65pt plus .4pt minus .3pt}
\setlength{\abovedisplayskip}{5.5pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{5.5pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{3pt}
\begingroup
\linespread{1}\selectfont
{\small\lead{Abstract} Recent work on the Gilbert--Pollak conjecture establishes a sharp Lipschitz bound of $2/\sqrt{3}$ for group potentials on the union of all minimum spanning trees of a finite planar configuration. We prove that the signed cut potentials associated with the bottleneck ultrametric admit a simultaneous extension to the entire Euclidean plane with the same sharp constant. The extension is realized by a single probability-valued map, determined by the original configuration, that interpolates affinely on every eligible edge. The common coordinates preserve linear inequalities among potentials and apply simultaneously to all cuts, colorings, and competing networks. Our proof combines a cluster-partition norm, geometric optimization on intrinsic polygonal disks, and an extension theorem for compact \cat{} targets. We recover the sharp planar Steiner ratio of $\sqrt{3}/2$. Under Wolenski's vertex-distance hypotheses, a single nonexpanding map gives the pointwise comparisons he conjectured for planar polygons. The extension theorem and both applications are formalized in Lean~4.\par}

\titlespacing*{\section}{0pt}{7pt}{4pt}
\section{Introduction}\label{sec:intro}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{8pt}
By how much can extra junctions shorten a tree connecting given sites? We assign potentials to groups of sites and seek inequalities that hold wherever the junctions lie.

Let $I=\{1,\ldots,n\}$, $n\ge2$, and let $P=(p_i)_{i\in I}$ be distinct points of $\R^2$. The \emph{bottleneck distance} and the signed potential of a nonempty proper cut $D\subset I$ are
\begin{equation}\label{eq:b}
 b_{ij}=\min_{i=i_0,\ldots,i_m=j}\max_{1\le k\le m}|p_{i_k}-p_{i_{k-1}}|,
 \qquad
 f_D(i)=\begin{cases}
  \tfrac12\min_{j\notin D} b_{ij} & i\in D,\\
  -\tfrac12\min_{j\in D} b_{ij} & i\notin D .
 \end{cases}
\end{equation}
Set $b_{ii}=0$. Concatenation gives the ultrametric inequality. Call $[p_i,p_j]$ \emph{eligible} if $i\ne j$ and $|p_i-p_j|=b_{ij}$. An edge is eligible exactly when it belongs to some minimum spanning tree (MST) \cite{GR,RR}. Thus the prescribed segments form the union of all MSTs, including all ties (Section~\ref{sec:plane}). Let $\Delta_I$ be the probability simplex with vertices $e_i$.
\begin{thm}[Simultaneous extension]\label{thm:main}
There is a continuous map $\phi\colon\R^2\to\Delta_I$ with $\phi(p_i)=e_i$ such that, on every eligible segment,
\[
 \phi((1-t)p_i+tp_j)=(1-t)e_i+te_j \qquad (0\le t\le1).
\]
For the same map $\phi$ and every cut $D$ one has
\begin{equation}\label{eq:main}
 F_D(x)=\sum_i f_D(i)\phi_i(x),\qquad
 |F_D(x)-F_D(y)|\le K|x-y|,\qquad K=\frac{2}{\sqrt3}.
\end{equation}
\end{thm}
\small
\begin{remark}[Sharpness and compatibility]\label{rem:sharp}
On a unit equilateral triangle, $F_{\{i\}}$ drops from $1/2$ at $p_i$ to $-1/2$ at the opposite midpoint. Their distance is $\sqrt3/2$, so equality holds in~\eqref{eq:main}. If $\sum_D a_D f_D(i)\le c$ at every site, averaging with weights $\phi_i(x)$ gives $\sum_D a_D F_D(x)\le c$ everywhere.
\end{remark}
\begin{remark}[Significance of Theorem~\ref{thm:main} and its proof]\label{rem:significance}
\leavevmode
\begin{list}{\arabic{enumi}.}{%
  \usecounter{enumi}\setlength{\leftmargin}{2em}\setlength{\labelwidth}{1.5em}%
  \setlength{\topsep}{2pt}\setlength{\partopsep}{0pt}%
  \setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}}
\item \lead{One extension for all cuts} McShane's formula~\cite{McShane} preserves Lipschitz constants. Separate extensions can break linear identities among cuts (Section~\ref{sec:operator}). The common weights in~\eqref{eq:main} define a positive linear extension operator that preserves these identities, as in random projections~\cite{AP,BDS}.

\item \lead{A sharp bound for cut potentials} With affine interpolation on every MST edge, the optimal uniform constant for cut potentials is $2/\sqrt3$. Extending all $1$-Lipschitz data on $(I,b)$ with the same interpolation requires a constant of at least $\sqrt2$ (Proposition~\ref{prop:transport}).

\item \lead{Planar Steiner trees} The common weights preserve the junction inequalities~\eqref{eq:branch} in every tree. This gives the exact worst-case approximation factor $2/\sqrt3$ for the MST heuristic (Theorem~\ref{thm:ratio}). Arora's polynomial-time scheme~\cite{Arora} allows extra junctions and achieves $1+\varepsilon$ for any fixed $\varepsilon>0$.

\item \lead{Polygon comparison} Wolenski~\cite[Conjectures~1.2 and~3.31]{Wol} asks for a point in a second polygon that controls distances to three designated vertices. Under the hypotheses of Section~\ref{sec:unordered}, Lemma~\ref{lem:extend} gives one $1$-Lipschitz map on the whole polygon that realizes all vertex assignments in any boundary order. The Lean proof of Corollary~\ref{cor:polygon} uses intrinsic path distances (page~\pageref{sec:leanwolenski}).
\end{list}
\end{remark}

\endgroup
\subsection{Origins of the extension problem}\label{sec:related}
Let $M(P)$ be the length of an MST and $S(P)$ the infimum of lengths of connected segment networks through $P$, allowing extra vertices. Gilbert and Pollak \cite{GP} asked how small $S(P)/M(P)$ can be. The equilateral triangle gives $\sqrt3/2$. Du and Hwang \cite{DH} proposed a proof of the matching lower bound using characteristic areas. Ivanov and Tuzhilin \cite{IT} identified a gap in that argument. Recent manuscripts on the conjecture \cite{Bar,project,He,Hen,Ke,Zeng} suggest two useful ideas for the extension problem. One is to keep the original hierarchy when cutting a network. The other is to use common interpolation coefficients for many potentials.

\lead{Marks on eligible edges} When a tree is cut at a point other than a terminal, computing a new MST on each piece can lose part of the original cost. Jialin He \cite[eqs.~(3)--(5), Theorem~2.3]{He} retains the bottleneck hierarchy of the original sites. For a mark $z$ inside an eligible edge $uv$, the two paths up the hierarchy start on the branches of $u$ and $v$ at heights $|u-z|$ and $|v-z|$. Ilia Bardamov \cite[Theorem~2.1 and eq.~(2.2)]{Bar} gives an equivalent construction on the original sites. The links from an auxiliary vertex to $u$ and $v$ have precisely those weights. As Bardamov observes, at each height the links reach precisely the components that the paths meet.

The triangle in Remark~\ref{rem:sharp} illustrates the point. He and Bardamov both consider a vertex of the unit equilateral triangle and the midpoint of the opposite side as two marks. The MST of the marks has length $\sqrt3/2$, so multiplying its length by $\sqrt3/2$ gives only $3/4$. Their marked cost is one. Their inequalities thus recover the exact distance $\sqrt3/2$.

\lead{Group potentials} The immediate starting point for Theorem~\ref{thm:main} is the Gilbert--Pollak formal proof project \cite{project}. Its equation~(4) assigns a potential $p_B$ to each group $B$ of labels. We use that definition in~\eqref{eq:charge}. For a nonempty proper group $B$ on the full set of sites, the signed data in~\eqref{eq:b} are the same potentials up to an additive constant. In our notation,
\[
 p_B(i)-p_B(j)=f_B(i)-f_B(j).
\]
Indeed, in the sum over clusters at each height, subtracting the values at $i$ and $j$ cancels every term except the contributions of their own clusters (Section~\ref{sec:app}). Thus the normalization in~\eqref{eq:b} preserves the increments used in a tree sum.

On the graph of tight edges (the eligible segments for our original sites), the project proves the sharp $2/\sqrt3$ estimate between any two points \cite[Proposition~5.3]{project} and the following rule for disjoint groups \cite[Lemma~4.1]{project}.
\[
 p_{B_1\cup B_2}(x)\ge p_{B_1}(x)+p_{B_2}(x).
\]
After reducing a putative counterexample to three support sites, the project uses the \emph{same barycentric coordinates} for every group on the resulting triangle, including groups with labels no longer placed \cite[Section~10.1]{project}. This preserves the displayed inequality at a junction anywhere inside the triangle. We adopt its summation over a rooted tree \cite[Section~10.2, eq.~(21)]{project} in~\eqref{eq:network}. Both choices of contacts in~\eqref{eq:mark} are allowed by \cite[eq.~(6)]{project}.

\clearpage
\begingroup
\linespread{1}\selectfont
\lead{Keeping the original sites} Can we keep all $n$ sites and find common coefficients throughout the plane before choosing any network? The chord bound controls each scalar potential on the prescribed edges. Extending these functions separately can destroy even a linear identity among three of them (Section~\ref{sec:operator}). The common coordinates of Theorem~\ref{thm:main} preserve all these identities. They also prescribe the values on every edge that can occur in an MST, including every tie.

\lead{Using intrinsic disks and barycentric coordinates} Adam Henriksson \cite[Theorem~2]{Hen} computes bottleneck distances using every vertex of a polygonal disk before restricting to marked vertices. We likewise keep the full label set when cutting a disk. Section~\ref{sec:limits} adapts his treatment of collapsed faces. Yisi Ke \cite[Proposition~1.3, Lemma~4.2 and Appendices~A and C]{Ke} also treats continuity and degeneration on abstract disks. Ke's shortcut through a repeated face gives our stability estimate in Section~\ref{sec:limits}. Ke's Proposition~4.4 includes all edges of all color MSTs in one disk triangulation. Section~\ref{sec:plane} uses the planar version of this idea to keep every tie.

On the triangular lattice, de Wet \cite{Wet} proved the ratio bound for sets connected by unit steps. Bardamov \cite[eq.~(6.1)]{Bar} controls half the total absolute change of the barycentric coordinates on that lattice. Ke \cite[Lemma~5.1]{Ke} controls the sum of their positive increments on equilateral disks. The two quantities agree because the coordinates sum to one. When all off-diagonal distances equal $d$, our norm in Section~\ref{sec:norm} is exactly $d$ times this quantity. Proposition~\ref{prop:norm} handles all scales at once by maximizing over partitions into clusters.

\lead{What is fixed in advance} Ji Zeng \cite[proof guide, Sections~2--7]{Zeng} constructs a disk from a given tree and uses a common shift to round slopes and select a connected graph. Here only the sites are given. Ke's colored disk inequality \cite[Theorem~5.2]{Ke} bounds the cost of connecting colors. In Corollary~\ref{cor:colors} one map supplies the potentials for every coloring by summing coordinates.

The operator in Section~\ref{sec:operator} extends data by averaging, as in the random projections of Ambrosio and Puglisi \cite{AP} and Bru\`e, Di Marino and Stra \cite{BDS}. The class of data matters. With the prescribed traces, extending all real $1$-Lipschitz data for $b$ requires a uniform constant at least $\sqrt2$, even on three sites (Proposition~\ref{prop:transport}).

\subsection{The Steiner ratio and sharper bounds}\label{sec:refinements}
Theorem~\ref{thm:ratio} recovers $S\ge qM$, where $S=S(P)$, $M=M(P)$ and $q=\sqrt3/2$. For the MST edge lengths $\ell_1\ge\cdots\ge\ell_{n-1}$, put $\rho=\ell_{n-1}$ and $A=\sum_j(-1)^{j-1}\ell_j$. The list is independent of the MST by Section~\ref{sec:ratio}. Ke \cite[Theorems~B and E.1]{Ke} gives the first bound below and a colored version. The second appears in version~2 of the formal proof project \cite[Theorem~E]{even}.
\[
  4S^2\ge3M^2+A^2\quad(n\ge2),\qquad
  4S^2\ge4B_*^2+\rho^2\ge3M^2+\rho^2\quad(n\text{ even}).
\]
For $n=2$ set $B_*=q\rho$. Otherwise sum over nonsingleton clusters $C$ of height $h_C$ with $m_C$ children (Section~\ref{sec:norm}). Then $B_*=\max\sum_C(m_C-1)\tau_C$, subject to
\[
 \tau_C\ge qh_C,\qquad \tau_C=qh_C\ \ (m_C\ge3),\qquad
 \frac{\tau_C^2}{h_C^2}+\frac{\tau_H^2}{4h_H^2-h_C^2}\le1\quad (C\subsetneq H).
\]
For the unit square both refinements give $S\ge\sqrt7$. The junction term in~\eqref{eq:slack} vanishes, but the explicit map in Proposition~\ref{prop:square} has Lipschitz constant $\sqrt5/2$. Using this constant in the tree sum gives $S\ge6/\sqrt5>\sqrt7$ (Corollary~\ref{cor:square}). On six collinear sites the alternating sum gives the stronger bound for gaps $(2,2,4,4,4)$ and the optimized prices for $(2,3,3,4,4)$ \cite[p.~3]{Ke}.

He \cite[Theorem~1.2]{He} and Ke \cite[Theorem~C]{Ke} characterize equality in $S\ge qM$ by the existence of an MST whose edges can be paired into sides of equilateral triangles. He also describes how every minimizing tree decomposes at equality.

\clearpage
\endgroup
\subsection{Proof strategy and dependencies}\label{sec:strategy}
Triangulating the regions between eligible edges can introduce diagonals on which independently constructed maps disagree. We seek disks that split along a diagonal with prescribed values, then transfer their maps to the original disk.

\lead{Why one disk may not suffice} In the unit square the bottleneck distance between any two distinct sites is one. Neither diagonal is eligible. In a unit rhombus with angles $60^\circ$ and $120^\circ$, the short diagonal has length one, so we can split the rhombus into two equilateral triangles. But its long diagonal exceeds the corresponding distance in the square. Interchanging the roles of the diagonals gives a second rhombus. Their \emph{squared} diagonal lengths satisfy
\[
  \tfrac12(1,3)+\tfrac12(3,1)=(2,2).
\]
The average preserves both squared lengths. Section~\ref{sec:square} computes the resulting map.

\lead{Finding disks that split} Section~\ref{sec:norm} expresses all cut estimates as one norm bound. Section~\ref{sec:disk} passes to intrinsic disks and proves this bound for tight triangles. A pair of corners is tight when its intrinsic distance equals the bottleneck distance of its labels. Section~\ref{sec:min} minimizes positive weighted sums of squared corner distances. After treating collapsed faces, the stress argument forces a tight diagonal in each selected positive minimum with at least four corners. The two inductive maps agree on that diagonal and hence glue.

\lead{Returning to the original disk} Section~\ref{sec:domination} uses convex separation to obtain a single weighted average controlling every squared corner distance. This makes the assignment of each corner to its copies in the weighted product of disks nonexpanding. The product is \cat{}, a property the simplex with the cut norm can lack. Lemma~\ref{lem:extend} extends the assignment to the entire disk. Averaging the resulting probability vectors preserves the sharp bound by Cauchy--Schwarz. The same lemma independently gives the polygon comparison in Corollary~\ref{cor:polygon}.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\definecolor{ink}{HTML}{173750}
\definecolor{sea}{HTML}{086766}
\definecolor{water}{HTML}{E8F3F3}
\tikzset{pfnode/.style={align=center,inner sep=0pt,minimum width=4.75cm,minimum height=1.06cm,draw=ink!46,fill=ink!3,text=ink,font=\small},
result/.style={pfnode,draw=sea!64,fill=water,text=sea},
flow/.style={->,>=stealth,thick,draw=ink!80,shorten >=1.5pt,shorten <=1.5pt}}
\node[pfnode] (cut) at (0,0) {\textbf{Sections \ref{sec:norm}--\ref{sec:disk}}\\Cut norm and triangles};
\node[pfnode] (min) at (5.53,0) {\textbf{Section \ref{sec:min}}\\Maps on minimizing disks};
\node[pfnode] (ext) at (11.06,0) {\textbf{Section \ref{sec:ext}}\\Intrinsic extension lemma};
\node[result] (disk) at (11.06,-1.83) {\textbf{Sections \ref{sec:domination}--\ref{sec:product}}\\Disks, Theorem~\ref{thm:disk}};
\node[result] (plane) at (5.53,-1.83) {\textbf{Section \ref{sec:plane}}\\Plane, Theorem~\ref{thm:main}};
\node[result] (ratio) at (0,-1.83) {\textbf{Section \ref{sec:app}}\\Steiner ratio, Theorem~\ref{thm:ratio}};
\draw[flow] (cut) -- (min);
\draw[flow] (min.south) -- ++(0,-.38) -| ([xshift=-1.24cm]disk.north);
\draw[flow] ([xshift=1.24cm]ext.south) -- ([xshift=1.24cm]disk.north);
\draw[flow] (disk) -- (plane);
\draw[flow] (plane) -- (ratio);
\end{tikzpicture}
\end{center}

\lead{From disks to networks} For noncollinear sites Section~\ref{sec:plane} cuts a triangulation of the convex hull along the eligible edges. The disk maps agree on each cut. Projection extends the glued map to the plane. Collinear sites require only interpolation and projection. Section~\ref{sec:app} then sums the potential increments along a competing tree. The common coordinates preserve the junction inequalities, giving $M(P)\le K L$ for every competing length $L$.

\subsection{AI Disclosure Statement}\label{sec:aidisclosure}
The results in this paper were discovered by OpenAI's Codex during the process where we sought to develop geometric properties of the Steiner tree. OpenAI's ChatGPT and Codex were used extensively to develop and test mathematical arguments, search and compare the literature, draft and revise the text, and write, debug and check Lean~4 proofs~\cite{TongLean}. Appendix~\ref{sec:verification} records the formal statements and checks. Independent review is still needed to assess how closely these statements capture the intended mathematics and how the results compare with prior work.

\clearpage
\section{A norm from the hierarchy of clusters}\label{sec:norm}
For now $b$ is any positive ultrametric on $I$. At height $t$ use the equivalence classes of $b_{ij}\le t$. All distinct classes that occur form a rooted tree under inclusion, with root $I$ and leaves $\{i\}$. Each cluster $C$ has height $h(C)=\max_{i,j\in C} b_{ij}$. Its parent $C^+$ is its smallest strict supercluster, when it exists.

Write $z(C)=\sum_{i\in C}z_i$ for $z\in\R^I$. On the hyperplane $z(I)=0$ define
\[
 N_b(z)=\max_{\varnothing\ne D\subsetneq I}\left|\sum_i f_D(i)z_i\right|.
\]
The following formula will both control compactness and allow extra unplaced labels.
\begin{prop}[Cluster partitions]\label{prop:norm}
If $\Pa$ ranges over partitions of $I$ into proper clusters, then
\begin{equation}\label{eq:cluster}
 N_b(z)=\tfrac12\max_{\Pa}\ \sum_{C\in\Pa} h(C^+)\,|z(C)|.
\end{equation}
\end{prop}
\begin{proof}
For a cut, take its maximal monochromatic clusters. A label outside a cluster $C$ is equidistant from all its members, by ultrametricity. The least such distance is $h(C^+)$, the first height at which a new label joins $C$. Each parent meets both sides, so this is also the distance to the opposite side. Summing by blocks and taking absolute values gives the upper bound.

Conversely fix any partition $\Pa$. If all block sums vanish, its score is zero. Otherwise both signs occur because $z(I)=0$. Take $D$ to be the union of the blocks of nonnegative sum. For each block $C$ all opposite labels lie outside it. Hence $f_D$ is constant there with magnitude at least $h(C^+)/2$. Its sign agrees with every nonzero block sum. Summing proves the lower bound for this partition.
\end{proof}
\fig{clusters}{.91}{The sites at $0,1,5,7$ have merging heights $1,2,4$. For the cut $\{1,3,4\}$ the maximal monochromatic blocks are $\{1\},\{2\},\{3,4\}$. Their weights before division by two are $1,1,4$.}
\lead{Consequences} The singleton partition gives $N_b(z)\ge \tfrac12(\min_{i\ne j} b_{ij})\norm{z}_1$. Thus $N_b$ is a norm on the zero-sum space. If every off-diagonal distance is $d$, then $N_b(z)=d\norm{z}_1/2$. In general, \eqref{eq:main} says precisely that $\phi$ is $K$-Lipschitz for the distance $N_b(\phi(x)-\phi(y))$.

\begin{cor}\label{cor:compat}
If $g\colon I\to\R$ satisfies $g(i)\ne g(j)\Rightarrow 2\max(|g(i)|,|g(j)|)\le b_{ij}$, then $|\sum_i g(i)z_i|\le N_b(z)$ for $z(I)=0$.
\end{cor}
\begin{proof}
Constants cancel. Otherwise partition into maximal clusters on which $g$ is constant. Each parent contains a different value, so the magnitude on a block $C$ is at most $h(C^+)/2$. Apply \eqref{eq:cluster}.
\end{proof}

\clearpage
\subsection{A positive linear extension and the transport metric}\label{sec:operator}
Fix $P$ and choose any $\phi$ as in Theorem~\ref{thm:main}. For data $g=(g_i)$ with values in a real normed space $E$, put
\begin{equation}\label{eq:operator}
 (T_\phi g)(x)=\sum_i\phi_i(x)g_i.
\end{equation}
This linear operator fixes the data at the sites and preserves constants and convex constraints. For real data it is positive. If $g=c\one+\sum_D a_D f_D$, then
$\Lip(T_\phi g)\le K\sum_D|a_D|$. In particular, the same bound $K$ works on the absolutely convex hull of the signed cuts modulo constants.

\lead{Why separate extensions can fail} Place a unit equilateral triangle at $(0,0)$, $(1,0)$ and $(1/2,\sqrt3/2)$. On its boundary the three singleton potentials sum to $-1/2$ and are $K$-Lipschitz by Section~\ref{sec:triangle}. Assign all three the value zero at $(-1,0)$. This respects each bound since the boundary values have magnitude at most $1/2$ and the new point is at distance at least one. McShane's formula extends each scalar function. Common probability coordinates would force their sum to be $-1/2$ everywhere.

\begin{cor}[Data of bounded diameter]\label{cor:diam}
Let $d=\min_{i\ne j}|p_i-p_j|$. If $\norm{g_i-g_j}\le d$ for all $i,j$, then $T_\phi g$ is $K$-Lipschitz, for any real normed target $E$.
\end{cor}
\begin{proof}
Write $z=\phi(x)-\phi(y)$ and $s=\sum_i z_i^+=\sum_i z_i^-=\norm{z}_1/2$. If $s=0$ the claim is immediate. Otherwise
\[
 \sum_i z_i g_i=\frac1s\sum_{i,j}z_i^+z_j^-(g_i-g_j).
\]
Its norm is at most $ds$. Every chain joining distinct sites has a step of length at least $d$. Thus the singleton partition in~\eqref{eq:cluster} gives $ds\le N_b(z)\le K|x-y|$.
\end{proof}

\lead{Comparison with random projections} Probability-valued extensions of point masses arise in the theory of linear extension operators \cite{AP,BDS}. For $\mu,\nu\in\Delta_I$, let $\Pi(\mu,\nu)$ consist of the nonnegative matrices with row sums $\mu$ and column sums $\nu$. This set contains $\mu\nu^\top$ and is compact, since it is closed and $0\le\pi_{ij}\le\mu_i$. The minimum in the Wasserstein distance
\[
 W_{1,b}(\mu,\nu)=\min_{\pi\in\Pi(\mu,\nu)}\sum_{i,j} b_{ij}\pi_{ij}
\]
is therefore attained. For any $1$-Lipschitz datum $g$ on $(I,b)$ and any $\pi\in\Pi(\mu,\nu)$,
\[
 \left|\sum_i g_i(\mu_i-\nu_i)\right|
 =\left|\sum_{i,j}(g_i-g_j)\pi_{ij}\right|
 \le\sum_{i,j}b_{ij}\pi_{ij}.
\]
Thus a $C$-Lipschitz map $\phi$ for $W_{1,b}$ makes $T_\phi g$ $C$-Lipschitz for every such $g$. Each signed cut is $1$-Lipschitz for $b$. Maximizing over cuts and minimizing over couplings gives
\[
 N_b(\mu-\nu)\le W_{1,b}(\mu,\nu).
\]

\lead{When the distances agree} Suppose $b_{ij}=d$ for $i\ne j$. Put $z=\mu-\nu$ and $s=\norm{z}_1/2$. Leave $\min(\mu_i,\nu_i)$ at each $i$. If $s>0$, send $z_i^+z_j^-/s$ from $i$ to $j$. The row and column sums of the transferred mass are $z_i^+$ and $z_j^-$, respectively, and its diagonal is zero. The cost is $ds=N_b(z)$ by~\eqref{eq:cluster}, so equality holds. If $s=0$, both distances vanish. For transport on general metric trees see \cite{MV}.

\clearpage
\phantomsection\label{sec:threegap}
\pdfbookmark[3]{Prescribed traces and the exact separation}{three-gap}
\subsection*{Prescribed traces and the exact separation}
\begin{prop}[Obstruction with prescribed traces]\label{prop:transport}
Let $C\ge0$. Suppose that for every configuration, each real $1$-Lipschitz datum on $(I,b)$ admits a $C$-Lipschitz extension $G$ with the prescribed affine traces. Then $C\ge\sqrt2$. The same conclusion holds if every configuration admits a $C$-Lipschitz map $\phi\colon\R^2\to(\Delta_I,W_{1,b})$ extending $p_i\mapsto e_i$ and affine on every eligible segment.
\end{prop}
\begin{proof}
Take three sites $w,v,u$ with $|w-v|=a$ and $|u-w|=|u-v|=1$, where $0<a<1$. Every chain from $u$ to $v$ or $w$ has a step of length one, and the shortest side has length $a$. Thus $b$ agrees with the three side lengths and all pairs are eligible. Put $z=(1-a)v+au$ and take the $1$-Lipschitz datum $g_i=b_{wi}$. The trace condition and the cosine law give
\[
 G(z)-G(w)=(1-a)a+a=a(2-a),\qquad
 |w-z|^2=(1-a)a^2+a-a(1-a)=a^2(2-a).
\]
In the probability simplex the same trace forces
\[
 \mu=\phi(w)=e_w,\qquad \nu=\phi(z)=(1-a)e_v+ae_u.
\]
All mass starts at $w$, so the only coupling sends $1-a$ to $v$ and $a$ to $u$. Hence $W_{1,b}(\mu,\nu)=a(2-a)$. Both Lipschitz quotients equal $\sqrt{2-a}$. Letting $a$ decrease to zero proves the claim.
\end{proof}

\begin{center}
\begin{tikzpicture}[font=\small]
\definecolor{edge}{HTML}{173750}
\definecolor{sea}{HTML}{086766}
\definecolor{rust}{HTML}{AE4818}
\definecolor{water}{HTML}{E2F1EF}
\begin{scope}[x=5.9cm,y=5.9cm]
\coordinate (V) at (0,0);
\coordinate (Z) at (.5,0);
\coordinate (U) at (1,0);
\coordinate (W) at (.125,{sqrt(15)/8});
\draw[edge,thick,fill=water] (V)--(W) node[midway,left=2pt] {$\tfrac12$}
 --(U) node[midway,above right=0pt] {$1$}--cycle;
\draw[rust,thick,dashed] (W)--(Z);
\fill[edge] (V) circle (1.8pt) node[below=2pt] {$v$};
\fill[edge] (U) circle (1.8pt) node[below=2pt] {$u$};
\fill[edge] (W) circle (1.8pt) node[above=1pt] {$w$};
\fill[rust] (Z) circle (2.1pt) node[below=2pt] {$z$};
\node[edge,below=2pt] at (.25,0) {$\tfrac12$};
\node[edge,below=2pt] at (.75,0) {$\tfrac12$};
\end{scope}
\begin{scope}[shift={(8.2cm,0cm)},x=5.45cm,y=3.1cm]
\draw[edge!40,thin] (0,1)--(1,1)--(1,0);
\draw[edge,->] (0,0)--(1.1,0) node[right] {$a$};
\draw[edge,->] (0,0)--(0,1.15);
\node[edge,below left=1pt] at (0,0) {$0$};
\node[edge,left=1pt] at (0,1) {$1$};
\node[edge,below=2pt] at (1,0) {$1$};
\draw[edge!60,densely dotted] (.5,0) node[below=2pt,edge] {$\tfrac12$} --(.5,.75);
\fill[water] (0,0) .. controls ({1/3},{2/3}) and ({2/3},1) .. (1,1)
 .. controls ({2/3},{5/6}) and ({1/3},.5) .. cycle;
\draw[rust,line width=1pt] (0,0) .. controls ({1/3},{2/3}) and ({2/3},1) .. (1,1);
\draw[sea,line width=1pt] (0,0) .. controls ({1/3},.5) and ({2/3},{5/6}) .. (1,1);
\draw[edge,thin] (.5,.625)--(.5,.75);
\fill[rust] (.5,.75) circle (1.75pt);
\fill[sea] (.5,.625) circle (1.75pt);
\draw[edge,fill=white] (0,0) circle (1.45pt);
\draw[edge,fill=white] (1,1) circle (1.45pt);
\node[rust] at (.29,.84) {$W_{1,b}$};
\node[sea] at (.775,.56) {$N_b$};
\end{scope}
\end{tikzpicture}
\end{center}
\lead{Exact separation} For this pair the cut norm is strictly smaller whenever $0<a<1$.
\[
 \boxed{\displaystyle
 N_b(\mu-\nu)=\frac{a(3-a)}2,\qquad
 W_{1,b}(\mu,\nu)-N_b(\mu-\nu)=\frac{a(1-a)}2>0.}
\]
Indeed, the signed masses of $\mu-\nu$ at $w,v,u$ are $1,-(1-a),-a$. The only proper cluster with more than one site is $\{w,v\}$. Grouping $w$ and $v$ leaves masses $a$ and $-a$ on two blocks of parent height one, so this partition contributes $a$ in~\eqref{eq:cluster}. The singleton partition has parent heights $a,a,1$ and contributes
\[
 \tfrac12\bigl(a\cdot 1+a(1-a)+1\cdot a\bigr)=\tfrac12a(3-a)>a.
\]
These are the only two partitions. The cut $\{w\}$ attains the larger value, since its signed potential at $w,v,u$ is $a/2,-a/2,-1/2$, respectively.

At $a=1/2$ (left), the marked values on the right are $5/8$ and $3/4$, a gap of $1/8$. Both Lipschitz quotients in the proof equal $\sqrt{3/2}>2/\sqrt3$. Thus the prescribed traces rule out the cut constant for transport and for the full unit ball of real Lipschitz data.

\clearpage
\subsection{Simultaneous colorings of the sites}\label{sec:colors}
We can choose the coordinates before deciding which sites to identify. Let $c:I\to J$ be a surjection onto a finite set of at least two colors. For distinct colors $a,d$, set
\[
 w_{ad}=\min_{\substack{c(i)=a\\ c(j)=d}}|p_i-p_j|,\qquad w_{aa}=0.
\]
Let $\beta$ be the bottleneck distance obtained by taking the minimum, over color paths, of the largest edge weight $w$ on the path. Consecutive steps may use different representatives of their shared color. The minimum is attained since cycles can be erased. Positivity off the diagonal, symmetry and the ultrametric inequality follow from the positive intercolor distances, path reversal and concatenation.

\begin{cor}[One field for every coloring]\label{cor:colors}
Fix any field $\phi$ satisfying Theorem~\ref{thm:main}. For every coloring $c$ as above, define
\begin{equation}\label{eq:colors}
 \psi_a(x)=\sum_{i:\,c(i)=a}\phi_i(x)\qquad (a\in J).
\end{equation}
Then $\psi:\R^2\to\Delta_J$ is continuous, $\psi(p_i)=e_{c(i)}$, and
\[
 N_\beta(\psi(x)-\psi(y))\le K|x-y|.
\]
Whenever $|p_i-p_j|=\beta_{c(i)c(j)}$, the map $\psi$ interpolates affinely between the corresponding color vectors on $[p_i,p_j]$.
\end{cor}
\begin{proof}
In fact the conclusion holds for \emph{any} positive ultrametric $\beta$ on $J$ satisfying $\beta_{c(i)c(j)}\le |p_i-p_j|$ for all $i,j$. This includes the bottleneck just constructed. For every site chain the ultrametric inequality bounds the distance of the endpoint colors by the largest step, so
\begin{equation}\label{eq:colordom}
 \beta_{c(i)c(j)}\le b_{ij}\le |p_i-p_j|.
\end{equation}
The sum in~\eqref{eq:colors} gives continuity, nonnegativity, unit mass and the values at the sites. Equality between the extremes in~\eqref{eq:colordom} makes any distinct pair eligible. Summing the prescribed trace over each color gives the stated interpolation.

For a signed $\beta$-cut $f$ on $J$ put $g_i=f(c(i))$. If $g_i\ne g_j$, the signed-cut property proved in Section~\ref{sec:triangle} gives
\[
 2\max\{|g_i|,|g_j|\}\le\beta_{c(i)c(j)}\le b_{ij}.
\]
Apply Corollary~\ref{cor:compat} to $z=\phi(x)-\phi(y)$. Since $\sum_a f(a)\psi_a=T_\phi g$, taking the maximum over all color cuts proves the bound.
\end{proof}

\lead{Changing representatives} On the line, take the sites $0,1,9,10$ with colors $A,B,B,C$, respectively. The $A$--$B$ and $B$--$C$ steps both have weight one, although they use different $B$ sites. Thus $\beta_{AC}=1$ whereas $b_{0,10}=8$, writing the site coordinates as subscripts. A single representative of $B$ could not realize both unit steps.

\lead{Relation to colored networks} Ke \cite[Theorem~5.2]{Ke} studies the cost of connecting colors when identifications within a color are free. Here the conclusion concerns the interpolating functions themselves. In particular the same $\phi$ can be used for several incompatible partitions of the sites.

\clearpage
\section{The disk formulation}\label{sec:disk}
A \emph{flat polygonal disk} is a triangulated abstract polygon with all vertices on the boundary. Euclidean triangles are glued isometrically on shared edges. A \emph{positive} presentation has all face areas positive. Develop adjacent faces on opposite sides of each common edge. Different sheets may overlap. Write $d_X$ for the intrinsic distance and call each vertex occurrence a \emph{corner}, even at angle $\pi$.

For a positive presentation the triangle adjacency graph is a tree. Successive gluings along closed convex segments give a compact \cat{} disk \cite[Chap.~II.11]{BH}. Geodesics are unique, and local geodesics are geodesics. Development can only decrease distances, so a lifted straight segment realizes the distance between its ends. Away from the vertices the charts are Euclidean disks or half-disks. Thus a geodesic between vertices breaks only at intermediate vertices.

Fix a positive ultrametric $b$ on a label set $I$ with $|I|\ge2$. A labeling $\ell\colon V(X)\to I$ may reuse labels. Write $b_{uv}=b_{\ell(u),\ell(v)}$. The disk is \emph{admissible} if
\begin{equation}\label{eq:adm}
 d_X(u,v)\ge b_{uv}\qquad(u,v\in V(X)).
\end{equation}
Equality makes a pair \emph{tight}. A \emph{coordinate map} $X\to\Delta_I$ takes $u$ to $e_{\ell(u)}$ and is $K$-Lipschitz for $N_b$ and $d_X$.
\begin{thm}[Disk form]\label{thm:disk}
Every admissible presentation as in Section~\ref{sec:limits} admits a continuous coordinate map on its intrinsic metric quotient that interpolates affinely along every tight boundary side. This includes presentations with zero-area faces.
\end{thm}
\lead{Proof plan} Induct on corners for positive disks. Section~\ref{sec:min} constructs maps on selected minima. Section~\ref{sec:mix} uses their weighted product to solve the original problem. The reduction in Section~\ref{sec:limits} then gives the degenerate cases.

\subsection{The tight triangle estimate}\label{sec:triangle}
Every $f_D$ satisfies the hypothesis of Corollary~\ref{cor:compat}. For opposite signs this follows from the definition. On the same side, if one distance to the opposite side exceeds $b_{ij}$, ultrametricity makes both distances equal. Thus $|f_D(i)-f_D(j)|\le b_{ij}$, so linear interpolation works on segments.

Let $AB=a$ be a shortest side of a positive tight triangle. Ultrametricity gives $AC=BC=c\ge a$. Put $H^2=c^2-a^2/4$. Write $x,y,w$ for the three values of any scalar data satisfying the condition in Corollary~\ref{cor:compat}, in vertex order. Set $U=|x-y|$ and $V=|w-(x+y)/2|$. Then
\begin{equation}\label{eq:single}
 0\le U\le a,\qquad 2aV\le c(2a-U).
\end{equation}
If $x=y$, then $V\le c$. Otherwise $2\max(|x|,|y|)\le a$ and $2|w|\le c$, as $w$ differs from at least one base value. Hence
\[
 2V+U\le2|w|+|x+y|+|x-y|=2|w|+2\max(|x|,|y|)\le c+a .
\]
Now $c(2a-U)-a(c+a-U)=(c-a)(a-U)\ge0$, proving \eqref{eq:single}. With $q=U/a$ and $H^2\ge3c^2/4$, the squared gradient of the affine interpolant is bounded by
\[
 \frac{U^2}{a^2}+\frac{V^2}{H^2}\le q^2+\frac{(2-q)^2}{3}
 =\frac43\bigl(1-q(1-q)\bigr)\le\frac43 .
\]
Thus one barycentric map works for every cut, even those involving unplaced labels.

\clearpage
\section{Extending maps on a flat disk}\label{sec:ext}
\begin{lemma}[Intrinsic extension]\label{lem:extend}
Let $X$ be a positive flat polygonal disk and $Y$ a nonempty compact \cat{} space. Let $A\subseteq X$ contain every corner. Every $1$-Lipschitz map $g\colon A\to Y$ extends to a $1$-Lipschitz map $X\to Y$.
\end{lemma}
The set $A$ may be infinite. We first add a single point to finite data. The key is to compare two prescribed rays even when the geodesic joining their ends bends at a corner. We subdivide the comparison in the developed plane, keeping track of the slack at each intermediate point. Section~\ref{sec:complete} passes from finite data to the stated conclusion.

\lead{Role in the disk theorem} The target here will be a product of comparison disks. Its coordinates record positions in those disks. The probability vectors of Theorem~\ref{thm:disk} arise later, by averaging maps defined on the factors. This distinction matters because the norm $N_b$ need not give a \cat{} metric on the simplex. Reflex corners in the source also obstruct direct application of the usual curvature hypothesis in Kirszbraun's theorem \cite{LS,AKP}.

\subsection{Geodesic comparison and active rays}\label{sec:active}
Write $[p,q]_t$ for the point at fraction $t$ of the geodesic from $p$ to $q$, with $0\le t\le1$. In either space we use the quadratic \cat{} inequality
\begin{equation}\label{eq:cn}
 d(z,[p,q]_t)^2\le (1-t)d(z,p)^2+t d(z,q)^2-t(1-t)d(p,q)^2 .
\end{equation}
Take the third point to be $[z,p]_t$ and the segment to be $[z,q]$. Bound the resulting term $d([z,p]_t,q)^2$ by a second application of \eqref{eq:cn}. The radial terms cancel, giving
\[
 d([z,p]_t,[z,q]_t)\le t\,d(p,q).
\] In particular, a strict comparison between two rays at a common positive fraction persists, after rescaling, at all smaller positive fractions.

Let $D\colon X\to\R^2$ denote development and $C$ the set of corners. Call $pq$ \emph{straight} if $|D(p)-D(q)|=d_X(p,q)$. Equality forces affine development of the geodesic by the Euclidean triangle inequality. If $pq$ fails to be straight, some corner lies strictly between $p$ and $q$. Indeed, in the absence of such a corner the open geodesic develops locally as a Euclidean straight segment of constant speed. Its direction is constant on the connected parameter interval. This uses the half-disk charts at boundary points too.

\lead{The one-point problem} For now suppose $A$ is finite and nonempty. Fix any $x\in X\setminus A$, possibly on the boundary. Compactness of $Y$ gives a minimizer $y$ for
\begin{equation}\label{eq:lambda}
 \lambda=\min_{z\in Y}\max_{i\in A}\frac{d_Y(z,g(i))}{d_X(x,i)} .
\end{equation}
If $\lambda\le1$, assign $y$ to $x$. Assume $\lambda>1$ and call an index \emph{active} if it attains the maximum at $y$. Call $i\in A$ \emph{free} if the open segment from $x$ to $i$ misses $A$. Every active index is free. Otherwise an intermediate $j\in A$ would give
\[
 d_Y(y,g(i))\le\lambda d_X(x,j)+d_X(j,i)<\lambda d_X(x,i).
\]
As $C\subseteq A$, every free ray $xi$ is straight. For each free $i$ put
\begin{equation}\label{eq:radii}
 v_i=\lambda(D(i)-D(x)),\quad r_i=d_Y(y,g(i)),\quad L_i=|v_i|^2-r_i^2.
\end{equation}
Then $|v_i|=\lambda d_X(x,i)$ and $L_i\ge0$, with equality precisely for active $i$.

\clearpage
\subsection{Finding a point for subdivision}\label{sec:sweep}
Let $a,b$ be distinct free indices with $ab$ nonstraight. We claim that $v_a,v_b$ are linearly independent and there is another free index $c$ with
\begin{equation}\label{eq:inside}
 v_c=s v_a+t v_b,\qquad s,t>0,\qquad s+t<1.
\end{equation}
Order the endpoints so $d_X(x,a)\le d_X(x,b)$, and set $P(u)=[x,a]_u$. Consider the following two closed subsets of $[0,1]$,
\[
 \begin{aligned}
 E&=\{u:P(u)b\text{ is straight}\},\\
 H&=\bigcup_{k\in C\setminus\{b\}}\{u:d_X(P(u),b)=d_X(P(u),k)+d_X(k,b)\}.
 \end{aligned}
\]
Closedness follows from continuity and finiteness of $C$. Allowing $P(u)=k$ in $H$ is important here. Every nonstraight pair has an intermediate corner, so $E\cup H=[0,1]$. We have $0\in E\setminus H$ by freeness of $b$, and $1\notin E$. Connectedness gives $u\in E\cap H$ with $0<u<1$. Write $P=P(u)$. Freeness of $a$ excludes $P\in C$. Thus some $k\in C$ lies strictly inside the straight segment $Pb$.

\fig{sweep}{.98}{Left, the moving chord $Pb$ meets a corner $k$. The first prescribed point $c$ on $xk$ may precede $k$. Right, the resulting two smaller triangles in scaled coordinates. Dashed lines join developed points and need not lift to straight geodesics.}

\lead{Independence} Opposite directions would give $|D(a)-D(b)|=d_X(x,a)+d_X(x,b)$, forcing $ab$ straight. In the same direction, straightness of $Pb$ gives $d_X(P,b)=d_X(x,b)-d_X(x,P)$ by the ordering. The path $x,P,k,b$ would then be minimizing, putting $k$ on the open ray to $b$. This contradicts freeness.

\lead{A free intermediate point} Write $k=[P,b]_w$ with $0<w<1$. Apply \eqref{eq:cn} with $z=x$. The pairs $xP,xb,Pb$ are straight. The Euclidean identity and nonexpansion of $D$ give
\[
 \begin{aligned}
 d_X(x,k)^2&\le(1-w)d_X(x,P)^2+w d_X(x,b)^2-w(1-w)d_X(P,b)^2\\
 &=\big|D(x)-\big((1-w)D(P)+wD(b)\big)\big|^2\\
 &=|D(x)-D(k)|^2\le d_X(x,k)^2 .
 \end{aligned}
\] Hence $xk$ is straight. Take the first point $c\in A$ along $xk$, say $c=[x,k]_\rho$ with $0<\rho\le1$. This point is free. Affine development gives
\[
 v_c=\rho(1-w)u\,v_a+\rho w\,v_b,\qquad \rho((1-w)u+w)<1 .
\]
This proves \eqref{eq:inside}. Linear independence ensures $c\ne a,b$. The developed triangle with vertices $0,v_a,v_b$ need not lift to a region of the disk.

\clearpage
\subsection{Strict comparison at a common scale}\label{sec:comparison}
Set $y_i(d)=[y,g(i)]_d$ and $\delta_{ij}(d)=d_Y(y_i(d),y_j(d))$. We will show for any distinct active indices that
\begin{equation}\label{eq:strict}
 \delta_{ab}(d)^2< d^2|v_a-v_b|^2\qquad\text{for all sufficiently small }d>0.
\end{equation}
The intermediate $c$ in \eqref{eq:inside} need not be active. To allow its deficit $L_c$, we prove a stronger inductive assertion for all distinct free pairs. Take $R,S\ge1$ satisfying
\begin{equation}\label{eq:support}
 s+tR\ge1,\qquad sS+t\ge1
 \quad\text{for every free $c$ and representation \eqref{eq:inside}.}
\end{equation}
For independent $v_a,v_b$ the possible representations form a finite set. Choose $R$ at least $(1-s)/t$ and $S$ at least $(1-t)/s$ for each of them. Write
\[
 B_{ab}(R,S)=|v_a-v_b|^2+(R-1)L_a+(S-1)L_b.
\]
We claim $\delta_{ab}(d)^2<d^2 B_{ab}(R,S)$ for all sufficiently small $d>0$. It suffices to prove this at one $d\in(0,1]$ by radial contraction. For straight $ab$ take $d=1$, since $d_Y(g(a),g(b))\le d_X(a,b)<\lambda d_X(a,b)=|v_a-v_b|$. This case works for all $R,S\ge1$.

\lead{Induction} If the claim fails, choose a failing pair and parameters minimizing $|\det(v_a,v_b)|$. Only finitely many pairs occur. The chosen pair is nonstraight, so Section~\ref{sec:sweep} applies. Choose a free $c$ in \eqref{eq:inside} minimizing $h=s+t$. The two pairs $ac,cb$ have absolute determinants $t$ and $s$ times the original, respectively. Use parameters
\[
 (s+tR,1/h)\quad\text{on }ac,\qquad (1/h,sS+t)\quad\text{on }cb.
\]
These are at least one. For $v_j=pv_a+qv_c$ with $j$ free, $p,q>0$, $p+q<1$, the coefficients in $ab$ are $p+qs,qt$. Thus $p+q(s+tR)\ge1$ by \eqref{eq:support}, and $p/h+q\ge1$ by minimality of $h$. Interchanging the endpoints proves the conditions for $cb$. By minimality of the failing pair, both smaller pairs satisfy the claim with these parameters.

\lead{Recombination} Use the indicated parameters in $B_{ac}$ and $B_{cb}$, and $(R,S)$ in $B_{ab}$. Substituting $v_c=s v_a+t v_b$ and $L_i=|v_i|^2-r_i^2$ gives the cancellation
\begin{equation}\label{eq:cancel}
 sB_{ac}+tB_{cb}+(1-h)(r_c^2-sr_a^2-tr_b^2)=st B_{ab}.
\end{equation}
Indeed $B_{ij}(R,S)=RL_i+SL_j+r_i^2+r_j^2-2v_i\cdot v_j$, so the $L_c$ terms combine with $r_c^2$ to give $|v_c|^2$. Choose $d$ small enough for both smaller pairs. With $E_i=d_Y(y_i(hd),y_c(d))$, inequality \eqref{eq:cn} gives, for $i=a,b$,
\[
 E_i^2\le h\delta_{ic}(d)^2+(1-h)d^2(r_c^2-h r_i^2).
\]
Weighting these inequalities by $s,t$ and using the two strict comparisons gives
\[
 sE_a^2+tE_b^2 < h d^2\big[sB_{ac}+tB_{cb}+(1-h)(r_c^2-sr_a^2-tr_b^2)\big].
\]
The triangle inequality through $y_c(d)$ and weighted Cauchy--Schwarz now yield
\[
 st\,\delta_{ab}(hd)^2\le h(sE_a^2+tE_b^2)<h^2 d^2 st B_{ab}
\]
by \eqref{eq:cancel}. Division by $st$ proves the desired bound at fraction $hd$, contradicting failure. For active endpoints both deficits vanish. Thus the result for independent pairs and the direct argument for straight pairs give \eqref{eq:strict}. Finiteness allows a common $d\in(0,1)$ for all active pairs.

\clearpage
\subsection{A simultaneous decrease of all active distances}\label{sec:descent}
Let $I_*$ be the active set. We construct trial points $w_j$ and constants $\kappa,\epsilon>0$ such that for all $i,j\in I_*$,
\begin{equation}\label{eq:trial}
 d_Y(w_j,g(i))^2+\kappa v_i\cdot v_j\le |v_i|^2-\epsilon .
\end{equation}
The scalar product can have either sign. Its role is to control what happens when several trial points are averaged.

\lead{Trial points} Fix the common $d$ from Section~\ref{sec:comparison}. Put $p_i=y_i(d)$ and $M_{ij}=d_Y(p_i,p_j)^2-d^2(r_i^2+r_j^2)$. By \eqref{eq:strict},
\[
 M_{ij}+2d^2 v_i\cdot v_j<0\qquad(i\ne j).
\]
For $i=j$ this is equality and $|v_i|>0$. Finiteness therefore gives $0<k<2d^2$ close enough to $2d^2$ that $M_{ij}+k v_i\cdot v_j<0$ for every pair, including the diagonal.

Take $w_j=[y,p_j]_t$. With $u=d_Y(p_i,w_j)$, the triangle inequality and convexity of the square give
\[
 d\,d_Y(w_j,g(i))^2\le d\,(u+(1-d)r_i)^2
 \le u^2+d(1-d)r_i^2.
\]
The slack in the second inequality is $(1-d)(u-dr_i)^2$. By \eqref{eq:cn},
\[
 u^2\le(1-t)d^2r_i^2+t\,d_Y(p_i,p_j)^2-t(1-t)d^2r_j^2 .
\]
Substitution gives
\[
 d\,d_Y(w_j,g(i))^2\le d r_i^2+t\bigl(M_{ij}+t d^2 r_j^2\bigr).
\]
Choose $t\in(0,1)$ so small that $M_{ij}+k v_i\cdot v_j+t d^2 r_j^2<0$ for every pair. This gives \eqref{eq:trial} with $\kappa=tk/d$ and a common positive margin $\epsilon$.

\lead{Averaging} Suppose every $z\in Y$ fails to decrease at least one active distance. Start with $z_0=y$, $V_0=0$. At step $n$ take a failing $j$, so $d_Y(z_n,g(j))\ge r_j$, and put
\[
 z_{n+1}=[z_n,w_j]_{1/(n+1)},\qquad V_{n+1}=V_n+v_j .
\]
For every active $i$ we have
\begin{equation}\label{eq:invariant}
 n\bigl(d_Y(z_n,g(i))^2-r_i^2\bigr)+\kappa V_n\cdot v_i\le -n\epsilon .
\end{equation}
This starts at equality. Multiply \eqref{eq:cn} for $z_{n+1}$ by $n+1$, drop its nonpositive last term and add \eqref{eq:trial} to the preceding bound. This proves the induction step.

For the chosen $j$, \eqref{eq:invariant} gives $\kappa V_n\cdot v_j\le-n\epsilon$. Set $M=\max_{i\in I_*}\kappa|v_i|^2$. Expanding $|V_n+v_j|^2$ and summing gives
\[
 0\le\kappa|V_n|^2\le nM-n(n-1)\epsilon .
\]
For large $n$ this is impossible. Some $z$ therefore decreases all active distances strictly.

\lead{Restoring the inactive constraints} For $0<t<1$, put $y'=[y,z]_t$. For every active $i$, comparison gives
\[
 d_Y(y',g(i))^2\le (1-t)r_i^2+t\,d_Y(z,g(i))^2<r_i^2.
\]
Each inactive constraint is strict at $t=0$ and hence stays strict for all sufficiently small $t>0$. Finiteness gives one such $t$ for the whole set. The new maximum is less than $\lambda$, contradicting \eqref{eq:lambda}. Hence $\lambda\le1$, proving the finite one-point result. For empty data choose any point of $Y$.

\clearpage
\subsection{From finite constraints to a global map}\label{sec:complete}
Return to the given $A$, now possibly infinite. Order all nonexpanding partial extensions of $g$ by inclusion of graphs. The union of a chain is a nonexpanding partial extension, since any two of its pairs occur together in a member of the chain. By Zorn's lemma choose a maximal extension $f$ on $S\supseteq A$.

If $x\notin S$, consider the family of closed balls
\[
 \overline B_Y\bigl(f(i),d_X(x,i)\bigr),\qquad i\in S .
\]
For any finite $T\subseteq S$ apply the one-point result to $f$ restricted to $T\cup C$. This is possible because $C\subseteq A\subseteq S$. Thus the balls have the finite intersection property. Compactness of $Y$ gives a point common to all of them. Assigning it to $x$ contradicts maximality. This proves Lemma~\ref{lem:extend}.\hfill$\square$

\lead{An immediate consequence} Suppose $i,j\in A$ and $d_Y(g(i),g(j))=d_X(i,j)$. On the segment $ij$, the two inequalities bounding the distances from $f([i,j]_t)$ to the endpoint images add to an equality. Thus both are equalities. Uniqueness of the geodesic in $Y$ gives
\[
 f([i,j]_t)=[g(i),g(j)]_t\qquad(0\le t\le1).
\]
In Section~\ref{sec:mix} this preserves the parameter of every tight boundary side simultaneously.

\lead{Why the corner condition matters} Glue six unit equilateral triangles successively around a common boundary vertex $o$, leaving the two extreme radial sides unglued. Write $a_0,\ldots,a_6$ for the other vertices in order. The angle at $o$ is $2\pi$. The points $a_0$ and $a_6$ develop to the same position but are distinct in the disk.

\fig{obstruction}{.98}{The left diagram records angular order in the source. The right diagram shows the prescribed images in a Euclidean triangle. No point is within distance one of all three highlighted images.}

Take $Y$ to be a closed Euclidean equilateral triangle of side two. Map $a_0,a_3,a_6$ to its three vertices and interpolate each intervening triple of steps uniformly along a side. This prescribes all corners except $o$. At one or two steps of separation, the image distance is at most $2/3$ or $4/3$, respectively, while the developed chord has length $1$ or $\sqrt3$. At three or more steps the source distance is two. Indeed, the path via $o$ is locally geodesic since the intervening sector has angle at least $\pi$, hence geodesic in $X$.

The map is therefore nonexpanding. An image of $o$ would have to lie within distance one of every target vertex. Yet for the centroid $m$ and any $z\in Y$,
\[
 \frac13\sum_{j=0}^2|z-g(a_{3j})|^2=|z-m|^2+\frac43>1.
\]
Thus even omitting just one corner can obstruct extension.

\clearpage
\subsection{Polygon comparison without a boundary order}\label{sec:unordered}
Wolenski asks whether a point $p$ in one polygon has a counterpart $p'$ in another whose distances to three designated vertices are no greater \cite[Conjectures~1.2 and~3.31]{Wol}. The vertices $x_i'$ are the assigned images of $x_i$. A single map selects $p'$ for all $p$.

Here a filled simple polygon $\Delta\subset\R^2$ is a closed topological disk with polygonal boundary. Let $V$ be its vertex set, possibly enlarged by finitely many marks in $\Delta$. Write $d_\Delta$ for the infimum of Euclidean lengths of continuous paths in $\Delta$ between the given endpoints.

\begin{cor}[Unordered vertex comparison]\label{cor:polygon}
Let $Y$ be a nonempty compact \cat{} space and $g\colon V\to Y$. Suppose
\[
 d_Y(g(u),g(v))\le |u-v|
 \quad\text{if }u,v\in V,\quad u\ne v,\quad [u,v]\subseteq\Delta,\quad (u,v)\cap V=\varnothing .
\]
Then $g$ extends to a $1$-Lipschitz map $F\colon(\Delta,d_\Delta)\to Y$. In particular, for any $x_1,x_2,x_3\in V$ and any $p\in\Delta$, taking $p'=F(p)$ and $x_i'=g(x_i)$ gives
\begin{equation}\label{eq:polygon}
 d_Y(p',x_i')\le d_\Delta(p,x_i)\qquad(i=1,2,3).
\end{equation}
\end{cor}
\begin{proof}
The construction on page~\pageref{sec:polygongeometry} gives \cat{} comparison and local Euclidean distances off $V$. The inclusion $\Delta\hookrightarrow\R^2$ is nonexpanding. Thus the straightness argument of Section~\ref{sec:active} applies. Suppose $d_Y(g(u),g(v))>d_\Delta(u,v)$ and choose such a pair minimizing $d_\Delta(u,v)$. An intermediate mark on its geodesic would give two shorter pairs satisfying the intrinsic bound, contrary to the triangle inequality. Hence the geodesic is a straight segment with no intermediate mark. The hypothesis now gives a contradiction since $d_\Delta(u,v)=|u-v|$. Thus $g$ is nonexpanding on $V$. For the source, the proof of Lemma~\ref{lem:extend} uses only \cat{} comparison, nonexpansion of the development and the intermediate-corner property just established. It gives the extension with $A=V$. Since $F(x_i)=x_i'$, we obtain~\eqref{eq:polygon}.
\end{proof}

\lead{The two distance hypotheses} Conjecture~1.2 assumes nonincrease for all vertex pairs \cite[p.~3]{Wol}. For Conjecture~3.31 the standing hypothesis concerns smooth geodesics \cite[pp.~31, 40]{Wol}. Both cover the tested segments, whose affine parametrizations are constant-speed geodesics of length $|u-v|$. No order or injectivity condition is needed.

\begin{center}
\begin{tikzpicture}[x=1.06cm,y=.72cm]
\definecolor{polyedge}{HTML}{173750}
\definecolor{polyvertex}{HTML}{AE4818}
\definecolor{polyarea}{HTML}{E8F3F3}
\begin{scope}[x=0.78cm,y=0.78cm]
\draw[thick,polyedge,fill=polyarea] (0,0)--(2,1)--(4,0)--(0,4)--cycle;
\foreach \x/\y/\t/\pos in {0/0/A/below,4/0/B/below,0/4/C/above}{
  \fill[polyedge] (\x,\y) circle (1.65pt) node[\pos=1pt] {$\t$};}
\fill[polyvertex] (2,1) circle (2pt) node[below=2pt] {$U$};
\end{scope}
\draw[polyedge,->,thick] (3.6,1.85)--(5.2,1.85) node[midway,above=3pt] {$g$};
\begin{scope}[shift={(6,0)},x=0.78cm,y=0.78cm]
\draw[thick,polyedge,fill=polyarea] (0,0)--(4,0)--(0,4)--(1,2)--cycle;
\foreach \x/\y/\t/\pos in {0/0/A/below,4/0/B/below,0/4/C/above}{
  \fill[polyedge] (\x,\y) circle (1.65pt) node[\pos=1pt] {$\t'$};}
\fill[polyvertex] (1,2) circle (2pt) node[left=2pt] {$U'$};
\end{scope}
\end{tikzpicture}
\end{center}
\lead{A vertex that changes sides} Take $A=(0,0)$, $B=(4,0)$, $C=(0,4)$ and $U=(2,1)$. Set $A'=A/4$, $B'=B/4$, $C'=C/4$ and $U'=(1/4,1/2)$. The target is enlarged fourfold. The reflex vertex moves from the $AB$ chain to the $A'C'$ chain. Source vertex distances are at least $\sqrt5$. The shorter boundary arc bounds each target distance by half the perimeter, $(2\sqrt5+4\sqrt2+4)/8<\sqrt5$.

\clearpage
\phantomsection\label{sec:polygongeometry}
\pdfbookmark[3]{The intrinsic geometry of a filled polygon}{polygon-geometry}
\subsection*{The intrinsic geometry of a filled polygon}
We give the construction used in the formal proof. It starts with boundary segments and allows new vertices in a decomposition without requiring values of $g$ there.

\lead{Convex cells} Draw the finitely many lines containing the boundary edges. Each open chamber that meets $\Delta$ lies in its interior, since the chamber is connected and misses the boundary. The closures of these chambers cover $\Delta$. Indeed, no relatively open patch of a disk lies in a line. Otherwise a small rectangle in a square parametrizing the disk would have its boundary embedded in that line. The two boundary arcs between opposite corners would attain the same intermediate coordinate. Removing finitely many closed lines thus leaves a dense subset of the disk.

\lead{Splitting a union of cells} Start with $R=\Delta$. Suppose $R$ is a contractible union of several of the closed cells. Choose a line separating two of their open chambers. On each side merge touching cells into connected groups. Distinct groups now intersect only on the line. Keep merging touching groups until two remain. This is possible by connectedness, and intersections of distinct groups stay on the line. We have $R=A\cup B$ for proper compact connected subunions with $S=A\cap B\ne\varnothing$.

\lead{Why the intersection has no gap} Suppose a missing point separates two points of $S$. Choose an affine $h\colon\R^2\to\R$ varying along the line and zero at that point. Put $b=\mathbf1_{\{h\ge0\}}$. Let $H_t$ deform a constant map to the identity on $R$. Write $A_t=H_t^{-1}(A)$ and $B_t=H_t^{-1}(B)$. We construct continuous integer-valued functions $f_t$ on $A_t$ and $g_t$ on $B_t$ with
\[
 f_t-g_t=b\circ H_t\qquad\text{on }A_t\cap B_t .
\]
At time zero take $f_0=b(H_0(x))$, a constant, and $g_0=0$. For sufficiently close times $s,t$, if $H_s(x)$ and $H_t(x)$ belong to different pieces, their $h$-values have the same nonzero sign. Otherwise compactness would give a limit in $S$ with $h=0$. This gives a uniform step size. On $A_t$ retain $f_s$ on $A_s$ and use $g_s+b\circ H_s$ on $B_s$. On $B_t$ retain $g_s$ on $B_s$ and use $f_s-b\circ H_s$ on $A_s$. The formulas agree on overlaps. Where the piece changes, the sign condition makes $b\circ H_s$ locally constant and equal to $b\circ H_t$. Pasting on the closed sets gives continuity and the required difference. After finitely many steps $f_1,g_1$ are constant by connectedness, although $b$ takes both values on $S$. This contradiction proves that $S$ is a point or a closed segment.

\lead{Distances and gluing} Fix $A$ pointwise and send each point of $B$ to its nearest point in $S$. This retraction makes $A$ contractible and does not increase path length. For a subpath crossing from one piece to the other, split it at a visit to $S$ and use nonexpansion of the projection. The same holds with $A,B$ interchanged. Thus each piece retains its intrinsic metric. Every path from $a\in A$ to $b\in B$ meets $S$, and paths through any $z\in S$ can be concatenated. Compactness of the Euclidean segment $S$ gives
\[
 d_R(a,b)=\min_{z\in S}\bigl(d_A(a,z)+d_B(z,b)\bigr).
\]
Induction from the convex cells and gluing along $S$ give compactness and \cat{} comparison \cite[Chap.~II.11]{BH}. Off the marks a small ball meets at most one edge. Each open half-ball cut out by its line lies entirely inside or entirely outside the polygon. By density of the interior, the intersection with the polygon is convex, so distances there are Euclidean.

\lead{Targets} The same gluing permits intervals, tripods and finite trees of intervals attached at single points to a polygonal core \cite[Prop.~3.20]{Wol}. Labels may coincide in position. The argument uses no comparable subpolygon as in \cite[Conjecture~3.34]{Wol} and makes no assertion about the surface metrics of \cite[Theorem~3.4]{Wol}.

\clearpage

\section{Minimizing squared vertex distances}\label{sec:min}
For Theorem~\ref{thm:disk} we induct first on the number $n$ of corner occurrences of a positive disk. In Sections~\ref{sec:min}--\ref{sec:mix} we number them $0,\ldots,n-1$ in cyclic order. The hypothesis covers positive disks with fewer corners over the same label space, allowing every labeling. Points and segments are covered by Section~\ref{sec:triangle}. We include degenerate presentations in the minimization.

\subsection{Compactness and collapsed faces}\label{sec:limits}
Choose a triangulation $T$ of the abstract polygon. A presentation assigns positions $p_i$ in the plane such that every face $\{i,j,k\}$ with $i<j<k$ satisfies
\[
 [p_i,p_j,p_k]\coloneqq\det(p_j-p_i,p_k-p_i)\ge0.
\]
Call a presentation \emph{positive} when every inequality is strict. Otherwise at least one triangle develops to a segment or a point.

\lead{A fixed domain} For each face $A$ let $\Delta_A$ consist of the nonnegative vectors of sum one supported on $A$. Use the domain $S_T=\bigcup_{A\in T}\Delta_A$ and the development
\[
 P_p(x)=\sum_i x_i p_i.
\]
The two descriptions of a point on a shared side give the same vector in $S_T$. A walk from $x$ to $y$ is a finite chain $x=x_0,\ldots,x_m=y$ whose consecutive points belong to a common closed simplex. Define
\[
 \rho_p(x,y)=\inf_{\text{walks}}\sum_{r=1}^m |P_p(x_r)-P_p(x_{r-1})|.
\]
Write $\pi_p\colon S_T\to X_p$ for the quotient by zero distance. Thus $d_{X_p}(\pi_p x,\pi_p y)=\rho_p(x,y)$. Development gives a lower bound on length. In a single face the straight step attains it, even after collapse.

\lead{Uniform stability} We use the shortcut in \cite[proof of Proposition~1.3]{Ke}. Let $F$ be the number of faces and $\epsilon=\max_i|p_i-q_i|$. Then
\[
 \boxed{\displaystyle\sup_{x,y\in S_T}|\rho_p(x,y)-\rho_q(x,y)|\le 2F\epsilon.}
\]
Indeed, assign a face to every step. If one occurs twice, replace the part from the start of its first step to the end of its last by one step in that face. The planar triangle inequality bounds its cost. Repeating gives at most $F$ steps. Every fixed barycentric point moves by at most $\epsilon$, so the same shortened walk costs at most $2F\epsilon$ more at $q$. Take the infimum and interchange $p,q$. The comparison uses the same abstract points even when their quotient classes change.

\lead{Compactness} Impose the lower bounds \eqref{eq:adm} and upper bounds $c_{ij}$ on boundary lengths. Translate to $p_0=0$. Then $|p_i|\le\sum_{j<i}c_{j,j+1}$. The area and distance inequalities are closed by continuity, and there are finitely many triangulations. The normalized family is therefore compact.

Strict positivity alone would lose this conclusion. The triangles $(0,0),(1,0),(2,t)$ for $0<t\le1$ satisfy all pairwise lower bounds of one and the side caps from $t=1$. Their limit at zero has a flat face.

\clearpage
\phantomsection\label{sec:realization}
\pdfbookmark[3]{Realization of a positive presentation}{realization}
\subsection*{Realization of a positive presentation}
\lead{Realization principle} Suppose all ordered face areas are positive. Then $\pi_p$ is a homeomorphism from $S_T$ onto $X_p$. Each face maps isometrically onto its developed triangle when equipped with the intrinsic metric. The quotient is a compact \cat{} disk with the given incidence, cyclic order and corner distances. Its development may cover the same planar region several times.

\lead{Separation of points} Fix a coordinate $\ell$. On a positive face $A$ the inverse of the affine chart $P_p|_{\Delta_A}$ exists. Its $\ell$th coordinate is affine on the developed triangle and has some finite Lipschitz constant $C_{A,\ell}$, zero if $\ell\notin A$. Taking $C_\ell=\max_A C_{A,\ell}$, summing along a walk and taking the infimum gives
\[
 |x_\ell-y_\ell|\le C_\ell\,\rho_p(x,y).
\]
Thus zero distance forces equality in every coordinate. This estimate gives continuity of the inverse of $\pi_p$. The direct map is continuous on each of the finitely many closed simplices by the same-face distance formula. Hence it is continuous on their union. The constants $C_\ell$ can grow without bound as a face flattens. This is why we used the walk estimate on page~\pageref{sec:limits} to compare different presentations.

\fig{overlap}{.89}{The fan on the left records incidence only. In the development, the faces $012$ and $056$ have the same image. Their centroids $x,y$ develop to one point, while $x_1=1/3$ and $y_1=0$ force a positive intrinsic distance.}

In the figure $p_0=(0,0)$ and $p_1,\ldots,p_6$ are $(1,0),(0,1),(-1,0),(0,-1),(1,0),(0,1)$ in order. Every face has signed double area one. Corners $1,5$ remain distinct, as do $2,6$.

\lead{Incidence and orientation} Intersections in $S_T$ are determined by common indices. Along a shared edge $ij$ the two third vertices lie on opposite cyclic arcs. Positivity therefore gives opposite signs for their signed areas relative to the directed base $ij$. For $x$ in face $ijk$,
\[
 [p_i,p_j,P_p(x)]=x_k[p_i,p_j,p_k].
\]
The two developed faces lie in opposite closed half-planes. At an interior point of their edge they share a relative neighborhood in its supporting line.

\lead{Gluing} A listed diagonal separates the faces into two families on the two boundary arcs, with intersection exactly the common segment. Recursion along the triangle adjacency tree gives the compact \cat{} gluing of Section~\ref{sec:disk}. Projection carries walks to broken lines of the same cost. Conversely each step in a quotient face lifts by the inverse chart, with matching endpoints on shared sides. Hence the length metric of the glued disk agrees with the metric used in the minimization.

\clearpage
\phantomsection\label{sec:reduction}
\pdfbookmark[3]{Reduction of degenerate presentations}{reduction}
\subsection*{Reduction of degenerate presentations}
This reduction, adapted from Henriksson \cite{Hen} (see also \cite[Appendix~C]{Ke}), transfers the desired maps from positive presentations to weakly oriented ones. It preserves the Lipschitz constant and every required boundary trace. A reduction may end at a positive disk with the original number of corners. In the induction we handle this case by preserving selection (page~\pageref{sec:separation}). Section~\ref{sec:product} proves the \cat{} comparison directly on the quotient, even when an attaching side collapses.

\lead{Zero edges} At zero distance admissibility forces equal labels. A zero diagonal separates two smaller disks with a single common point. Their induction maps agree there. For a zero boundary edge $AB$ with incident triangle $ABC$, merge $A,B$ to $O$ and delete this face. The sides $AC,BC$ agree at equal parameters from $O$. If both have adjoining faces, join their triangulations along $OC$. Apply induction once to the resulting polygon with $n-1$ corners. Two independently chosen maps could disagree along $OC$ if it is slack. With one adjoining face $OC$ becomes a boundary side. With none, only a segment or point remains.

\lead{A longest flat edge} Suppose all edges have positive length. Choose $AB$ of maximum length among the edges of all degenerate faces. In an incident flat face $ABC$, the point $C$ lies strictly between $A$ and $B$. If $AB$ is a boundary side, the two pieces on $AC$ and $CB$ meet at $C$. They can be treated separately because
\[
 b_{AB}\le\max\{b_{AC},b_{CB}\}\le\max\{|AC|,|CB|\}<|AB|.
\]
Thus no affine trace is required on $AB$. In each of these reductions a walk in a smaller piece is available in the old quotient at the same cost, so the lower bounds persist.

\lead{An internal flip} If $AB$ is internal, let $D$ be the opposite vertex. Replace the two faces by $ACD$ and $CBD$. If $ABD$ is positive, this simply subdivides it. If $ABD$ is flat, maximality forces $D\in AB$. In coordinates $A=0,B=L,C=c,D=d$, the new faces cover $[0,\max(c,d)]$ and $[\min(c,d),L]$ and meet along the entire overlap $CD$.

\fig{flip}{.965}{In the flat case the two new intervals overlap on the new diagonal. The example shows $0<c<d<L$. The same description applies when $d\le c$, including $c=d$.}

In either case a step from $x\in ACD$ to $y\in CBD$ splits on $CD$ with no change of length. Indeed write $C=(1-t)A+tB$. If $s,r$ are the respective weights of $A,B$ in $x,y$, choose $\lambda\in[0,1]$ with $(1-\lambda)st=\lambda r(1-t)$. Then the $A,B$ contributions to $(1-\lambda)x+\lambda y$ combine to a multiple of $C$, as required. Within this patch the old and new quotients agree, including every outside side parameter. Replacing subwalks in either direction preserves the metric of the whole disk.

\lead{Termination} Sum the perimeters of the flat faces. A flip decreases this sum by $2L$ for a positive neighbor and by $2(L-|c-d|)>0$ for a flat one, where $L=|AB|$. Only finitely many triangulations occur at fixed positions. The process therefore reaches a smaller problem or a positive presentation. In every gluing the maps agree on the identified points. Summing their bounds along walks and taking the infimum gives the same global bound.

\clearpage
\subsection{A selected minimum and its diagonals}\label{sec:station}
Fix a positive admissible disk $X$. In the compact family $\mathcal A$ of normalized admissible presentations with side caps $c_{ij}=d_X(i,j)$, minimize
\begin{equation}\label{eq:Q}
 Q(Z)=\sum_{i<j}a_{ij}d_Z(i,j)^2,\qquad a_{ij}>0 .
\end{equation}
The family contains $X$ after translation. Continuity gives a minimum. For $n\ge4$ minimize $d_Z(0,2)^2$ among the minimizers. Call the result a \emph{selected minimum}. The reduction on page~\pageref{sec:reduction} either supplies a map by induction or leaves a positive presentation. The flips in that reduction preserve both objective values. We now use the realization on page~\pageref{sec:realization}.

\lead{Visibility} A diagonal joins nonconsecutive corner occurrences. Call it \emph{visible} if its geodesic develops straight and its open part is interior to the disk. Equivalently, the open geodesic contains no corner. Indeed, in the absence of intermediate corners the Euclidean charts give straightness. Contact with an open boundary side in a half-disk chart would force the geodesic to follow that side to its ends, contrary to nonconsecutiveness.

In particular, every tight diagonal $ij$ is visible. An intermediate corner $k$ would give
\[
 b_{ij}=d_Z(i,j)=d_Z(i,k)+d_Z(k,j)>\max\{b_{ik},b_{kj}\}\ge b_{ij},
\]
since the two summands are positive. A visible chord may still cross several faces. We first make it an edge of the triangulation.

\begin{insThm}[Visible diagonal insertion]\label{thm:insert}
Let $ij$ be a visible diagonal in any positive presentation. Finitely many convex flips give a positive triangulation containing $ij$, with the same corner occurrences, cyclic order, developed positions and intrinsic corner distances. For every metric target and Lipschitz bound, the same prescribed boundary traces are realizable before and after insertion.
\end{insThm}

\lead{Proof strategy} Fix the target chord and interpolate the absolute signed double areas relative to its line. Lemma~\ref{lem:convexflip} turns a downward change of slope into a convex flip. Lemma~\ref{lem:bend} locates such a change on the intrinsic geodesic whenever the edge is missing. Lemma~\ref{lem:finiteflip} finishes the proof by finite descent. If the edge is already present, the empty sequence suffices.

\phantomsection\label{sec:split}
\lead{The two boundary arcs} After inserting a tight diagonal $ij$ of $Z$ with $i<j$, call the resulting disk $\widehat Z$. Cutting along $ij$ gives pieces $L,R$ with corner lists
\[
 (i,i+1,\ldots,j),\qquad (j,j+1,\ldots,i+n)\pmod n,
\]
respectively. The closing sides run from $j$ to $i$ in $L$ and from $i$ to $j$ in $R$. With $r=j-i$ we have $2\le r\le n-2$, so both counts $r+1$ and $n-r+1$ are less than $n$.
\fig{division}{.78}{A shortest crossing through $z(t)$. Each copy of the cut is parametrized from the first corner in its own list. The two parameters are $t$ from $i$ in $L$ and $1-t$ from $j$ in $R$.}

\clearpage
\phantomsection\label{sec:flip}
\pdfbookmark[3]{A convex flip at a downward bend}{convex-flip}
\subsection*{A convex flip at a downward bend}
Fix the target endpoints $U=p_i$, $V=p_j$. They are distinct by straightness and positive intrinsic distance. Abbreviate signed double area by $[ABC]=\det(B-A,C-A)$. Put
\[
 h(X)=[UVX],\qquad w_X=|h(X)|,\qquad X_r=(1-r)U+rV .
\]
At fixed positions use the following potential on triangulations, in which each triangle contributes its ordinary area times the sum of its vertex weights.
\[
 \Phi(T)=\sum_{ABC\in T}\frac{|[ABC]|}{2}\,(w_A+w_B+w_C).
\]
Consider adjacent triangles $ABC,ADB$, ordered so that $\alpha=[ABC]>0$ and $\beta=[ADB]>0$. Let $L_1,L_2$ be the affine interpolants of $w$ on these triangles, extended to the plane. They agree on the line $AB$.

\begin{insLem}[Convex flip]\label{lem:convexflip}
Suppose $s<t<u$, $[BAX_t]=0$, $[BAX_u]>0$ and
\[
 \frac{L_1(X_t)-L_1(X_s)}{t-s}>
 \frac{L_2(X_u)-L_2(X_t)}{u-t}.
\]
Then $ADBC$ is strictly convex. Replacing $AB$ by $CD$ gives a triangulation $T'$ with
\[
 \Phi(T)-\Phi(T')=\tfrac12\alpha\bigl(L_1(D)-w_D\bigr)>0 .
\]
\end{insLem}
\fig{positiveflip}{.91}{The orange line goes from the face $ABC$ to the face $ADB$. The slope inequality certifies that both replacement faces $DCA$ and $DBC$ have positive orientation.}

\begin{proof}
Since the interpolants agree at $X_t$, the slope inequality gives $L_1(X_u)>L_2(X_u)$. The two affine expressions below vanish on $AB$ and agree at $D$, so
\[
 \beta(L_1(X)-L_2(X))=[BAX](L_1(D)-w_D).
\]
Thus $L_1(D)>w_D$. Set $\rho=[DCA]$, $\sigma=[DBC]$. The barycentric coordinates of $D$ in $ABC$ are $(\sigma,\rho,-\beta)/\alpha$. Applying them first to $h$ and then to $L_1$ gives
\[
 |\sigma h(A)+\rho h(B)|=|\beta h(C)+\alpha h(D)|\le \beta w_C+\alpha w_D<\sigma w_A+\rho w_B .
\]
If $\sigma\le0$, the left side is at least $|\rho|w_B-|\sigma|w_A\ge\rho w_B+\sigma w_A$, a contradiction. Interchanging the terms gives $\rho>0$ as well. The endpoints of each diagonal are now strictly separated by the line of the other. Expanding the two face sums and using $\rho+\sigma=\alpha+\beta$ gives twice the drop as $\sigma w_A+\rho w_B-\beta w_C-\alpha w_D$, as claimed.
\end{proof}
\lead{Why the slope matters} Take $A=(-1,0)$, $B=(1,0)$, $C=(3,1)$, $D=(-3,-1)$ and test the patch with $U=(0,1)$ and $V=(0,-1)$. The line crosses $AB$ at its midpoint. The flip is convex, yet it increases the contribution to $\Phi$ from $20$ to $28$.

\clearpage
\phantomsection\label{sec:bend}
\pdfbookmark[3]{The first maximum on the chord}{first-maximum}
\subsection*{The first maximum on the chord}
Let $\gamma$ be the constant-speed geodesic of a visible diagonal, parametrized on $[0,1]$. It develops to $X_t$. Write $\lambda_k$ for the barycentric coordinates on the abstract disk. The continuous height
\[
 H(t)=\sum_{k=0}^{n-1}\lambda_k(\gamma(t))\,w_{p_k}
\]
uses the face actually traversed by the geodesic. It is affine on each portion in one face. A \emph{crossing} is a time in $(0,1)$ when $\gamma$ belongs to two different closed faces of the disk. Overlaps of unrelated planar images do not count.

\begin{insLem}[Downward bend]\label{lem:bend}
If the visible diagonal is missing, there are finitely many crossings and at least one. At the first crossing of maximal height the two incident faces satisfy Lemma~\ref{lem:convexflip}.
\end{insLem}
\begin{proof}
An open point of the chord is unmarked, so a crossing lies inside a shared edge $AB$. Suppose its line coincides with $UV$. Color all faces containing $AB$. In a colored face the signed area relative to $AB$ is a nonzero multiple of the opposite barycentric coordinate. Thus a chord point there lies on $AB$. At any such interior time both endpoint coordinates are positive, so every incident face is colored. The colored and remaining faces therefore give disjoint relatively closed time sets covering $(0,1)$. By connectedness the colored faces cover the open chord. Closedness puts both ends on $AB$, contradicting the assumption that $ij$ is missing.

Consequently $[ABX_t]$ has at most one zero for each crossed edge. There are finitely many edges. To see that a crossing occurs, partition the faces by whether they contain corner $i$. The two closed unions cover the chord. Only the first contains $i$ and only the second contains $j$, since no face contains both. They meet in the open chord. Between successive times in the list of crossings augmented by $0,1$, a single face contains the whole interval by connectedness and closedness.

At a crossing $H$ is a convex combination of the two endpoint weights with positive coefficients. The weights cannot both vanish by the line argument. Thus $H>0$ there, while $H(0)=H(1)=0$. At the first maximizing time $t$ with neighbors $s,u$ we have
\[
 \frac{H(t)-H(s)}{t-s}>0\ \ge\ \frac{H(u)-H(t)}{u-t}.
\]
The adjacent intervals lie in different faces, since one affine function cannot have both slopes. Order their common edge so the incoming face is $ABC$ and the outgoing face $ADB$. Transversality gives $[BAX_u]>0$, and the displayed slopes are exactly those of Lemma~\ref{lem:convexflip}.
\end{proof}
\fig{plateau}{.905}{The fan at $0$ has vertices $(0,-1),(2,0),(1,1),(-1,1),(-2,0)$ in order. Along $1$ to $4$ the crossings $x,y$ occur at $3/8,5/8$. The height stays at $4$ between them. At $x$ the slope drops from $32/3$ to zero.}

\clearpage
\phantomsection\label{sec:finiteflip}
\pdfbookmark[3]{Finite descent and insertion}{finite-insertion}
\subsection*{Finite descent and insertion}
\lead{Distances and traces} Only the two incident faces change. Their union develops isometrically onto the convex quadrilateral. Indeed, a segment between points of the patch splits at the common diagonal into at most two face steps and attains the developed lower bound. This holds for either diagonal. Replacing each affected step of a walk by such steps preserves its cost in both directions. Other faces, including any that develop onto the same planar region, are untouched.

If two maps into a metric space are $k$-Lipschitz on the old triangles and agree on the shared edge, the same subdivision and the triangle inequality show that the resulting map is $k$-Lipschitz on the patch. Restrict it to the new triangles. The outer four traces are unchanged. Reversing the argument proves equivalence for any prescribed traces on the boundary of the disk.

\lead{Locating the two faces} A recursive presentation records a distinguished cut with a triangulated polygon on either side. One may exchange the two sides or turn the cut to the next side of its incident triangle. Following the path in the triangle adjacency tree brings the prescribed incoming face to the cut. Turn it to put $AB$ at the base. In the opposite subpolygon, only its base triangle can contain both $A$ and $B$, since each branch omits one of those occurrences. This exposes exactly the required pair. These changes of cut preserve the face set, the cyclic order and $\Phi$. The argument uses corner occurrences even when developed points coincide.

\begin{insLem}[Finite insertion]\label{lem:finiteflip}
Among the triangulations reachable by the preceding changes of cut and strictly decreasing convex flips, every minimizer of $\Phi$ contains $ij$.
\end{insLem}
\begin{proof}
The positions, the finite list of corner occurrences and the face count are fixed, so only finitely many recursive presentations occur. Choose a reachable minimum and return the cut to the original closing side to restore the numbering. All corner distances are unchanged. A third corner lies on the open geodesic exactly when the corresponding triangle inequality is an equality. Thus visibility persists by the criterion on page~\pageref{sec:station}. If the edge is missing, Lemmas~\ref{lem:bend} and~\ref{lem:convexflip} give a further reachable strict decrease, a contradiction.
\end{proof}
This proves Theorem~\ref{thm:insert}. In particular, insertion preserves both the selection objective $Q$ and its tie-break, although each actual flip strictly decreases $\Phi$.

\phantomsection\label{sec:seammetric}
\pdfbookmark[3]{Distances after cutting along a diagonal}{seam-metric}
\begin{insLem}[Distances across the cut]\label{lem:seammetric}
For the cut on page~\pageref{sec:split}, the inclusions of $L,R$ in $\widehat Z$ are isometries. Write $z_L(t),z_R(t)$ for the points at fraction $t$ along the cut starting at $i,j$, respectively. For $x\in L$, $y\in R$,
\[
 d_{\widehat Z}(x,y)=\min_{0\le t\le1}
 \bigl\{d_L(x,z_L(t))+d_R(z_R(1-t),y)\bigr\}.
\]
\end{insLem}
\begin{proof}
Removing the adjacency across $ij$ splits the triangle tree into the two triangulations on the arcs. Cyclic renumbering preserves the orientation of every face. The pieces meet precisely along the cut, since a point in both has barycentric support in $\{i,j\}$. Every face walk in one piece is a walk of the same cost in $\widehat Z$. Conversely, replace each excursion into the other piece by the segment joining its entry and exit on the cut. This costs no more, since the segment attains the developed lower bound. Thus neither piece admits a shortcut through the other. Every walk between pieces meets the cut. Splitting there gives the lower bound. Concatenating paths through any cut point gives the upper bound. Continuity on $[0,1]$ gives attainment.
\end{proof}

\clearpage
\phantomsection\label{sec:gluing}
\pdfbookmark[3]{Gluing along a tight diagonal}{gluing}
\subsection*{Gluing along a tight diagonal}
Both pieces use the full label set $I$ and its ultrametric $b$. Equip $\Delta_I$ with the metric $d_b(u,v)=N_b(u-v)$. Even a label absent from one piece has a coordinate in its target.

\begin{insThm}[Gluing]\label{thm:gluing}
Let $Z$ be a positive admissible disk with a tight diagonal $ij$. Insert it by Theorem~\ref{thm:insert} and cut as on page~\pageref{sec:split}. Both pieces are admissible. Given a coordinate map on each piece with affine traces on its tight boundary sides, there is a unique coordinate map on $\widehat Z$ with those two restrictions. It is affine on the cut and on every tight outer side. A coordinate map on $Z$ realizes the same values everywhere on the outer boundary.
\end{insThm}
\begin{proof}
For corners $u,v$ of $L$, Lemma~\ref{lem:seammetric} and Theorem~\ref{thm:insert} give
\[
 d_L(u,v)=d_{\widehat Z}(u,v)=d_Z(u,v)\ge b_{uv}.
\]
The same holds on $R$. In particular, both copies of the new side have length $b_{ij}$. Original sides retain their lengths and caps. The new side may be capped at $b_{ij}$.

Write $f,g$ for the maps on $L,R$. At the common point $z_L(t)=z_R(1-t)$ in $\widehat Z$, the closing side of $L$ runs from $j$ to $i$ and has parameter $1-t$. The closing side of $R$ runs from $i$ to $j$ and has parameter $t$. Thus for every $t\in[0,1]$,
\[
 f(z_L(t))=(1-t)e_{\ell(i)}+t e_{\ell(j)}=g(z_R(1-t)).
\]
The pieces cover $\widehat Z$ and meet exactly along that segment, so these values define a unique map $\psi$ with the stated restrictions. For $x\in L$ and $y\in R$, take a minimizing $t$ in Lemma~\ref{lem:seammetric}. The triangle inequality at the common value gives
\[
 \begin{aligned}
 N_b(\psi(x)-\psi(y))
 &\le N_b(f(x)-f(z_L(t)))+N_b(g(z_R(1-t))-g(y))\\
 &\le K\bigl(d_L(x,z_L(t))+d_R(z_R(1-t),y)\bigr)=K d_{\widehat Z}(x,y).
 \end{aligned}
\]
Pairs in one piece satisfy the bound by isometry. Each outer side, including $n-1$ to $0$, occurs on exactly one arc with its original direction. Thus $\psi$ has the required corner values and tight traces. Prescribe its full outer boundary function in Theorem~\ref{thm:insert} with target $(\Delta_I,d_b)$ and bound $K$. Since the corner table is unchanged, the same outer sides are tight on $Z$. The transferred map retains even the values on slack sides. Uniqueness holds on $\widehat Z$ for fixed $f,g$.
\end{proof}

\lead{Induction hypothesis} Assume Theorem~\ref{thm:disk} for positive disks with fewer than $n$ corners over $(I,b)$. Both maps in Theorem~\ref{thm:gluing} then exist. It remains to force a tight diagonal at a positive selected minimum with $n\ge4$.

\subsection*{Variation when no diagonal is tight}
\phantomsection\label{sec:walks}
Suppose all diagonal bounds are strict. They remain strict near the current positions $p$ by Section~\ref{sec:limits}. For each $u<v$ split the old geodesic at corners and into finitely many nonzero steps in closed faces. Transport their endpoints to $q$ by fixed barycentric coordinates. The steps still join. Their lengths are smooth near $p$, being norms of affine differences nonzero there. Their sum $L_{uv}(q)$ satisfies
\begin{equation}\label{eq:upper}
 Q(q)\le\widetilde Q(q):=\sum_{u<v}a_{uv}L_{uv}(q)^2,\qquad Q(p)=\widetilde Q(p).
\end{equation}
Thus $\widetilde Q$ has a constrained minimum at $p$ even if the shortest paths change.

\clearpage
\phantomsection\label{sec:transport}
\pdfbookmark[3]{First variation of a transported walk}{transported-walk}
\subsection*{First variation of a transported walk}

\lead{Cancellation at a crossing} Consider one piece between successive corners $i,j$ of the old route from $u$ to $v$. Along a motion $q(t)$ with $q(0)=p$ and $\dot q(0)=h$, denote its transported subdivision points by $x_0(t),\ldots,x_m(t)$ in the development. Each $x_r(t)=\sum_k\lambda_{rk}q_k(t)$ uses fixed barycentric weights. In particular $x_0(t)=q_i(t)$ and $x_m(t)=q_j(t)$. At $t=0$ every step has the same unit direction $e_{ij}=(p_j-p_i)/|p_j-p_i|$.

\fig{transport}{.93}{The midpoint $x$ of the shared edge $ab$ stays at the same edge parameter. Raising $a$ and $b$ bends the orange walk. The dashed chord is shorter, yet both lengths have the same derivative at the original placement.}

With $\dot x_r=\dot x_r(0)$, the derivative of the transported length telescopes to the endpoint term
\[
 \left.\frac{\mathrm d}{\mathrm dt}\right|_{t=0}
 \sum_{r=1}^{m}|x_r(t)-x_{r-1}(t)|
 =\sum_{r=1}^{m}\ip{e_{ij}}{\dot x_r-\dot x_{r-1}}
 =\ip{e_{ij}}{h_j-h_i}.
\]
Thus the velocity of each extra subdivision point cancels. A change of direction at a corner is allowed because the calculation stops there.

\lead{Coefficients of the differential} Put $s_{ij}(q)=|q_j-q_i|^2$ and $d_{uv}=d_Z(u,v)$. On this piece $d_{ij}=|p_j-p_i|>0$. Since $L_{uv}(p)=d_{uv}$, the contribution of the piece to the derivative of $a_{uv}L_{uv}^2$ in \eqref{eq:upper} is
\[
 2a_{uv}d_{uv}\ip{e_{ij}}{h_j-h_i}
 =a_{uv}\frac{d_{uv}}{d_{ij}}\,\mathrm d s_{ij}(p)[h].
\]
Let $R_{uv}$ be the set of unordered pairs of consecutive corners along that geodesic. No pair occurs twice. Reversing the direction of a piece leaves its contribution unchanged. Consequently
\[
 \mathrm d\widetilde Q(p)=\sum_{i<j}\tau_{ij}\,\mathrm d s_{ij}(p),
 \qquad
 \tau_{ij}=\sum_{\substack{u<v\\\{i,j\}\in R_{uv}}}
 a_{uv}\frac{d_{uv}}{d_{ij}} .
\]

In addition to the visible diagonals of Section~\ref{sec:station}, count boundary sides as visible. If the interior of a piece meets an open side, straightness in a half-disk chart forces it to follow the side until a corner in each direction. Thus every piece is visible. Conversely, by uniqueness, a visible pair occurs on its own route. Thus $\tau_{ij}\ge a_{ij}>0$ for visible pairs and $\tau_{ij}=0$ otherwise.

\lead{Boundary lengths} The squared side lengths $s_e$ have independent differentials. A dependence would balance forces along the boundary cycle. One nonzero coefficient would force the next side to be collinear with nonzero coefficient, and so on around the cycle, contrary to positive face areas. We may vary all vertices since translation restores $p_0=0$ without changing lengths.

\clearpage
\subsection{Equilibrium and moments about a boundary point}\label{sec:moments}
By the submersion theorem, complete the squared side lengths $s_e$ to local coordinates. With all $s_e$ fixed, the remaining coordinates vary freely near $p$ since the diagonal constraints are strict. The corresponding derivatives of $\widetilde Q$ therefore vanish by \eqref{eq:upper}. Put $\eta_e=\partial\widetilde Q/\partial s_e$ at $p$. If the lower bound on side $e$ is slack, we may decrease $s_e$ alone, even at its upper cap. Hence $-\eta_e\ge0$.

In $\mathrm d\widetilde Q-\sum_e\eta_e\,\mathrm d s_e=0$, put $\sigma_{ij}=\tau_{ij}$ off the boundary and $\sigma_e=\tau_e-\eta_e$ on it. Equating coefficients of vertex displacements gives
\begin{equation}\label{eq:stress}
 \sum_j \sigma_{ij}(p_j-p_i)=0\qquad\text{at every vertex }i .
\end{equation}
Visible diagonals and sides with slack lower bound have positive stress. Invisible pairs have zero stress.

\begin{lemma}[Moments across a cut]\label{lem:moments}
These conditions force all angles to be $<\pi$.
\end{lemma}
\begin{proof}
At angle $\pi$ the inward normal component in \eqref{eq:stress} is positive. The sides are tangent, every interior chord contributes positively and the first incident triangle supplies one.

At a corner $v$ of angle greater than $\pi$, continue a side $uv$ straight through $v$ to the first boundary point $q$. This geodesic separates the disk into two pieces. Set $p_v=(0,0)$ and $p_q=(\ell,0)$, choosing axes so the sector swept from $vu$ to $vq$ through angle $\pi$ lies above the axis. Let $S$ consist of vertices on the open boundary arc from $v$ to $q$ through $u$.

\fig{moment}{.80}{Forces from $i$ toward $v$ and $j$ have positive moments about $q$. The upper side of the cut is defined locally along $vq$, even if other sheets overlap it.}

Sum moments about $q$ in \eqref{eq:stress} over $S$. Internal pairs cancel by symmetry, leaving
\begin{equation}\label{eq:moment}
 0=\sum_{i\in S,\,j\notin S}\sigma_{ij}\det(p_i-p_q,p_j-p_i).
\end{equation}
The side $uv$ and any side through $q$ have zero moment. These account for all boundary terms. Chords ending at $q$ also contribute zero. Any remaining visible chord either ends at $v$ or joins opposite open arcs and crosses the cut. A second intersection or a tangency would force a shared segment by uniqueness and local straightness. Such a segment would continue to both ends of the cut, which is impossible for a chord from $S$.

The side containing $S$ develops locally above the cut along its whole interior, by continuity of the oriented charts. At a crossing $(r,0)$ the chord leaves this side, so $(p_j-p_i)_y<0$. This also holds at $r=0$ for a chord ending at $v$ from this sector. Thus
\[
 \det(p_i-p_q,p_j-p_i)=(r-\ell)(p_j-p_i)_y>0 .
\]
The first triangle along $vu$ supplies a chord to $v$ in this sector, since its angle there is less than $\pi$. The other endpoint lies in $S$ as the chord cannot cross $vq$ again. Thus the sum in \eqref{eq:moment} is positive, a contradiction.
\end{proof}

\clearpage
\subsection{The stress form and variation of a diagonal}\label{sec:convex}
By Lemma~\ref{lem:moments} the exterior turns are positive. They sum to $2\pi$ by the angle sum over the $n-2$ faces. The development is therefore a strictly convex polygon. Indeed the signed distance to the line of any side first increases then decreases along the remaining walk, keeping all other vertices on its inner side. The positive faces cover the polygon once by winding number.

At any vertex, project \eqref{eq:stress} onto the inward normal of one incident side. The other side has strictly positive projection and every diagonal has positive projection. The coefficient of the other side must therefore be nonpositive. Both sides at every vertex are tight. For $n=3$ we are done by Section~\ref{sec:triangle}.

\begin{lemma}[Sign of the stress form]\label{lem:stress}
On a strictly convex polygon with equilibrium \eqref{eq:stress} and nonnegative diagonal stresses, $\sum_{i<j}\sigma_{ij}(z_i-z_j)^2\le0$ for every real vector $z$.
\end{lemma}
\begin{proof}
Translate $p_0$ to the origin and take axes so $p_i=s_i(1,t_i)$, $s_i>0$, $t_1<\cdots<t_{n-1}$. Such axes exist because the rays from $p_0$ lie in a sector of angle $<\pi$. Subtract $z_0$ from all entries, put $u_i=z_i/s_i$ for $i>0$ and $A_{ij}=\sigma_{ij}s_i s_j$. First-coordinate equilibrium yields
\[
 \sum_{i<j}\sigma_{ij}(z_i-z_j)^2
 =\sum_{1\le i<j}A_{ij}(u_i-u_j)^2 .
\]
Indeed $s_i\sum_j\sigma_{ij}=\sum_{j>0}\sigma_{ij}s_j$ gives the diagonal coefficients, and the mixed terms agree. Subtract $t_i$ times first-coordinate equilibrium from second-coordinate equilibrium and multiply by $s_i$. Summing over $1\le i\le k$ cancels pairs on the same side of the cut, leaving
\[
 \sum_{1\le i\le k<j} A_{ij}(t_j-t_i)=0\qquad(1\le k\le n-2).
\]
For $1\le i<j$ the Cauchy--Schwarz inequality gives
\[
 (u_j-u_i)^2\le(t_j-t_i)\sum_{k=i}^{j-1}
 \frac{(u_{k+1}-u_k)^2}{t_{k+1}-t_k}.
\]
Equality holds for adjacent pairs, the only pairs with possibly negative coefficients. Multiply by $A_{ij}$ and sum. For each $k$, the coefficient of $(u_{k+1}-u_k)^2/(t_{k+1}-t_k)$ on the right is precisely the vanishing cut sum above.
\end{proof}
\lead{Variation at the minimum} For $n\ge4$ retriangulate the convex minimizer as a fan from $0$. This leaves its metric unchanged, and all triangulations are allowed in $\mathcal A$. Vary the length of $02$, keeping the boundary lengths and all other fan lengths fixed. The two affected triangles have strict triangle inequalities, so they can be reconstructed after a small decrease of $02$. Gluing along the fan gives a continuous variation. Strict convexity and the finitely many strict internal inequalities persist. For displacement $h_i=p'_i-p_i$, we may use $\sigma$ in place of $a$ in the energy difference. Indeed, fixed sides contribute zero and $\sigma_{ij}=a_{ij}$ on diagonals because every route is now a single straight segment. Equilibrium cancels the linear terms. Applying Lemma~\ref{lem:stress} in each coordinate gives
\[
 Q(p')-Q(p)=\sum_{i<j}\sigma_{ij}|h_i-h_j|^2\le0 .
\]
Minimality gives equality, contradicting the tie-break on $02$. Thus every positive selected minimum with $n\ge4$ and positive weights has a tight diagonal. By Theorem~\ref{thm:gluing} it has a coordinate map with all tight boundary traces, assuming the smaller positive cases.

\clearpage
\section{From minimizers to a common extension}\label{sec:mix}
Fix a positive admissible $n$-corner input $X$. Assume Theorem~\ref{thm:disk} for smaller positive inputs over the same label space. Keep the labels and side caps fixed. A weighted minimum can improve one diagonal at the expense of another. A single average will control \emph{all} pairs.

\subsection{Simultaneous domination of squared distances}\label{sec:domination}
Write $J$ for the directed boundary sides tight in $X$, including $(n-1,0)$ if tight. On $J$ the lower bound equals the cap, so these sides stay tight throughout $\mathcal A$. Call $Z\in\mathcal A$ \emph{good} if it admits a coordinate map with the prescribed affine traces on $J$. Put
\[
 q(Z)=\bigl(d_Z(i,j)^2\bigr)_{i<j},\qquad
 \mathcal B=\{q(Z): Z\in\mathcal A\text{ is good}\}.
\]

\lead{Compactness with maps} Fix a triangulation $T$. Pair each normalized placement $p$ from Section~\ref{sec:limits} with a field $F\colon S_T\to\Delta_I$. The simplex is compact for the cut metric since $N_b$ is a norm on a finite-dimensional space of differences. With pointwise convergence of fields, compactness of the pairs follows by the product theorem. For fixed $x,y\in S_T$ the condition
\[
 N_b(F(x)-F(y))\le K\rho_p(x,y)
\]
is closed by continuity of evaluation and uniform stability of the distances. The prescribed values at the corners and at every fixed barycentric parameter on a side in $J$ are closed conditions too. Intersect all these tests.

If $\rho_p(x,y)=0$, the bound gives $F(x)=F(y)$. Hence the field descends uniquely to the quotient, with every required value and the same constant. Conversely a good map pulls back to such a field. Taking the continuous image $(p,F)\mapsto q(X_p)$ and the finite union over $T$ proves compactness of $\mathcal B$.

\lead{Why the set of sides is fixed} Take $A=(0,0)$, $B=(1,0)$, $C_h=(2,h)$, with labels $1,0,1$ at unit label distance and caps from $h=1$. For $0<h\le1$ only $AB$ is tight. With $z$ the horizontal coordinate, take weights $(1-r(z),r(z))$ where
\[
 r(z)=\min\{1,\max\{1-z,\tfrac{11}{10}(z-1)\}\}.
\]
For two labels the cut distance is the absolute change in $r$. The bound follows from $11/10\le K$, and the trace on $AB$ is affine. At $h=0$ the side $BC_0$ becomes tight. Its midpoint has weight $11/20$ at label one, whereas affinity requires $1/2$.
\fig{trace}{.84}{The same field works at every height for the fixed input sides. On $BC_h$ its weight (orange) differs from the affine trace (dashed). Requiring traces on every side tight in the varying disk would give a set of pairs that is not closed.}

\clearpage
\phantomsection\label{sec:separation}
\pdfbookmark[3]{One family for all corner pairs}{simultaneous-family}
\subsection*{One family for all corner pairs}
\begin{prop}[Simultaneous domination]\label{prop:mixture}
Under the induction hypothesis, there are good disks $Z_1,\ldots,Z_m$ and numbers $\lambda_k>0$ with $\sum_k\lambda_k=1$ and $m\le 1+n(n-3)/2$ such that
\begin{equation}\label{eq:avg}
 \sum_{k=1}^m\lambda_k d_{Z_k}(i,j)^2\le d_X(i,j)^2
 \qquad\text{for every pair }i,j.
\end{equation}
\end{prop}
\begin{proof}
We first obtain a good minimizer for each nonnegative linear objective. A separation argument will then give one convex combination, independent of the objective.

\lead{Positive coefficients} Fix $a_{ij}>0$ for every $i<j$. Select a minimum of \eqref{eq:Q} with the tie-break of Section~\ref{sec:station}. We claim that this minimum is good. For a positive triangle the stationarity argument forces all sides tight, since there are no diagonals. Apply Section~\ref{sec:triangle}. For a positive minimum with $n\ge4$, Section~\ref{sec:convex} supplies a tight diagonal and Theorem~\ref{thm:gluing} gives the map from the two smaller positive cases.

For a degenerate minimum, use the reduction on page~\pageref{sec:reduction}. Once the number of corners drops, any positive case required by the reduction is smaller than $X$. Flips alone may instead lead to a positive presentation of the original size. Restore the original cyclic numbering. Every corner distance, including the tie-break distance, is unchanged. Thus the result is still a selected minimum and the preceding positive argument applies. Transfer the map back across the flips. This proves the claim without using the induction hypothesis at size $n$.

\lead{Nonnegative coefficients} Setting every coefficient to one shows that $\mathcal B$ is nonempty. For $a\ge0$, choose $v\in\mathcal B$ minimizing $a\cdot v$. Let $Z_\epsilon$ be a good minimum for $a+\epsilon\one$, with $\epsilon>0$. Since $q(Z_\epsilon)\ge0$, every $W\in\mathcal A$ satisfies
\[
 a\cdot v\le a\cdot q(Z_\epsilon)
 \le (a+\epsilon\one)\cdot q(Z_\epsilon)
 \le (a+\epsilon\one)\cdot q(W).
\]
Let $\epsilon\downarrow0$ and take $W$ to be the translated input. Thus, writing $x=q(X)$,
\[
 \min_{v\in\mathcal B} a\cdot v \le a\cdot x\qquad(a\ge0).
\]

\lead{Separation} Put $H=\operatorname{conv}(\mathcal B)$ and $U=H+\R_+^{\binom n2}$. Writing $d=\binom n2$, Carath\'eodory's theorem expresses $H$ as the continuous image of $\mathcal B^{d+1}$ times the compact simplex of $d+1$ weights. Thus $H$ is compact. For $c\in H$ the closest point to $x$ above $c$ is the coordinatewise maximum $x\vee c$. Minimizing over $c$ gives a nearest point $y\in U$ with $y\ge x$. If $x\notin U$, take $a=y-x$. For $z\in U$ and $0<t<1$, convexity and minimality give
\[
 0\le \frac{\|y+t(z-y)-x\|_2^2-\|y-x\|_2^2}{t}
 =2a\cdot(z-y)+t\|z-y\|_2^2.
\]
Letting $t\downarrow0$ yields $a\cdot(z-y)\ge0$. It follows that
\[
 a\cdot z\ge a\cdot y=a\cdot x+\|a\|_2^2>a\cdot x,
\]
contradicting the preceding bound since $\mathcal B\subset U$. Hence some $c\in H$ satisfies $c\le x$.

\lead{Number of factors} Project $c$ onto the $n(n-3)/2$ diagonal coordinates. Carath\'eodory's theorem in this space gives the stated support bound after zero weights are discarded. Lift each chosen vector to a good disk. This preserves the diagonal averages. Each side already satisfies its cap in every factor. Symmetry and $d(i,i)=0$ give \eqref{eq:avg} for all ordered pairs.
\end{proof}

\clearpage
\subsection{Pullback from the product}\label{sec:product}
Choose the family of Proposition~\ref{prop:mixture}, together with one good map $\phi^k$ on each $Z_k$. We first construct a target for Lemma~\ref{lem:extend}.

\lead{The geometry of a collapsed factor} Each projected face is a compact convex Euclidean triangle, segment or point with its induced metric. Let $E$ be the image of a listed diagonal. If $u,v$ have representatives on opposite sides, every walk between them meets the abstract edge, since each step lies in a face on one side. Thus
\[
 d(u,v)=\min_{z\in E}\{d(u,z)+d(z,v)\}.
\]
Compactness gives the minimum, which bounds every walk length from below. Taking the infimum gives one inequality and the triangle inequality gives the other. If $u=v$ the minimum is zero, so the point lies in $E$. Hence the projected sides intersect exactly in $E$, even for a collapsed edge. This argument uses all ambient walks and applies at every gluing in the triangle tree. Each attaching edge is geodesic by the same-face distance formula, hence convex by uniqueness of geodesics in the pieces already assembled. Convex gluing \cite[Chap.~II.11]{BH} gives the \cat{} comparison. The finite union of compact projected faces is compact.

\lead{A common geodesic parameter} Equip $Y=\prod_{k=1}^m Z_k$ with
\[
 d_Y(u,v)=\left(\sum_k\lambda_k d_{Z_k}(u_k,v_k)^2\right)^{1/2}.
\]
Positivity separates points and Minkowski's inequality gives the triangle inequality. This metric induces the finite product topology, so $Y$ is compact. The tuple $p(t)=([u_k,v_k]_t)_k$ satisfies $d_Y(p(s),p(t))=|s-t|d_Y(u,v)$. Multiply \eqref{eq:cn} in each factor by $\lambda_k$ and sum. This gives \eqref{eq:cn} in $Y$, proving the product comparison directly \cite[Chap.~II.1]{BH}.

\lead{One extension} By \eqref{eq:avg} the map sending a corner to its tuple of copies is nonexpanding. Lemma~\ref{lem:extend} gives a nonexpanding extension $G=(G_k)\colon X\to Y$. Set
\[
 \phi(x)=\sum_k\lambda_k\phi^k(G_k(x)).
\]
The weights sum to one, so $\phi$ takes probability values and interpolates the corners. By the triangle inequality and weighted Cauchy--Schwarz,
\[
 \begin{aligned}
 N_b(\phi(x)-\phi(y)) &\le K\sum_k\lambda_k d_{Z_k}(G_k(x),G_k(y))\\
 &\le Kd_Y(G(x),G(y))\le Kd_X(x,y).
 \end{aligned}
\]
The normalization is used in the second line. Indeed, with $r_k=d_{Z_k}(G_k(x),G_k(y))$,
\[
 \left(\sum_k\lambda_k r_k\right)^2
 \le\left(\sum_k\lambda_k\right)\left(\sum_k\lambda_k r_k^2\right)
 =d_Y(G(x),G(y))^2 .
\]
A single projection can expand distances.

\lead{Tight sides} For $(i,j)\in J$ all factor lengths equal $L=d_X(i,j)$. At fraction $t$ on this side the image has distances at most $tL$ and $(1-t)L$ from the two endpoint tuples. Their distance is $L$, so both bounds are equalities. Uniqueness of the product geodesic forces parameter $t$ in every factor. Each trace is therefore $(1-t)e_{\ell(i)}+te_{\ell(j)}$, as is their average.

Strong induction from three corners proves the positive case. Section~\ref{sec:limits} now gives Theorem~\ref{thm:disk} for all weakly oriented presentations.\hfill$\square$

\clearpage
\subsection{An explicit mixture for a square}\label{sec:square}
Let $Q=[0,1]^2$ have vertices $A=(0,0)$, $B=(1,0)$, $C=(1,1)$ and $D=(0,1)$ in cyclic order. Every pair of distinct vertices has bottleneck distance one. Both diagonals have length $\sqrt2$, so neither is tight. Cutting along either diagonal would leave the two pieces without a prescribed common trace.

\lead{Two choices of a tight diagonal} Map $Q$ onto two unit rhombi by
\[
 G_\pm(s,t)=\bigl(s\pm t/2,\sqrt3\,t/2\bigr).
\]
In the first rhombus the short diagonal joins the images of $B,D$. In the second it joins the images of $A,C$. Each short diagonal splits its rhombus into two tight equilateral triangles.
\fig{rhombi}{.9}{Squared lengths of $AC$ and $BD$, in that order. The orange diagonals have length one. Neither rhombus controls both diagonals of the square, but their mean squared lengths agree with those of the square.}

In fact the product map of Section~\ref{sec:mix} is an isometry in this example. For all $x,y\in Q$,
\[
 \tfrac12 |G_+(x)-G_+(y)|^2+\tfrac12 |G_-(x)-G_-(y)|^2=|x-y|^2,
\]
since the mixed terms have opposite signs.

\lead{The two coordinate maps} Write $x=(s,t)$. A probability vector on $A,B,C,D$ with barycenter $x$ has the form
\[
 w_r(x)=(1-s-t+r,\ s-r,\ r,\ t-r),\qquad
 \underbrace{\max(0,s+t-1)}_{r_+(x)}\le r\le
 \underbrace{\min(s,t)}_{r_-(x)}.
\]
Here $r$ is the mass at $C$. The affine maps $G_\pm$ preserve the barycentric identity. At the lower endpoint either $A$ or $C$ has zero mass, as required by the split along $BD$. At the upper endpoint either $B$ or $D$ has zero mass, as required by the split along $AC$. Thus the two endpoints give precisely the pullbacks of the piecewise barycentric maps.

Let $\pi_Q$ denote Euclidean nearest-point projection onto $Q$. Define $\phi$ on the whole plane by
\[
 \phi(z)=\tfrac12\bigl(w_{r_+(x)}(x)+w_{r_-(x)}(x)\bigr),
 \qquad x=\pi_Q(z).
\]
On each side the interval for $r$ collapses to a point, giving the required affine trace. At the center the two maps use disjoint pairs of vertices and their average gives each vertex mass $1/4$.

\begin{prop}[Exact constant for the square mixture]\label{prop:square}
For this $\phi$ the least Lipschitz constant in the cut norm, or equivalently in $W_{1,b}$, is $\sqrt5/2<2/\sqrt3$. The pair $(0,0)$ and $(1/4,1/8)$ attains the bound.
\end{prop}

\clearpage
\phantomsection\label{sec:squareproof}
\pdfbookmark[3]{The exact Lipschitz constant of the square mixture}{square-proof}
\begin{proof}[Proof of Proposition~\ref{prop:square}]
Projection is nonexpanding and fixes $Q$, so it suffices to compute the constant on $Q$. Since $b_{ij}=1$ for $i\ne j$, Section~\ref{sec:operator} gives
\[
 W_{1,b}(\mu,\nu)=N_b(\mu-\nu)=\tfrac12\norm{\mu-\nu}_1 .
\]
Group opposite vertices together. Put $u=s+t-1$, $v=s-t$ and $d=\phi_A+\phi_C$. The formulas for $w_r$ give
\[
 \phi_C-\phi_A=u,\qquad \phi_B-\phi_D=v,\qquad
 d=1-s-t+r_++r_-=\tfrac12(1+|u|-|v|).
\]
For $x,y\in Q$ write $\Delta f=f(x)-f(y)$ and set $a=|\Delta u|$, $c=|\Delta v|$. Then $|\Delta d|\le(a+c)/2$ and $a^2+c^2=2|x-y|^2$. The opposite pairs have sums $d$ and $1-d$. Applying $|\alpha|+|\beta|=\max\{|\alpha+\beta|,|\alpha-\beta|\}$ to their changes gives
\[
\begin{aligned}
 N_b(\phi(x)-\phi(y))
 &=\tfrac12\bigl(\max\{|\Delta d|,a\}+\max\{|\Delta d|,c\}\bigr)\\
 &\le \tfrac14\bigl(3\max\{a,c\}+\min\{a,c\}\bigr)\\
 &\le \tfrac{\sqrt{10}}4\sqrt{a^2+c^2}=\tfrac{\sqrt5}{2}|x-y|.
\end{aligned}
\]
The last inequality is Cauchy--Schwarz. At $x=(0,0)$ and $y=(1/4,1/8)$ we have $\phi(x)=e_A$ and $\phi(y)=(11,3,1,1)/16$. The cut distance is $5/16$ and $|x-y|=\sqrt5/8$, giving equality.
\end{proof}
The equality pair proves sharpness for this map. Whether a different field with the same four side traces could have a smaller constant is a separate question. Corollary~\ref{cor:square} uses this map to bound network length.

\subsection{Cutting the plane along eligible edges}\label{sec:plane}
\lead{Proof of Theorem~\ref{thm:main}} Put $H=\operatorname{conv}P$. We first show why every required segment can be kept in one triangulation. In the noncollinear case we will cut along these segments, apply Theorem~\ref{thm:disk} and match the traces. The last step treats a line separately.

\lead{The cut criterion and ties} A pair $AB$ is eligible exactly when it is shortest across some cut. Indeed, the sites reachable from $A$ by strictly shorter steps then omit $B$, and no shorter edge leaves this set. Conversely, any chain joining opposite sides must cross the cut. Hence every nontrivial cut has an eligible edge, giving connectivity.

If $AB$ is shortest across a cut, add it to an MST missing it. The resulting cycle contains another edge across the cut. Removing that edge gives an MST containing $AB$. Conversely, deleting any edge of an MST defines a cut across which no edge can be shorter. This proves the union assertion in Section~\ref{sec:intro} even when several edges tie for shortest.

\lead{An empty disk} For eligible $AB$ put $Q(X)=\ip{X-A}{X-B}$. If a third site $X$ lies in the closed disk with diameter $AB$, then
\[
 |X-A|^2+|X-B|^2=|A-B|^2+2Q(X)\le |A-B|^2.
\]
Both steps through $X$ are strictly shorter, contradicting eligibility. In particular no other site lies on the segment.

Let $S$ be a set of sites on a circle with center $O$, radius $r$ and no site in its open disk. The function $Q(X)-(|X-O|^2-r^2)$ is affine. It is nonpositive on $[A,B]$, and nonnegative at the sites of $S$, strictly so except possibly at $A,B$. If $\operatorname{conv}S$ meets the open segment, a convex combination giving that point must use both $A$ and $B$. Thus $S$ contains both. Applied to a second eligible diameter, this also rules out crossings and overlaps of distinct eligible edges.

\clearpage
\phantomsection\label{sec:lift}
\pdfbookmark[3]{A triangulation containing every eligible edge}{plane-lift}
\subsection*{One triangulation for all ties}
Assume that the sites contain a noncollinear triple. It suffices to cover $H$ by a triangulation with empty open circumdisks. The triangle covering the midpoint of an eligible segment must contain its two endpoints as vertices, by the preceding argument. We give the construction, including collinear sites on the hull boundary. For background on constrained triangulations see \cite{tri}.

\lead{Perturb only the heights} Set $h_i=|p_i|^2$. For a noncollinear triple $T$ let $L_T^h$ be the affine function interpolating its heights. Call $T$ lower if every gap $h_j-L_T^h(p_j)$ is nonnegative. Choose new heights $w_i$ for which every gap with $j\notin T$ is nonzero and every originally negative gap stays negative. To do so, process the finitely many tests in turn. If a gap vanishes, raise its fourth height by a positive amount small enough to preserve all currently nonzero signs. That gap increases by exactly the chosen amount.

Every lower triple for $w$ is lower for $h$. Writing $L_T^h(X)=2\ip{O}{X}+c$ gives
\[
 h_j-L_T^h(p_j)=|p_j-O|^2-(c+|O|^2).
\]
Thus no site lies strictly inside its original circumcircle. A fourth site cannot belong to the closed triangle, since each point of the triangle other than a vertex is strictly inside the disk. Cocircular sites outside the triangle cause no difficulty.

\lead{Coverage by lower triangles} An affine minorant $f$ satisfies $f(p_i)\le w_i$ for all $i$. Given an affine $g$ positive at some site, replace $f$ by $f+tg$, where
\[
 t=\min_{g(p_i)>0}\frac{w_i-f(p_i)}{g(p_i)} .
\]
This keeps a minorant and makes contact at a minimizing site. Start at the minimum constant height. Keep one contact fixed and tilt toward another site, then keep the line of these two contacts fixed and tilt toward a site off that line. This produces a lower triangle. The new heights ensure there are exactly three contacts.

For $X\in H$ maximize $L_T^w(X)$ over the lower triangles. If $X$ lies outside the maximizing triangle, take an affine $g$ zero on a separating side, positive at $X$ and negative at the opposite vertex. If it were nonpositive on every site, it would be nonpositive throughout $H$. Thus $g$ is positive at some site. All such sites have strict gaps. The tilt has $t>0$ and gives a lower triangle with larger value at $X$, a contradiction.

\lead{Intersections and incidence} Expose any subface by lowering the interpolant slightly at the omitted vertices of its triangle, preserving the other contacts and all strict gaps. Two such minorants agree wherever the two cells meet, since each dominates the other on its own cell. In a convex representation of an intersection point, every vertex of positive weight must then be a common contact. The intersection is exactly the convex hull of the shared vertices.

Tilting about an exposed edge gives a triangle on each side occupied by sites. Two triangles on the same side would overlap in their interiors near the edge. Coverage gives every site as a vertex. On a supporting line the triangles meet the line in vertices or whole sides, so every gap between consecutive boundary sites is a side. In particular this argument retains boundary sites even when several lie on a single line.

For each eligible $AB$ we can now use the triangle containing $(A+B)/2$ in the empty-circle argument on page~\pageref{sec:plane}. Both $A$ and $B$ occur among its three vertices. The same triangulation works for every eligible pair, independently of any choice of spanning tree.

\clearpage
\phantomsection\label{sec:forest}
\pdfbookmark[3]{Why the retained dual is a forest}{plane-forest}
\subsection*{Why the retained dual is a forest}
Use one dual vertex for each triangle, with no vertex for the exterior. Retain an adjacency precisely across an ineligible interior side. We prove that every retained edge is a bridge. The argument uses only the intersection and incidence rules just proved and connectivity of the eligible graph.

\lead{A potential on the sites} Assign an integer $d(i,j)=-d(j,i)$ to every oriented triangulation edge. Suppose its counterclockwise sum around each triangle is zero. We claim that there is a function $g$ on the sites with
\begin{equation}\label{eq:primal}
 d(i,j)=g(j)-g(i).
\end{equation}
Order the sites by a linear function $h(x,y)=x+ty$ taking distinct values there. Only finitely many $t$ are forbidden. Process the sites in increasing order. When $v$ is added, each lower neighbor $a$ prescribes
\[
 g(v)=g(a)-d(v,a).
\]
If there is none, set $g(v)=0$. For lower neighbors $a,c$ in one triangle with $v$, the triangular sum and the equation on $ac$ give
\[
 d(v,c)-d(v,a)=d(a,c)=g(c)-g(a).
\]
The two prescriptions for $g(v)$ agree. We must check this even when two lower neighbors share no triangle with $v$.

\lead{Agreement around a vertex} Take a ball about $v$ meeting only triangles incident to it. Such a ball exists because the other finitely many triangles are closed and omit $v$. Pick points in this ball in the relative interiors of two descending edges, strictly below $v$. Their joining segment lies in the ball, in $H$ and in the strict lower half-plane.

Each triangle meeting this segment has a lower vertex, since $h$ is affine. Give the triangle the value prescribed by any such vertex. If two of these triangles meet at a point of the segment, that point lies in the convex hull of their common vertices. At least one common vertex is lower, so their prescriptions agree. The segment has a finite closed cover by its intersections with the triangles. Grouping by value would separate the segment into disjoint closed sets if there were two different values. Thus the prescriptions agree all the way between the two edges. This proves \eqref{eq:primal} by induction.

\lead{Signed crossings} For one dual step from triangle $U$ to triangle $V$, orient the crossed side with $U$ to the left. Give it value $+1$, its reverse $-1$, and all other edges zero. Its counterclockwise sum on a triangle $T$ is
\[
 \one_{\{T=U\}}-\one_{\{T=V\}},
\]
by uniqueness of the incident face on each side. Add these assignments along a closed retained walk. The triangle sums telescope to zero and the resulting $d$ vanishes on every eligible edge.

By \eqref{eq:primal}, the potential $g$ is constant along the connected eligible graph, hence on all sites. Thus every signed crossing count vanishes. If a retained adjacency had an alternative return path avoiding it, the resulting closed walk would cross its side just once. This contradiction proves the bridge assertion. Each connected component is therefore a finite tree, possibly a single triangle.

\clearpage
\phantomsection\label{sec:treesheet}
\pdfbookmark[3]{One polygonal disk for each tree}{plane-disk}
\subsection*{One polygonal disk for each tree}
For a tree of $m$ triangles, take a leaf as root and choose a side with no retained neighbor as the closing side. For a single triangle choose any side. Removing the root leaves at most two branches, one on each remaining side. Distinct nonempty branches are disjoint, since a path between them avoiding the root would form a cycle.

\lead{Number the occurrences} Give the closing side the endpoint indices $0,m+1$. Orient the root face counterclockwise as $(i,k,j)$, with closing side $j\to i$. If the two branch sizes are $m_L,m_R$ in that order, place $k$ at $q=m_L+1$. The two branches occupy the intervals
\[
 [0,q]\quad\text{and}\quad[q,m+1],\qquad m=1+m_L+m_R .
\]
Recurse with the same rule on each interval. An empty branch leaves a single boundary edge. The resulting pattern of Section~\ref{sec:limits} has $m+2$ corners, even if some site labels repeat. Its faces correspond bijectively to the original triangles, since each recursive step accounts for the root and partitions all other faces between its branches.

\fig{slit}{.94}{The octagon has one eligible spoke $OA$ (orange). Across the seven other spokes the triangles remain joined. The schematic at right opens the cut and shows the two occurrences $A_1,A_2$ of the same site. Both receive $e_A$.}

\lead{An example with a repeated label} Take the regular octagon of circumradius one with $A=(1,0)$, center the origin, and add $O=(1/4,0)$. The spoke $OA$ has length $3/4$, less than the common rim length $\sqrt{2-\sqrt2}$. All other spokes are longer than a rim side, as are all rim diagonals. For each rim edge, isolate an endpoint other than $A$ to see that it minimizes a cut. Isolating $O$ gives $OA$. Each remaining spoke can be replaced by steps via $A$ and around the rim, all strictly shorter. The fan therefore gives one path of eight triangles and a disk with ten corners.

\lead{Seams and boundary} Each parent and child traverse their common edge in opposite directions. The recursive construction pairs exactly the retained sides. A side is on the rim precisely when it is eligible or has no opposite triangle. The triangles at a fixed numbered corner form a connected chain through sides containing it, by the interval recursion. A repeated site label alone creates no identification.

Let $\ell$ send each occurrence to its site index. Each face has positive area and development preserves the length of each step in a face. Thus
\[
 b_{\ell(u),\ell(v)}\le |p_{\ell(u)}-p_{\ell(v)}|\le d_X(u,v).
\]
For an eligible side the side itself attains both bounds. Theorem~\ref{thm:disk} gives a coordinate map on each disk with the required trace on every copy of every eligible edge.

\clearpage
\phantomsection\label{sec:transfer}
\pdfbookmark[3]{Gluing on the hull and projection to the hull}{plane-glue}
\subsection*{Gluing on the hull and projection to the hull}
Choose one disk map per component, always with the original label set $I$ and the same $b$. Read its values on each closed planar triangle using the matching numbered face. Two points in a single face have intrinsic distance equal to their Euclidean separation, by the straight segment and the lower bound from development. The resulting map on each triangle thus has Lipschitz constant at most $K$ for $N_b$.

\lead{All intersections} At a vertex $p_i$, every copy gives $e_i$. Across an ineligible interior edge both faces use the same point of a single abstract side, so the two vectors agree even if the trace is nonlinear. On an eligible edge both faces use the prescribed trace. Reversing the order of the endpoints replaces $t$ by $1-t$ and leaves the vector unchanged. This includes the two sides of a cut in the same disk. These are all possible contacts. We obtain a well-defined map $\psi\colon H\to\Delta_I$, unique for the chosen disk maps.

\lead{A bound along a segment} More generally suppose $\psi$ is $L$-Lipschitz for $N_b$ on each member of a finite closed cover of $H$. For $x,y\in H$ put $\gamma(t)=(1-t)x+ty$ and
\[
 S=\{t\in[0,1]:N_b(\psi(x)-\psi(\gamma(t)))\le Lt|x-y|\}.
\]
Pull the cover back to $[0,1]$. Suppose $s\le t$ belong to one member and $s\in S$. By the triangle inequality,
\[
 \begin{aligned}
 N_b(\psi(x)-\psi(\gamma(t)))
 &\le Ls|x-y|+L|\gamma(t)-\gamma(s)|\\
 &= Ls|x-y|+L(t-s)|x-y|=Lt|x-y|.
 \end{aligned}
\]
Hence $t\in S$. This propagation step requires no prior continuity of $\psi$.

Since $0\in S$, take $u=\sup S$. The union of the members meeting $S$ is closed and contains $S$, hence contains $u$. Some member therefore contains both $u$ and an $s\in S$ with $s\le u$, proving $u\in S$. If $u<1$, the union of the members meeting $(u,1]$ also contains $u$ by closedness. This propagates the estimate to some $t>u$, a contradiction. Thus $1\in S$. This argument allows the segment to follow an edge or pass through a vertex.

Apply the result with $L=K$ to the closed triangles. The singleton partition in Section~\ref{sec:norm} gives $N_b(z)\ge\frac12(\min_{i\ne j}b_{ij})\norm z_1$ on zero-sum vectors, so the bound implies coordinate continuity.

\lead{Projection for either dimension} The finite hull is compact and convex. For $x\in\R^2$ choose a nearest $a\in H$. For $z\in H$ and $0<t<1$, the point $a+t(z-a)$ is in $H$. Minimality gives
\[
 0\le |x-a-t(z-a)|^2-|x-a|^2
      =-2t\ip{x-a}{z-a}+t^2|z-a|^2 .
\]
Divide by $t$ and let $t\downarrow 0$. We obtain $\ip{x-a}{z-a}\le0$, whence
\[
 |x-a|^2+|a-z|^2\le |x-z|^2.
\]
This proves uniqueness. Write $a=R(x)$ and $c=R(y)$. Adding the normal inequalities with $z=c$ and $z=a$, respectively, gives
\[
 |a-c|^2+|(x-a)-(y-c)|^2\le |x-y|^2 .
\]
Hence $R$ is nonexpanding and fixes $H$. The map $\phi=\psi\circ R$ preserves all sites and prescribed segments. For every cut $D$,
\[
 |F_D(x)-F_D(y)|\le N_b(\psi(R(x))-\psi(R(y)))\le K|R(x)-R(y)|\le K|x-y|.
\]
This proves \eqref{eq:main} for noncollinear sites.

\clearpage
\phantomsection\label{sec:gaps}
\pdfbookmark[3]{Collinear sites and the optimal constant one}{plane-line}
\subsection*{Collinear sites and the optimal constant one}
Suppose all sites lie on a line. In this case the prescribed traces determine the map on the entire hull, and the sharp Lipschitz constant drops to one.

\lead{Consecutive gaps} Take two sites at maximal distance. Every other site lies between them, since a site beyond either endpoint would increase that distance. Thus their segment is $H$. Call a pair a gap if the open segment between its sites contains no other site. Every eligible pair is a gap by the diameter argument.

Conversely, parametrize the line so that the ends of a gap have coordinates $0$ and $1$. All sites have parameter at most $0$ or at least $1$. The gap is shortest across the cut separating these two sets, so it is eligible. This works in either orientation and includes the two-site case.

The closed gaps cover $H$. For example, in the coordinate from the first extreme to the last, cut at the parameter of any given point other than the last, placing equality on the left. A shortest crossing pair is eligible and its segment contains the point. At the last endpoint put equality on the right.

\fig{linegaps}{.99}{The sites lie at $0,1,4,6$. The left panel shows the coordinates on the hull, omitting their zero parts. On the middle gap, the cut separating the first two sites from the last two attains the length bound throughout.}

\lead{Interpolation} On a gap $ij$ write $x_t=(1-t)p_i+tp_j$ and set
\[
 \psi(x_t)=(1-t)e_i+te_j \qquad(0\le t\le1).
\]
The definitions agree at each shared endpoint and under reversal. Every value belongs to $\Delta_I$. These formulas force the whole hull map. On the plane the composition with $R$ is constant on each fiber of the projection. We claim uniqueness only on $H$.

\lead{Equality on a gap} Put $d=b_{ij}=|p_i-p_j|$. Section~\ref{sec:triangle} gives $|f_D(i)-f_D(j)|\le d$ for every cut. For $D=\{k:b_{ik}<d\}$ the nearest opposite distance is $d$ at both $i$ and $j$. Indeed $j$ is outside, and every $k$ inside satisfies $b_{jk}=d$ by ultrametricity. Thus $f_D(i)-f_D(j)=d$, which yields
\[
 N_b(\psi(x_s)-\psi(x_t))=|s-t|N_b(e_i-e_j)=|s-t|d=|x_s-x_t|.
\]
The closed-cover argument on page~\pageref{sec:transfer} now gives the bound one on $H$. Projection gives the same bound on the entire plane. The cut chosen on any one gap attains equality there, so the constant cannot decrease. Since $1\le K$, this proves Theorem~\ref{thm:main} in the remaining case.\hfill$\square$

\clearpage
\section{Group potentials and the Steiner ratio}\label{sec:app}
We use the group charges and tree sum of \cite[eqs.~(4) and (21)]{project}. Theorem~\ref{thm:main} fixes the common coordinates before we choose the groups or the network.

\subsection{Restriction to the placed sites}
Let $\lambda$ be a positive ultrametric on a finite set $J$. Place a nonempty subset $I\subseteq J$ at sites $p_i$ with $|p_i-p_j|\ge\lambda_{ij}$. For $|I|\ge2$ the chain inequality gives $\lambda_{ij}\le b_{ij}$ for the planar bottleneck $b$. Hence every $\lambda$-tight pair is eligible. A signed potential on $J$ restricts to compatible data on $I$ by Section~\ref{sec:triangle}. Corollary~\ref{cor:compat} therefore applies with the same $\phi$ for all groups. For one placed label use its constant unit coordinate.

At height $t$ write $\Ct$ for the classes of $\lambda_{ij}\le t$ on $J$ and $C_i(t)$ for the class of $i$. Set
\[
 H=\int_0^\infty (|\Ct|-1)\dd t,\qquad
 \tau_C(B)=
 \begin{cases}0&C\cap B=\varnothing,\\
 1&C\subseteq B,\\
 1/2&\text{otherwise}.\end{cases}
\]
For $B\subseteq J$ define the scalar charge $p_B(i)$ and its extension $P_B$ by
\begin{equation}\label{eq:charge}
 p_B(i)=-\int_0^\infty\ \sum_{\substack{C\in\Ct\\ C\ne C_i(t)}}\tau_C(B)\dd t,
 \qquad P_B(x)=\sum_{i\in I}p_B(i)\phi_i(x).
\end{equation}
For a proper nonempty $B$ the signed potential at $i$ is $\int_0^\infty(\tau_{C_i(t)}(B)-1/2)\dd t$. The integrand vanishes once the class meets both sides. Subtracting this potential from $p_B(i)$ leaves a constant independent of $i$. Since $\sum_i\phi_i=1$, we get $\Lip(P_B)\le K$. The exceptional groups give $P_\varnothing=0$ and $P_J=-H$.

For each class $C$, the value of $\tau_C$ on a union is at most the sum of its values. Indeed, if the union covers $C$, either one group covers it or at least two groups contribute a half each. Negation and the common convex combination give
\begin{equation}\label{eq:branch}
 P_{\bigcup_r B_r}(x)\ \ge\ \sum_r P_{B_r}(x).
\end{equation}
This holds even for overlapping groups. The tight-edge traces agree with \cite[Section~4]{project}.

\subsection{Telescoping along a tree}
Assign a partition $B_1,\ldots,B_m$ of $J$ to points $x_r$ on a connected network of length $L$. Subdivide and prune to a tree as on page~\pageref{sec:ratio}. Use zero-length leaves for coincident or internal contacts. For $m\ge2$ root at a nonleaf, inserting one if necessary. Write $B_v$ for the union of descendant groups. On $u\to v$ the potential increase $P_{B_v}(v)-P_{B_v}(u)$ is at most $K|u-v|$. Summing and collecting terms at each vertex gives
\begin{equation}\label{eq:network}
 KL\ \ge\ H+\sum_r P_{B_r}(x_r)
 +\sum_{u\ {\rm internal}}\left(P_{B_u}(u)-\sum_{u\to v} P_{B_v}(u)\right).
\end{equation}
The root gives $-P_J=H$. Use \eqref{eq:branch} for each parenthesis. For $m=1$ the right side is zero.

\lead{Comparison with calibrations} A calibration certifies a candidate's minimality \cite{MM,CP}. Inequality~\eqref{eq:network} bounds every competitor. Certifying a given tree also requires a matching upper bound.

\clearpage
\begingroup\linespread{1}\selectfont
\subsection{The sharp planar Steiner ratio}\label{sec:ratio}
Let $P$ consist of $n\ge2$ distinct planar sites. Write $M(P)$ for the least length of a spanning tree on these sites. For a finite family $E$ of closed segments set
\[
 W(E)=\bigcup_{[a,b]\in E}[a,b],\qquad
 \ell(E)=\sum_{[a,b]\in E}|a-b|,\qquad
 S(P)=\inf_{\substack{P\subseteq W(E)\\ W(E)\ {\rm connected}}}\ell(E).
\]
Segment endpoints may lie anywhere in the plane. The cost sums the listed lengths, including any overlap. Sites may lie in segment interiors.

\lead{Subdivision} Split the segments at all sites and at one point of each pairwise intersection, including overlaps. Intersecting segments now share a vertex. Distinct graph components would partition $W(E)$ into disjoint nonempty closed sets. Pruning the connected graph to a tree cannot raise the cost. Conversely, any such tree gives a connected union. Thus trees with arbitrary extra vertices give the same infimum.

\begin{thm}[Planar Steiner ratio]\label{thm:ratio}
Every such $P$ satisfies the Gilbert--Pollak bound~\cite{GP}
\begin{equation}\label{eq:GP}
 S(P)\ \ge\ \frac{\sqrt3}{2}\,M(P).
\end{equation}
The minimum of $S(P)/M(P)$ over all finite sets of at least two sites is $\sqrt3/2$.
\end{thm}
\begin{proof}
Take $I=J$ and $\lambda=b$. For each $t$, the edges of length at most $t$ in any MST span every class in $\Ct$. Otherwise a step of length at most $t$ could replace a longer edge on the tree path between its ends. The number of tree edges longer than $t$ is therefore $|\Ct|-1$. Integration gives $H=M(P)$.

Assign $\{i\}$ to $p_i$. Since every class other than $C_i(t)$ misses $i$, we have $p_{\{i\}}(i)=0$. Dropping the nonnegative junction terms in~\eqref{eq:network} gives $KL\ge M(P)$ for every competitor. Taking the infimum proves~\eqref{eq:GP}.

For a unit equilateral triangle $M=2$ and the three spokes from its center have total length $\sqrt3$. Thus equality holds, and $M(P)>0$ gives the minimum ratio.
\end{proof}

\begin{cor}[A bound from the square mixture]\label{cor:square}
For the unit square, \mbox{$S(P)\ge 6/\sqrt5>\sqrt7$}.
\end{cor}
\begin{proof}
For any $P$, suppose a probability field takes $p_i$ to $e_i$ and has cut-norm Lipschitz bound $C>0$. The same bound holds for every $P_B$, since a nonconstant charge in~\eqref{eq:charge} differs from a signed cut by a constant. The union inequality~\eqref{eq:branch} still holds. Using $C$ in the tree sum gives $S(P)\ge M(P)/C$. For the square, three sides realize $M(P)=3$. Apply Proposition~\ref{prop:square} with $C=\sqrt5/2$ and use $36/5>7$.
\end{proof}

\fig{networks}{.76}{Subdivision at a site and a crossing (left). An MST and an optimal network for a unit equilateral triangle (middle and right).}

\endgroup
\clearpage
\subsection{Junctions and marked points}\label{sec:marks}
\lead{Junction slack} Let the $n\ge3$ sites be the leaves of a trivalent tree. Root it at a junction. At each junction $u$ write $D_1(u),D_2(u),D_3(u)$ for the incident leaf sets and put $\phi_C(u)=\sum_{i\in C}\phi_i(u)$. For child groups $A,B$ the contribution of a class $C$ is governed by
\[
 \tau_C(A)+\tau_C(B)-\tau_C(A\cup B)
 =\begin{cases}
 1/2& C\text{ meets } A,B\text{ and }J\setminus(A\cup B),\\
 0&\text{otherwise}.
 \end{cases}
\]
If $C$ meets both child groups, two halves sum to one. The union contributes one if it covers $C$, and a half otherwise. If $C$ misses a child group there is no excess. At the root the excess is again $1/2$ precisely when all three groups meet $C$. In \eqref{eq:charge} the class is omitted for $i\in C$. Its excess is therefore multiplied by the mass $1-\phi_C(u)$ outside it. Equation~\eqref{eq:network} gives
\begin{equation}\label{eq:slack}
 L\ge\frac{\sqrt3}{2}\bigl(M(P)+\Gamma\bigr),\qquad
 \Gamma=\frac12\int_0^\infty\sum_u
 \sum_{\substack{C\in\Ct\\ C\cap D_j(u)\ne\varnothing\ (j=1,2,3)}}
 (1-\phi_C(u))\dd t .
\end{equation}
The sum runs over junctions. If all off-diagonal bottleneck distances agree, each class is a singleton or the whole set, so $\Gamma=0$. This term alone does not yield the alternating-sum correction in \cite{Ke}.

\lead{A mark on an eligible edge} Write $V=A\cup\{v\}$ with $v\notin A$. Let $uv$ be eligible in $V$, with $u\in A$, and take any $z\in[u,v]$. Put $d=|u-v|$, $r=|z-v|$ and $\delta=\min_{w\in A}|v-w|$. Assign the singleton $\{v\}$ to $z$ and the other singletons to their own sites. The class of $v$ is a singleton up to height $\delta$ and joins the class of $u$ at $d$. Thus
\[
 p_{\{v\}}(u)=-\delta-\tfrac12(d-\delta),\qquad
 P_{\{v\}}(z)=\frac rd\,p_{\{v\}}(u)=-\frac{r(d+\delta)}{2d}.
\]
The second identity uses the prescribed affine trace and $p_{\{v\}}(v)=0$. A second assignment places $\{v\}$ at a nearest neighbor $w\in A$, alongside $\{w\}$. The charge is then $-\delta$. Both assignments in \eqref{eq:network} apply to any network through $A\cup\{z\}$, so
\begin{equation}\label{eq:mark}
 L\ge \frac{\sqrt3}{2}\left(M(V)-\min\left\{\delta,\frac{r(d+\delta)}{2d}\right\}\right).
\end{equation}
The two bounds agree at $r=2d\delta/(d+\delta)$. The trace gives the stronger bound closer to $v$, including the endpoint $r=0$.

\lead{Marks on a positive disk} Compute the bottleneck metric $b$ on \emph{all} corners using intrinsic distances. For a nonempty set $R$ of marked corners, assign each label to a nearest member of $R$ under $b$, breaking ties by a fixed order. Apply \eqref{eq:network} intrinsically with Theorem~\ref{thm:disk}. A class meeting $R$ sends every member to a representative inside it, so it incurs no charge. In a class missing $R$ all members have the same distances to every mark by ultrametricity. They choose one representative and incur one unit in total. What remains at each height is the number of classes meeting $R$ minus one. Let $S_X(R)$ denote the infimum of lengths of finite networks joining $R$ in the disk $X$, with each edge charged its intrinsic distance. Integration gives
\[
 S_X(R)\ge \frac{\sqrt3}{2}\,\operatorname{MST}(R,b|_{R\times R}).
\]
This recovers the positive disk case of \cite[Theorem~2]{Hen}.

\lead{Equality} The sign of $\Gamma$ alone does not classify equality or prove strictness for all full trees with more than three leaves. Both questions require further analysis of the edge and junction bounds.

\clearpage
\phantomsection\label{sec:references}
\pdfbookmark[1]{References}{references}
\begingroup
\renewcommand{\refname}{References}
\titleformat{\section}{\bfseries\Large}{}{0pt}{}
\titlespacing*{\section}{0pt}{8pt}{8pt}

\endgroup

\appendix
\clearpage
\section{What the Lean proofs establish}\label{sec:verification}
The \href{\LeanReleaseURL}{Lean formalization}~\cite{TongLean} uses Lean 4.19.0 and Mathlib \texttt{v4.19.0}. Names are relative to \texttt{UltrametricPotentials}. The guide covers the plane (p.~\pageref{sec:leanplane}), networks (p.~\pageref{sec:leannetwork}), kernel replay (p.~\pageref{sec:replay}), polygon comparison (p.~\pageref{sec:leanwolenski}), finite transport (p.~\pageref{sec:leantransport}) and the square (p.~\pageref{sec:leansquare}).

\medskip
\begingroup\small\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}p{.33\linewidth}>{\raggedright\arraybackslash}p{.615\linewidth}@{}}
\toprule
{\textbf{Manuscript result}}&{\textbf{Lean declaration and scope}}\\
\midrule
Proposition~\ref{prop:norm} and Corollary~\ref{cor:compat} & \texttt{cluster\_partition\_identity} and \texttt{compatible\_bound} apply to any finite positive ultrametric with at least two labels and vectors of total mass zero.\\[3pt]
Proposition~\ref{prop:transport} & \texttt{Transport.proposition\_2\_4} gives both lower bounds. See page~\pageref{sec:leantransport} for the exact gap.\\[3pt]
Section~\ref{sec:triangle} and sharpness & \texttt{Tight.tight\_triangle} proves the simultaneous bound and side traces on a tight face. \texttt{Tight.Equilateral.sharp\_example} attains the constant in the equilateral case.\\[3pt]
Lemma~\ref{lem:extend} & \texttt{Intrinsic.polygon\_extension} handles finite sets. For arbitrary sets containing all corners use \texttt{Intrinsic.disk\_extension\_set} with \texttt{Intrinsic.Polygon.mesh}.\\[3pt]
Corollary~\ref{cor:polygon} & \texttt{Wolenski.corollary\_4\_2} gives the extension from a filled polygon. See page~\pageref{sec:leanwolenski} for both planar conjectures.\\[3pt]
Theorem~\ref{thm:disk} & The proof includes selection, averaging and induction. It gives one probability map on each admissible quotient with all tight boundary traces.\\[3pt]
Theorem~\ref{thm:main} & \texttt{theorem11} proves \texttt{Theorem11} for every injective placement of at least two sites, with all traces and cuts.\\[3pt]
Theorem~\ref{thm:ratio} & \texttt{Network.explicit\_bound} states the geometric inequality. \texttt{Network.steiner\_ratio} gives the attained minimum.\\
\bottomrule
\end{tabular}
\endgroup

\subsection*{Intrinsic extension on the abstract disk}
In \texttt{Intrinsic.Polygon} a finite family of closed cells develops isometrically cell by cell onto convex sets. The distance is the infimum of lengths of broken lines whose steps lie in cells. The cells form a tree with compact convex intersections separating the branches. At a shared point outside the marks the two cells develop on opposite sides of a line and share a neighborhood in that line.

For a positive recursive triangulation, the walk quotient on page~\pageref{sec:realization} supplies these data. Unrelated points may have the same development. Lean derives the seam distance formula, \cat{} comparison, local flatness and the intermediate-corner property. For the fan obstruction see page~\pageref{sec:additions}.

\lead{Proof correspondence} In the \texttt{Intrinsic} namespace, \texttt{radial\_source} gives the subdivision in Section~\ref{sec:sweep}, \texttt{budget\_split} is \eqref{eq:cancel}, and \texttt{active\_comparison} gives \eqref{eq:strict}. The averaging argument is \texttt{average\_descent}. The declarations \texttt{one\_point} and \texttt{extend\_set} complete the extension.

\lead{Two extension problems} The target of Lemma~\ref{lem:extend} is a compact \cat{} space. In Section~\ref{sec:mix} it is a product of disks. The norm $N_b$ on probability differences need not give a \cat{} target. Constructing probability coordinates with all required traces is the additional assertion of Theorem~\ref{thm:disk}.

\clearpage
\subsection*{From abstract faces to a selected disk}
\pdfbookmark[2]{From abstract faces to a selected disk}{lean-realization}
The following results from Sections~\ref{sec:limits}--\ref{sec:station} use the \texttt{Moments} namespace. In Lean the last active index is $n$ and the corner count is $n+1$. The manuscript uses $n$ for the count. A \texttt{Present.Pattern} recursively subdivides the interval of indices at the triangle incident to its base. The only geometric input to the positive realization theorem is strict positivity of the ordered face areas.

\medskip
\begingroup\small\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.295\linewidth}>{\raggedright\arraybackslash}p{.655\linewidth}@{}}
\toprule
{\textbf{Step in the argument}} & {\textbf{Formal statement and hypotheses}}\\
\midrule
Uniform change of metric, p.~\pageref{sec:limits} & \texttt{Collapse.section\_5\_1\_bound} gives $2F\epsilon$ on the fixed abstract domain. \texttt{Collapse.Boundary.quotient\_bound} compares the corresponding images in both quotients.\\[4pt]
Compactness and selection & \texttt{Present.section\_5\_1\_compact} allows zero-area faces. \texttt{Present.exists\_selected} requires a nonempty family and produces a global minimum with the stated tie-break.\\[4pt]
Intrinsic realization, p.~\pageref{sec:realization} & \texttt{Realize.positive\_realization} constructs the development, marks, faces and triangulation on the original quotient. It proves \texttt{Indexed}, \texttt{Present.Matches}, equality of the corner tables, compactness and \cat{} comparison.\\[4pt]
Topology and incidence & \texttt{Realize.Model.materialHomeomorph} identifies the abstract simplicial union with the metric space. \texttt{Realize.Model.face\_count} verifies that every abstract face remains distinct.\\[4pt]
Degenerate faces, p.~\pageref{sec:reduction} & \texttt{Reduce.finite\_reduction} proves termination. \texttt{Reduce.section\_5\_1\_disk} transfers solutions of the required positive cases to the quotient with unchanged bound and all tight boundary traces.\\
\bottomrule
\end{tabular}
\endgroup
\par\medskip
\lead{What the reduction assumes} In \texttt{Reduce.MetricCases}, the prescribed values lie in a metric target with a reversible constant-speed interpolation. The lower bounds are symmetric and ultrametric, and the target distances are bounded by the Lipschitz constant times those bounds. The hypothesis supplies solutions for admissible positive presentations of at most the original size drawn from the given data. It can include a positive polygon with the full number of corners. The completed induction supplies this input on page~\pageref{sec:leanproduct}.

\lead{Checks at the limits of the hypotheses} The example \texttt{Present.FlatLimit.not\_compact} excludes the strictly positive family from the compactness claim. In the fan on page~\pageref{sec:realization}, {\fontsize{10.4}{12}\selectfont\texttt{Realize.Overlap.same\_image}} and {\fontsize{10.4}{12}\selectfont\texttt{Realize.Overlap.overlapping\_interiors}} verify exact overlap of the developed triangles and strict separation of their centroids. The flip example \texttt{Reduce.Check.nonmaximal\_edge} shows that choosing a shorter edge can increase the sum of flat perimeters.

\lead{What selection gives} With positive weights, at least four corners and symmetric ultrametric lower bounds, \texttt{Realize.selected\_alternative} produces a selected presentation with a zero-area face or a visible tight diagonal. For a positive minimum, the conditional construction on page~\pageref{sec:leanglue} then supplies a coordinate map.

\lead{Compactness with prescribed values} The uniform bound for distances makes every fixed pair test continuous in the placement. On page~\pageref{sec:leanaverage} this gives a compact space of pairs of placements and fields with the input traces. Descent identifies its image with the good family, including collapsed disks.

\clearpage
\phantomsection\label{sec:leanminimum}
\subsection*{From a local minimum to an active diagonal}
\pdfbookmark[2]{From a local minimum to an active diagonal}{lean-minimum}
Let $Z$ be a positive selected minimum. The proof of \texttt{Realize.positive\_comparisons} constructs the indexed disk internally. Its hypothesis \texttt{Present.Winner} records feasibility and the global comparison, including the tie-break. This comparison applies to every feasible placement after root normalization.

\lead{Two consequences} On the fixed triangulation one obtains \texttt{Vary.LocalMinimum}. Under affine changes on each face, \texttt{Realize.Model.affine\_table} identifies the two distance tables. Comparing triangulations gives \texttt{Perturb.Selected}, the test against feasible positive fans at the same root. Both follow from a single selected presentation.

\medskip
\begingroup\small\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.315\linewidth}>{\raggedright\arraybackslash}p{.635\linewidth}@{}}
\toprule
{\textbf{Step in Section~\ref{sec:min}}}&{\textbf{Declaration in \texttt{Moments} and conclusion}}\\
\midrule
Transported walks, pp.~\pageref{sec:walks}--\pageref{sec:transport} & \texttt{Vary.placement\_unique} gives the affine placement on the mesh. \texttt{Vary.slope\_split} cancels the crossing velocity. \texttt{Vary.energy\_major} proves a first-order upper comparison along each test motion.\\[4pt]
Equilibrium, \eqref{eq:stress} & \texttt{Vary.equilibrium\_at\_minimum} gives the stress, the visibility law and the multiplier signs from local minimality when all diagonals are slack.\\[4pt]
Lemma~\ref{lem:moments} and its consequence & \texttt{lemma\_5\_1} puts every angle in $(0,\pi)$. \texttt{Vary.angles\_and\_sides} also proves tightness of all sides under the preceding hypotheses.\\[4pt]
Lemma~\ref{lem:stress} and the fan variation & \texttt{lemma\_5\_2} proves the sign of the stress form. \texttt{Perturb.section\_5\_4} shortens $02$ while preserving boundary and other fan lengths.\\[4pt]
Selected minimum, at least four corners & \texttt{Realize.positive\_active} forces a tight diagonal for positive weights. With symmetric ultrametric bounds, \texttt{Realize.positive\_visible} proves straightness and avoidance of the whole boundary by the open chord.\\
\bottomrule
\end{tabular}
\endgroup
\par\medskip
\lead{Which derivative is needed} In Section~\ref{sec:station} the fixed walks give one smooth function of the vertex positions. Lean constructs an upper bound along each test motion separately. Each bound agrees with the objective at zero, and its derivative there is the same linear form in the initial velocity. This suffices for equilibrium.

\lead{How the formal proof varies the sides} In place of a general submersion theorem, the proof opens the boundary at a nonflat corner, rescales the edges of the open chain and closes the cycle by intersecting two circles. This realizes each compatible velocity with the prescribed squared side lengths exactly linear in the motion parameter. Both signs are tested for fixed sides. For a slack side the decreasing direction gives the sign of its multiplier.

\lead{What the variational argument supplies} The last row identifies a pair of corner occurrences and a geodesic joining them. The triangulation used to select the minimum may have no face containing that pair. The result on the next page produces a triangulation in which the pair is an edge, with the same values of both selection objectives.

\lead{Two uses of the triangulation} In the variation argument the face list is fixed while the positions move. In insertion the positions are fixed while the face list changes. The descent functional $\Phi$ is used only in this second argument. It depends on the chosen target line, whereas the objective $Q$ compares the squared intrinsic distances of all pairs.

\clearpage
\phantomsection\label{sec:leaninsertion}
\pdfbookmark[2]{From a visible diagonal to a triangulation edge}{lean-insertion}
\subsection*{From a visible diagonal to a triangulation edge}
The declarations below are in \texttt{Moments.Flip}. The input to \texttt{insert\_visible} is a positive numbered disk and a pair $i<j$ in range satisfying \texttt{VisibleDiagonal}. It requires neither a prescribed list of crossings nor a hypothesis that the development is injective. The input to the local search also requires that the diagonal be missing.

\medskip
\begingroup\small\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.271\linewidth}>{\raggedright\arraybackslash}p{.70\linewidth}@{}}
\toprule
{\textbf{Result in Section~\ref{sec:station}}}&{\textbf{Lean declaration and scope}}\\
\midrule
Lemma~\ref{lem:convexflip}, p.~\pageref{sec:flip} & \texttt{task\_A} proves convexity and the exact potential decrease. \texttt{task\_A\_realized} preserves the walk distance for every pair of points on the original material disk. \texttt{task\_A\_disk} treats the entire recursive disk.\\[5pt]
Lemma~\ref{lem:bend}, p.~\pageref{sec:bend} & \texttt{Missing.ordered} lists the crossings with the two endpoints. \texttt{Missing.positive\_crossing} and \texttt{Missing.peak} yield a strict slope drop at the first maximum. \texttt{task\_B\_realized} applies the local flip to the incident faces.\\[5pt]
Lemma~\ref{lem:finiteflip}, p.~\pageref{sec:finiteflip} & \texttt{expose\_pair} moves the cut. \texttt{task\_B} and \texttt{task\_B\_disk} give strict descent. \texttt{reachable\_minimum} gives existence. Restoring the original numbering, \texttt{every\_minimum\_contains} proves edge inclusion for each reachable minimizer.\\[5pt]
Theorem~\ref{thm:insert} & \texttt{insert\_visible} returns an \texttt{Insertion} certificate. \texttt{Insertion.traces} transfers feasibility of full boundary traces in either direction for any metric target. \texttt{selected\_insertion} applies this to a positive selected minimum under the hypotheses on page~\pageref{sec:leanminimum}.\\
\bottomrule
\end{tabular}
\endgroup
\par\medskip
\lead{Numbering and traces} In the Lean code, \texttt{Pattern} takes the largest index as its argument. A disk with $n$ corners in this paper therefore has index range $0,\ldots,n-1$ and type $\texttt{Pattern}\,(n-1)$. The predicate \texttt{ChartMap} tests the restriction to each directed boundary side, including the closing side. For the induction step one prescribes the affine trace on tight sides and the corner values on all sides.

\lead{Two metric statements} In a single replacement the material points are fixed. The initial and final numbered quotients may instead have different underlying types. To compare their corner distances, take the projection to the first quotient as a $1$-Lipschitz witness with prescribed corner values. Transfer feasibility to the second presentation. Distances in the first are then bounded by those in the second. Interchanging them proves equality.

\lead{Two examples} The declaration \texttt{Check.increasing} verifies the increase from $20$ to $28$ on page~\pageref{sec:flip}. In the five-corner example on page~\pageref{sec:bend}, \texttt{Pentagon.crossings} gives exactly the times $3/8$ and $5/8$. The declarations \texttt{Pentagon.plateau} and \texttt{Pentagon.first\_bend} check the constant height and the bend at the earlier time.

\lead{From insertion to division} An \texttt{Insertion} certificate records a route between presentations, equality of their corner tables and an actual edge in the final face set. The declaration \texttt{Insertion.divide} uses this last fact. The two pieces live in the final quotient $\widehat Z$. Theorem~\ref{thm:gluing} first constructs a map on this quotient and then transfers the prescribed outer boundary function back to $Z$.

\lead{Which distances agree} In comparing the two triangulations, equality of corner distances suffices to test which sides are tight. In comparing each piece to $\widehat Z$, the proof uses an isometry on all points. The stronger statement allows the estimate across the diagonal to use a single minimizing point on the common segment.

\clearpage
\phantomsection\label{sec:leanglue}
\pdfbookmark[2]{From a tight diagonal to a coordinate map}{lean-gluing}
\subsection*{From a tight diagonal to a coordinate map}
The declarations below are in \texttt{Moments.Flip}. The occurrence indices specify the two arcs. The map $\ell$ into the fixed label space may repeat values. Both pieces use the same probability simplex, including coordinates for labels absent on one arc.

\medskip
\begingroup\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}p{.71\linewidth}@{}}
\toprule
{\textbf{Result in Section~\ref{sec:station}}}&{\textbf{Lean declaration and scope}}\\
\midrule
Division, p.~\pageref{sec:split} &
\texttt{task\_C1} gives a \texttt{Division} at an internal edge. The two smaller positive disks cover the parent. \texttt{Division.seam} identifies the intersection, with parameters $t$ and $1-t$.\\[5pt]
Lemma~\ref{lem:seammetric}, p.~\pageref{sec:seammetric} &
\texttt{Division.left\_isometry} and \texttt{Division.right\_isometry} preserve all distances. \texttt{Division.distance\_formula} proves the minimum formula for opposite pieces.\\[5pt]
Admissibility &
\texttt{task\_C2} transfers all lower bounds and tightness of both closing sides. \texttt{Division.inherit\_bounds} also carries the boundary caps, assigning the tight length to the new side.\\[5pt]
Theorem~\ref{thm:gluing}, p.~\pageref{sec:gluing} &
\texttt{task\_C3} gives unique gluing for two fixed solutions and reversible interpolation. \texttt{glue\_coordinates} specializes this to probability vectors. \texttt{Insertion.glue\_coordinates} returns a solution on $Z$ with the entire attained boundary trace.\\[5pt]
Positive selected minimum &
\texttt{selected\_coordinates} assumes a positive selected minimum, $n\ge4$, strictly positive weights and \texttt{SmallerCoordinates}. It applies that hypothesis on both pieces and produces a coordinate map on the selected disk.\\
\bottomrule
\end{tabular}
\endgroup
\par\medskip
\lead{The induction hypothesis} Fix a positive ultrametric on at least two labels. With $n$ corner occurrences, the argument to \texttt{SmallerCoordinates} is $n-1$. For each $m<n-1$ it requires a solution on every admissible positive disk with $m+1$ corners, for every labeling by this fixed label set.

\lead{One map for all cuts} The \texttt{cuts} field of \texttt{CoordinateMap} bounds the differences of every signed potential of a single probability map by $2/\sqrt3$ times the intrinsic distance. The declarations \texttt{CoordinateMap.bound} and \texttt{CoordinateMap.continuous} recover the norm estimate and continuity of each coordinate.

\lead{An exact test} The declaration \texttt{TwoLabel.quadrilateral} constructs both maps for the quadrilateral $(0,0),(1,-1),(1,0),(0,1)$ with labels $0,1,1,1$ in order and $b_{01}=1$ on the label set. On each piece $Y$ the weights are $(1-r,r)$, where
\[
 r(x)=\min\Bigl\{1,\min_{u\in V(Y)}\bigl(\ell(u)+d_Y(x,u)\bigr)\Bigr\}.
\]
At parameter $1/3$ the glued weights are $(2/3,1/3)$ on $0\to2$ and $(1/3,2/3)$ on $3\to0$, where the arrows use corner indices.

\lead{Where selection enters} The preceding construction starts with a positive selected minimum. A flat minimum can reach a positive presentation by flips without losing a single corner. In that case the tie-break and the original boundary parameters must survive the change of triangulation. The next page explains how the proof uses this fact.

\lead{Reproduction} For the split, \texttt{SplitAudit.lean} checks 81 theorems. The checks for admissibility and gluing appear in \texttt{AdmissibleAudit.lean} and \texttt{PastingAudit.lean}, covering 81 and 63 theorems respectively. The audit of the entire induction is described on page~\pageref{sec:leanproduct}.

\clearpage
\phantomsection\label{sec:leanaverage}
\pdfbookmark[2]{From compact fields to one family of disks}{lean-average}
\subsection*{From compact fields to one family of disks}
The steps below correspond to Section~\ref{sec:domination}. Names are relative to \texttt{Moments.Flip}. Throughout, the label metric, the labels of the corner occurrences and the input side caps stay fixed. The set of required traces is \texttt{inputSides}. A different triangulation changes the domain of an abstract field, so the compactness proof treats each pattern separately.

\medskip
\begingroup\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}p{.69\linewidth}@{}}
\toprule
{\textbf{Step}} & {\textbf{Lean declaration and scope}}\\
\midrule
Probability simplex &
\texttt{task\_A1} proves compactness for the cut distance. The homeomorphism \texttt{MassVector.coordinateHomeomorph} identifies this topology with ordinary coordinate convergence.\\[5pt]
Closed constraints &
\texttt{task\_A2} proves closedness in the product topology. Each point pair or side parameter yields a separate closed test. The result \texttt{fieldPairs\_compact} gives compactness of the constrained pairs.\\[5pt]
Descent &
\texttt{task\_A3} gives a unique quotient map for each fixed abstract field. The variant \texttt{task\_A3\_weights} keeps a common vector of real coordinates for every signed cut.\\[5pt]
Good distance vectors &
\texttt{goodFamily\_compact} handles all triangulations. The image theorem \texttt{task\_A4} gives compactness of the good squared-distance vectors $\mathcal B$.\\[5pt]
Positive weights &
\texttt{winner\_solution} treats a selected minimum even with flat faces. The existence result \texttt{task\_B\_good\_minimizer} uses the smaller positive cases from page~\pageref{sec:leanglue}.\\[5pt]
Nonnegative weights &
\texttt{good\_minimum\_nonneg} gives a good global minimizer. The inequality against the original input is \texttt{good\_support\_nonneg}. Existence suffices even when some coefficients vanish.\\[5pt]
Separation &
\texttt{Averaging.strict\_separator} constructs a nonnegative separating vector. The conclusion of \texttt{good\_hull\_membership} is $q(X)\in\operatorname{conv}(\mathcal B)+\R_+^{\binom n2}$.\\[5pt]
Proposition~\ref{prop:mixture} &
\texttt{diagonal\_average} bounds the number of factors. The result \texttt{task\_C} restores every corner pair. The version \texttt{task\_C\_with\_maps} chooses actual quotient maps on the same family.\\
\bottomrule
\end{tabular}
\endgroup
\par\medskip
\lead{Why a flip may keep the same size} The proof of \texttt{shorter\_disks} uses the decrease in the number of faces to justify the induction call. On a path of flips that preserves size, \texttt{restore\_reduced} recovers the original occurrence order. The distance table survives by \texttt{reduced\_same\_table}, so \texttt{reduced\_winner} retains both minimizations. The equivalence \texttt{route\_solution\_iff} transports a solution back to the initial quotient. Occurrence indices keep the order unambiguous when labels repeat.

\lead{Two examples} The result \texttt{TraceTest.moving\_not\_closed} verifies the example on page~\pageref{sec:domination}. Its fixed field persists through the collapse. Requiring the additional trace just at the limit would exclude this field. A different map can still solve the limit problem.

For the same input, \texttt{MinimumCheck.folded\_winner} realizes every lower bound by identifying the two corners labeled one. The result \texttt{MinimumCheck.no\_positive\_winner} rules out a strictly positive selected minimum for every strictly positive coefficient vector. These checks explain both the fixed set $J$ and the need for degenerate factors.

\clearpage
\phantomsection\label{sec:leanproduct}
\pdfbookmark[2]{The product and the disk induction}{lean-product}
\subsection*{The product and the disk induction}
\lead{The actual factors} In \texttt{Moments.Realize.QuotientDisk}, the theorems \texttt{crossing} and \texttt{seam} verify the separating-edge argument on page~\pageref{sec:product}. The declarations \texttt{compact} and \texttt{cat} give compactness and the quadratic comparison on the metric quotient of each pattern. They require no sign assumption on face areas. Weak orientation enters the disk theorem through the reduction.

\lead{The weighted metric} The namespace \texttt{Intrinsic.WeightedProduct} defines a tuple type carrying the metric of Section~\ref{sec:product}. The declarations \texttt{compact}, \texttt{cat} and \texttt{seg\_apply} give compactness, comparison and the common segment parameter. The estimate \texttt{mean\_bound} uses $\sum_k\lambda_k=1$. In \texttt{Moments.Flip.ProductCheck}, the factors are a segment and a point. For weights $(1/4,3/4)$ and factor distances $(1,0)$, the mean distance is $1/4$ and the product distance is $1/2$. The first projection doubles this distance.

\lead{Extension and pullback} The remaining names are in \texttt{Moments.Flip}. For any supplied \texttt{DiskAverage}, the result \texttt{product\_geometry} supplies the compact \cat{} target and the corner inequalities. The theorem \texttt{task\_D} combines selection with extension, assuming the smaller positive cases. The result \texttt{DiskAverage.preserve\_side} holds for every nonexpanding extension of the corner data. The map \texttt{DiskAverage.blendMap} is fixed before choosing the cut. The theorem \texttt{DiskAverage.pullback} proves that its composition with the extension meets every coordinate constraint.

\lead{Closing the induction} Strong induction proves \texttt{positive\_disk\_coordinates} by applying \texttt{product\_step} for every labeling at a given size. For a triangle there is no smaller positive pattern. The proof of \texttt{disk\_solution} now invokes \texttt{Moments.Reduce.section\_5\_1\_disk} with positive solutions available up to and including the original size.

\lead{Exact conclusion} In \texttt{DiskInduction.lean}, \texttt{disk\_coordinates} takes a numbered pattern with at least three corners, a weakly oriented placement, a positive ultrametric on at least two labels, a labeling and the inequalities \eqref{eq:adm}. It returns one continuous map satisfying \texttt{QuotientWeights} for \texttt{tightRim} and the explicit bound
\[
 N_b(\phi(x)-\phi(y))\le(2/\sqrt3)\,d_X(x,y)\qquad(x,y\in X).
\]
This is Theorem~\ref{thm:disk} with no induction hypothesis. In Section~\ref{sec:plane} the presentation is positive, but the label map can fail to be injective. The conclusion imposes the same probability vector at all corners carrying a given label.

\medskip
\begingroup\small
{\hrule height .4pt}\smallskip
\lead{Checks for the disk induction} The six reports below cover the steps from compactness to the disk theorem. The numbered tasks here belong to Sections~\ref{sec:domination} and~\ref{sec:product}.

\smallskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
{\textbf{Audit files}} & {\textbf{Scope}} & {\textbf{Declarations}}\\
\midrule
\texttt{SimplexAudit}, \texttt{FieldAudit} & Compact fields & $23+64$\\
\texttt{DescentAudit}, \texttt{GoodMinimumAudit} & Quotients and minima & $59+54$\\
\texttt{AverageAudit}, \texttt{ProductAudit} & Averaging and induction & $63+94$\\
\bottomrule
\end{tabular*}
\par\smallskip
The disk theorem uses only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The final use of the disk theorem in \texttt{Assembly.Sheet.coordinates} gives one map on each component. Compatibility of those maps under planar development is an additional step, proved on page~\pageref{sec:transfer}.\par
\endgroup

\clearpage
\phantomsection\label{sec:leanplane}
\pdfbookmark[2]{From the disk theorem to the plane}{lean-plane}
\subsection*{From the disk theorem to the plane}
The seven steps in Section~\ref{sec:plane} use one bottleneck table. The first column gives the short names of the principal declarations. Each row also names the file that prints the statements and their axiom dependencies, with the number of distinct declarations audited there.

\medskip
\begingroup\small\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.35\linewidth}>{\raggedright\arraybackslash}p{.62\linewidth}@{}}
\toprule
{\textbf{Declaration and audit}} & {\textbf{Mathematical content}}\\
\midrule
\texttt{EligibleGraph.task\_E1}\newline
\texttt{EligibleAudit.lean}\enspace(63) &
Eligible paths preserve connectivity at every length threshold. The closed diameter disk excludes all third sites. The lemma \texttt{EligibleGraph.forced\_pair} forces both endpoints in the covering cell.\\ \addlinespace[5pt]
\texttt{Delaunay.task\_E2}\newline
\texttt{PlaneAudit.lean}\enspace(88) &
A noncollinear triple suffices. The perturbation in \texttt{Delaunay.generic\_refinement} preserves the sites and supplies a triangulation containing every eligible edge (page~\pageref{sec:lift}).\\ \addlinespace[5pt]
\texttt{Dual.task\_E3}\newline
\texttt{DualAudit.lean}\enspace(78) &
\texttt{Dual.lower\_link} and \texttt{Dual.potential} prove \eqref{eq:primal}. The theorem \texttt{Dual.Current.unique} compares signed crossings for walks with the same endpoints. Every retained edge is a bridge.\\ \addlinespace[5pt]
\texttt{Assembly.task\_E4}\newline
\texttt{TreeAudit.lean}\enspace(101) &
In \texttt{Assembly.Sheet}, the lemmas \texttt{adj\_iff}, \texttt{rim\_iff} and \texttt{mark\_iff} identify the paired sides, the boundary and the corner identifications. The disk theorem gives \texttt{coordinates} on each sheet (page~\pageref{sec:treesheet}).\\ \addlinespace[5pt]
\texttt{Hull.task\_E5}\newline
\texttt{HullAudit.lean}\enspace(69) &
\texttt{Hull.Family.compatible} proves agreement on all intersections. The result \texttt{Hull.segment\_bound} propagates the face estimate. The glued hull map is unique for the given family.\\ \addlinespace[5pt]
\texttt{Hull.task\_E6}\newline
\texttt{ProjectionAudit.lean}\enspace(49) &
Nearest-point projection gives a nonexpanding retraction. The theorem \texttt{Hull.plane\_iff\_hull} transfers a solution in either direction for a specified table (page~\pageref{sec:transfer}).\\ \addlinespace[5pt]
\texttt{Collinear.task\_E7}\newline
\texttt{LineAudit.lean}\enspace(47) &
\texttt{Collinear.eligible\_iff\_gap} identifies the prescribed segments. In the same namespace \texttt{simultaneous} gives the bound one on the plane and \texttt{gap\_saturation} gives a witnessing cut per gap (page~\pageref{sec:gaps}).\\
\bottomrule
\end{tabular}
\endgroup

\medskip
\lead{Two checks on gluing} For the unit square, \texttt{Hull.square\_glued} checks agreement on the entire ineligible diagonal. In \texttt{Hull.spoke\_glued}, the two faces along an eligible spoke lie in different components. Both parametrizations give the same affine vector for every parameter. These checks test different reasons for agreement.

\lead{Which metric is used} Lean uses the product topology on $\R\times\R$, and the Euclidean formula for lengths. In \texttt{Hull.product\_counterexample}, projecting $(1,1)$ onto the segment from $(0,0)$ to $(2,1)$ gives $(6/5,3/5)$. The squared Euclidean distance to the origin falls from $2$ to $9/5$, while the maximum coordinate distance rises from $1$ to $6/5$. The latter metric could not justify the projection step.

\lead{A check on interpolation} In \texttt{Collinear.vertical\_extension} the three sites in Lean index order are $(2,1),(2,4),(2,-1)$. The exterior point $(7,5/2)$ projects to the midpoint of the first two. The same map assigns it $(e_0+e_1)/2$ and satisfies the bound one for every cut.

\clearpage
\phantomsection\label{sec:leanaudit}
\pdfbookmark[2]{The extension theorem and its use at contacts}{lean-audit}
\subsection*{The extension theorem and its use at contacts}
\lead{Quantifiers} The proposition \texttt{Theorem11} uses \texttt{Fin n} for $I$. Given $n\ge2$ and an injective placement $p$, its conclusion is
\[
 \exists b,\quad \mathtt{IsBottleneck}(p,b)\ \land\
 \exists\phi,\quad \mathtt{IsExtension}(p,b,\phi).
\]
The definition of \texttt{IsBottleneck} requires $b_{ij}\ge0$ and, for every $s\ge0$, the equivalence between $b_{ij}^2\le s$ and reachability by steps of squared Euclidean length at most $s$. The empty path handles $i=j$. This is the threshold form of \eqref{eq:b}. The result \texttt{exists\_unique\_bottleneck} gives existence and uniqueness.

The fields of \texttt{IsExtension} assert continuity in each coordinate, nonnegativity, total mass one, all vertex values, all eligible traces and all cut bounds. The same $\phi$ precedes the quantifiers over pairs, parameters, cuts and evaluation points. Eligibility tests distinctness and equality of squared lengths. The potentials use ordinary lengths with the signs and factor $1/2$ in \eqref{eq:b}. The estimate is
\[
 3\big(F_D(x)-F_D(y)\big)^2\le 4\,\mathtt{distSq}(x,y),
 \qquad \mathtt{distSq}(x,y)=\sum_{k=1}^2(x_k-y_k)^2 .
\]
The result \texttt{cut\_bound\_iff} converts this to \eqref{eq:main}. The declaration \texttt{theorem11\_explicit} gives the expanded conclusion with ordinary Euclidean lengths and continuity into the finite product. The version \texttt{theorem11\_fixed} accepts any table satisfying the specification.

\lead{Proof entry point} The implication from \texttt{Hull.CollinearHull} to \texttt{Theorem11} already includes the noncollinear proof and projection. Applying it to the gap construction gives the full theorem. Both examples below check against the original proposition.
\begin{flushleft}
\begingroup\small\ttfamily
import SectionSeven\\
open UltrametricPotentials\\
example : Theorem11 := theorem11\\
example : Theorem11 :=\\
\hspace*{1.2em}Hull.theorem11\_iff\_collinear\_hull.mpr Collinear.task\_E7\\
\#print axioms UltrametricPotentials.theorem11
\endgroup
\end{flushleft}
The original target in \texttt{Theorem11.lean} is unchanged. The proof in \texttt{Theorem11Proof.lean} assumes no triangulation, disk, projection or collinearity hypothesis.

\subsection*{What the coordinates preserve}
Let $q=(q_k)$ list the placed sites and let $\iota(k)$ be the label of $q_k$ in $J$. The theorem \texttt{Network.placed} first selects the planar bottleneck of $q$ and one extension $\phi$. It then gives all group functions at once. In the notation of \eqref{eq:charge} its field is
\[
 \mathtt{mix}(\lambda,\iota,\phi)(B,x)
   = \sum_k p_B(\iota(k))\,\phi_k(x).
\]
The structure \texttt{Network.Law} records the empty and full values, superadditivity and the one-sided estimate $P_B(y)-P_B(x)\le Kd(x,y)$. The result \texttt{Law.absolute} recovers the absolute bound by symmetry. The contact positions and the network are quantified only after this choice of field.

The lemma \texttt{restricted\_law} takes a table and a field satisfying the extension specification. In \texttt{network\_bound}, Lean obtains both from \texttt{theorem11} for the original sites. Thus Theorem~\ref{thm:ratio} requires only the sites, their distinctness and the size bound.

\clearpage
\phantomsection\label{sec:leannetwork}
\pdfbookmark[2]{The network proof in Lean}{lean-network}
\subsection*{The network proof in Lean}
The module \texttt{SectionSeven.lean} imports the network proofs. All names on this page are relative to \texttt{UltrametricPotentials.Network}. The report \texttt{network-audit-output.txt} records the main statements and the axiom dependencies of 161 declarations, including 113 theorems.

\lead{Exact sums over heights} Let $0=r_0<r_1<\cdots<r_s$ list zero and all distinct positive ultrametric distances. For $r_{j-1}\le t<r_j$, membership in the class of $i$ is equivalent to $\lambda_{ik}<r_j$. At and above $r_s$ there is one class. The declarations \texttt{cell\_interval} and \texttt{partition\_time} justify using \texttt{areaSum} for the integrals of Section~\ref{sec:app}. In particular, for every pair $i,k$ the identity behind the calculation is
\[
 \sum_{j=1}^s (r_j-r_{j-1})\,\mathbf1_{\{r_j\le\lambda_{ik}\}}=\lambda_{ik}.
\]
The theorem \texttt{layer} proves this identity. The sums compute the integrals exactly.

\medskip
\begingroup\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.345\linewidth}>{\raggedright\arraybackslash}p{.616\linewidth}@{}}
\toprule
{\textbf{Step and declarations}} & {\textbf{Content checked in Lean}}\\
\midrule
\eqref{eq:charge} and \eqref{eq:branch}\newline
\texttt{signed\_sum}, \texttt{offset}\newline
\texttt{mix\_trace}, \texttt{Law.branch} &
The charge differs from the signed potential by a constant independent of the label. The trace on a tight pair is affine, and the union inequality holds for any finite family.\\ \addlinespace[5pt]
\eqref{eq:network} and contacts\newline
\texttt{network\_with\_slack}\newline
\texttt{contact}, \texttt{wire\_contact} &
A parent function gives the exact sum over internal vertices, with nonnegative terms under the child-union rule. The contact bound also handles repeated assignments at the same point.\\ \addlinespace[5pt]
Minimum spanning trees\newline
\texttt{prim}, \texttt{plane\_mst}\newline
\texttt{mst\_threshold} &
An attaining tree has weight $H$. At $t\ge0$, \texttt{mst\_components} gives the classes $\Ct$ in each MST, hence $|\Ct|-1$ edges longer than $t$.\\ \addlinespace[5pt]
\eqref{eq:GP} and sharpness\newline
\texttt{gilbert\_pollak}, \texttt{sharp}\newline
\texttt{steiner\_ratio} &
Singleton contacts at their own sites have zero charge. Taking the infimum gives \eqref{eq:GP}. Positivity of $M$ permits division, and the unit equilateral triangle attains the lower bound.\\ \addlinespace[5pt]
\eqref{eq:slack}\enspace \texttt{junction}\newline
\texttt{trivalent}, \texttt{correction\_flat} &
The data in \texttt{ForkData} specify the root, child groups and terminal positions. The sum of the junction terms is nonnegative and vanishes when there is a single positive scale.\\ \addlinespace[5pt]
\eqref{eq:mark}\enspace \texttt{marked\_edge}\newline
\texttt{marked\_segment} &
Both assignments hold for the same network. The geometric version quantifies over the entire closed segment, including its endpoints.\\ \addlinespace[5pt]
Marks on a positive disk\newline
\texttt{marked\_charges}\newline
\texttt{disk\_marks} &
The bottleneck table is chosen on all corners before the nonempty marked subset is specified. The MST uses the restriction of that table. The network cost uses intrinsic distances.\\
\bottomrule
\end{tabular}
\endgroup

\medskip
\lead{The three network models} In \texttt{NetPaths.lean}, \texttt{paths\_iff} equates the cut condition \texttt{Spans} with undirected paths between all terminals. The theorem \texttt{steiner\_trees} gives the same infimum over trees on finite supersets of the terminals. In \texttt{NetSubdivision.lean}, \texttt{distribute} handles a connected segment union with arbitrary intersections. It produces a spanning graph of no greater length. The reverse construction \texttt{geometric\_tree} and the equality \texttt{geometric\_eq} complete the comparison with $S(P)$ on page~\pageref{sec:ratio}.

\clearpage
\phantomsection\label{sec:replay}
\pdfbookmark[2]{The geometric statement and the audit}{lean-replay}
\subsection*{The geometric statement and the audit}
\lead{Formal target} Start with \texttt{Network.explicit\_bound} in \texttt{SectionSeven.lean}. Its statement uses only standard Lean and Mathlib definitions. It takes $n\ge2$ and an injection $p\colon\{0,\ldots,n-1\}\to\R\times\R$. It writes the distance directly as $d(x,y)=\sqrt{(x_1-y_1)^2+(x_2-y_2)^2}$. In mathematical notation its conclusion is
\[
 \exists L>0,\quad L=\min\mathcal M_p
 \quad\text{and}\quad \frac{\sqrt3}{2}L\le\inf\mathcal S_p .
\]
Here $\mathcal M_p$ consists of sums $\sum_{(i,j)\in F}d(p_i,p_j)$ over finite edge sets on the labels. Every two labels must be joined by a path allowing either orientation of each edge. The theorem \texttt{Network.spanning\_minimum} identifies its least element as $M(P)$.

The set $\mathcal S_p$ consists of sums $\sum_{(x,y)\in E}d(x,y)$ over finite edge sets in the plane. Their union of closed segments must contain every $p_i$ and satisfy \texttt{IsPreconnected}. The union is nonempty because it contains the sites. No minimizer for this infimum is required. The result \texttt{Network.steiner\_ratio} proves that the ratio attains its minimum over configurations.

\lead{A short check} The file \texttt{CheckDraft22.lean} continues the listing on page~\pageref{sec:leanaudit} as follows.
\begin{flushleft}
\begingroup\small\ttfamily
open UltrametricPotentials.Network\\
example \{n : Nat\} (hn : 2 <= n) (p : Sites n) (hp : Function.Injective p) :\\
\hspace*{1.2em}Real.sqrt 3 / 2 * M p <= S p := gilbert\_pollak hn p hp\\
\#check UltrametricPotentials.Network.explicit\_bound\\
\#print axioms UltrametricPotentials.Network.gilbert\_pollak\\
\#print axioms UltrametricPotentials.Network.steiner\_ratio\\
\#print axioms UltrametricPotentials.Network.explicit\_bound
\endgroup
\end{flushleft}

\lead{Reproduction} Download the source archive for \href{\LeanReleaseURL}{GitHub release v0.32.0}~\cite{TongLean}. From the extracted root, enter \texttt{ultrametric-potentials-lean/UltrametricPotentials} and run the commands below with Elan, Git, Python~3 and Bash. For further checks see pages~\pageref{sec:leanwolenski}--\pageref{sec:leansquare}.
\begin{flushleft}
\begingroup\small\ttfamily
lake update\\
lake exe cache get\\
lake build\\
lake env lean -DwarningAsError=true ../CheckDraft22.lean\\
lake env python3 ../check\_reports.py
\endgroup
\end{flushleft}

\lead{Recorded checks} In release 0.32.0 the 28 original reports cover 2,546 declarations. The polygon and transport audits cover 12 and 69 declarations, respectively. Page~\pageref{sec:leansquare} describes the additional audit.

Lean's kernel replayed 6,364 distinct constants across 367 modules over 30 external imports. The replay merged 13 duplicate entries and excluded 1,042 unsafe or partial entries. The only transitive axioms were \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The script rejects project axioms and direct references to \texttt{sorryAx}.

\lead{Scope} All 367 project modules were rebuilt from source with the installed Lean and Mathlib dependencies. All 38 outputs, including the kernel replay, matched the archived reports byte for byte. The definitions, quantifiers and correspondence with the cited problems still require independent review.

\clearpage
\phantomsection\label{sec:leanwolenski}
\pdfbookmark[2]{Planar polygon comparison in Lean}{lean-wolenski}
\subsection*{Planar polygon comparison in Lean}
The ten modules for Section~\ref{sec:unordered} use the namespace \texttt{UltrametricPotentials.Wolenski}. They start with sets in $\R^2$. In particular, no triangulation, intrinsic metric, curvature estimate or local isometry is part of the polygon input.

\lead{Which polygons are covered} In \texttt{WBoundary.lean}, \texttt{Polygon} requires a region homeomorphic to the closed square, a finite set of marks in the region and a finite cover of its frontier by straight segments. Distinct covering segments may intersect only at marks. This includes a filled simple polygon with its boundary edges and vertices. The disk hypothesis is explicit. Deriving it from a cyclic list of coordinates by the Jordan--Schoenflies theorem lies outside the formalization.

\medskip
\begingroup\small\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}>{\raggedright\arraybackslash}p{.656\linewidth}@{}}
\toprule
\textbf{Formal step}&\textbf{Result used in the proof}\\
\midrule
\texttt{Disk.full} and \texttt{Polygon.corners} &
The interior is dense. Each unmarked point has a convex neighborhood in the region.\\[3pt]
\texttt{Contracts.lift} and \texttt{no\_gap} &
A contraction transports integer labels. Connectedness then rules out a gap in a common line.\\[3pt]
\texttt{grid\_built} and \texttt{Filled.built} &
The boundary lines give a finite cover by convex cells and a recursive splitting along convex intersections.\\[3pt]
\texttt{pathDist\_eq} and \texttt{chord\_speed} &
Path length is the supremum of Euclidean chord sums over finite partitions. The resulting intrinsic distance agrees with the metric used for gluing. A contained chord has constant intrinsic speed.\\[3pt]
\texttt{restrict\_d}, \texttt{piece} and \texttt{cat} &
A retraction removes excursions across a seam. Each child retains its distances, and metric gluing yields~\eqref{eq:cn}.\\[3pt]
\texttt{pairs} and \texttt{extend} &
The least violating pair argument gives the full vertex bound. The proof then invokes \texttt{Intrinsic.intrinsic\_extension}.\\
\bottomrule
\end{tabular}
\endgroup

\medskip
\lead{What the final declarations say} In \texttt{Wolenski.lean}, \texttt{visible\_extension} tests all contained vertex chords. The stronger \texttt{corollary\_4\_2} tests only those with no intermediate mark. For planar targets \texttt{comparison\_map} gives a single map $F$ extending every prescribed value. Lean represents $F$ on the ambient plane and imposes the conclusions on the source region.

\lead{The three designated vertices} The theorem \texttt{conjecture\_1\_2} assumes the distance inequality on all vertex pairs. In \texttt{conjecture\_3\_31} the predicate \texttt{SmoothPair} tests the unbroken chords described above. Both declarations specify $x_i'=g(x_i)$. The second permits extra labels, repeated locations and one-point gluings of polygonal disks and segments. These are planar statements. The reduction from surface geometry in \cite[Proposition~3.20]{Wol} is separate.

\lead{Checks} \texttt{CheckWolenski.lean} prints four statement types and the axiom dependencies of twelve declarations, including the square and tripod examples in \texttt{WExamples.lean}. After the build on page~\pageref{sec:replay}, recompile the ten polygon modules and the nine files on page~\pageref{sec:leantransport}, then replay the library with
\begin{flushleft}
\begingroup\small\ttfamily
lake env bash verification/check.sh
\endgroup
\end{flushleft}
The file \texttt{verification/kernel-replay.txt} records the combined replay totals.

\clearpage
\phantomsection\label{sec:leantransport}
\pdfbookmark[2]{Finite Wasserstein transport in Lean}{lean-transport}
\subsection*{Finite Wasserstein transport in Lean}
The names below are relative to \texttt{UltrametricPotentials.Transport}. For the comparisons on pages~\pageref{sec:operator}--\pageref{sec:threegap}, \texttt{Probability} uses the same nonnegativity and unit mass conditions as the simplex in Section~\ref{sec:domination}. The type \texttt{WassersteinPoint} equips these weights with the transport metric while \texttt{MassVector} retains the cut metric.

\medskip
\begingroup\small\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.316\linewidth}>{\raggedright\arraybackslash}p{.64\linewidth}@{}}
\toprule
\textbf{Declaration} & \textbf{Mathematical content}\\
\midrule
\texttt{plans\_compact}, \texttt{plans\_convex}, \texttt{W1\_minimum} &
The product plan is feasible. The set of plans is compact and convex. Its continuous cost attains the infimum used to define \texttt{W1}.\\[4pt]
\texttt{W1\_triangle}, \texttt{WassersteinPoint.metric} &
Glue optimal plans through their common marginal. A zero intermediate mass forces the corresponding column and row to vanish. The remaining metric laws follow from positivity, the diagonal plan and transposition.\\[4pt]
\texttt{cutNorm\_le\_W1}, \texttt{W1\_equidistant} &
The bound holds first for every feasible plan. At constant off-diagonal distance the explicit plan \texttt{excessPlan} is optimal, including when no mass moves.\\[4pt]
\texttt{W1\_from\_vertex}, \texttt{sample\_ratio} &
A point mass at $w$ forces the cost $\sum_j b_{wj}\nu_j$. The prescribed mixture at $z$ gives the quotient $\sqrt{2-a}$.\\[4pt]
\texttt{mix\_cut}, \texttt{strict\_gap}, \texttt{half\_values} &
The gap is $a(1-a)/2$ for every $0<a<1$. At $a=1/2$ the cut norm is $5/8$ and the transport distance is $3/4$.\\
\bottomrule
\end{tabular}
\endgroup

\medskip
\lead{Two proofs of the cut value} On page~\pageref{sec:threegap} we evaluate the two cluster partitions. The file \texttt{TransportGap.lean} works directly with signed cuts. If $f(w)=f(v)$, the absolute pairing is at most $a$. Otherwise compatibility gives $|f(w)|\le a/2$ and $|f(w)-f(u)|\le (a+1)/2$. Since $|f(w)-f(v)|\le a$, the pairing is bounded in absolute value by
\[
 (1-a)a+a(1+a)/2=a(3-a)/2.
\]
The theorem \texttt{mix\_attains} gives equality for the cut $\{w\}$.

\lead{Quantifiers in Proposition~\ref{prop:transport}} The theorem \texttt{proposition\_2\_4} gives both bounds for $C\ge0$. In \texttt{ScalarUniform} the function $G$ may depend on $g$. In \texttt{W1Uniform} one probability field per configuration must satisfy all site values and eligible traces before any pair of test points is chosen. The direct proof \texttt{W1\_three\_lower} needs only three sites. It imposes no cut estimate.

\lead{Relation to the coupling proof} The theorem \texttt{W1Three\_iff\_coupled} recovers the formulation in \texttt{TraceObstruction.lean}. An optimal plan witnesses the required cost bound for every pair of points. Conversely, coupling each point to one fixed site forces its coordinates to be a probability vector. Taking the minimum over plans then gives the Wasserstein bound.

\lead{Reading the example} In \texttt{TransportGap.lean} the indices $0,1,2$ stand for $u,v,w$. The terms \texttt{vertex 2} and \texttt{mixture a} denote $\mu$ and $\nu$. For the triangle on page~\pageref{sec:threegap}, the theorem \texttt{half\_no\_extension} rules out the transport constant $2/\sqrt3$.

\lead{Audit} \texttt{CheckTransport.lean} expands the constraints and checks the statements. The audit in \texttt{verification/TransportAxioms.lean} covers 68 theorems and the metric instance. The replay includes all eight transport modules and \texttt{TraceObstruction.lean}.

\clearpage
\phantomsection\label{sec:additions}
\pdfbookmark[2]{The operator, colorings and the fan obstruction}{lean-additions}
\subsection*{The operator, colorings and the fan obstruction}
\lead{One linear operator} The definition \texttt{Operator.T} in \texttt{PositiveOperator.lean} gives~\eqref{eq:operator} as a linear map for any real normed target space. The results \texttt{at\_site}, \texttt{on\_segment}, \texttt{constants} and \texttt{convex\_constraints} describe its values and range. For scalar data \texttt{positive} gives positivity and \texttt{combination} gives the bound $K\sum_D|a_D|$ for a linear combination of signed cuts plus a constant.

The declarations \texttt{abs\_hull\_bound} and \texttt{convex\_hull\_bound} give the uniform estimate in Section~\ref{sec:operator} in terms of coefficients and of a convex hull, respectively. In \texttt{CutCombinations.lean}, \texttt{preserves\_inequality} transfers a linear inequality among cut values at all sites to the same inequality among the potentials at every point.

\lead{Separate scalar extensions} The theorem \texttt{Separate.separate\_extensions} realizes the example on page~\pageref{sec:operator}. The three singleton extensions have the required traces and global bound, yet they vanish together at $(-1,0)$. Even allowing negative coordinates with sum one cannot represent all three. The proof uses \texttt{ScalarInfimum.agrees} and \texttt{ScalarInfimum.global\_bound} for the scalar extension formula.

\lead{Vector data} For Corollary~\ref{cor:diam}, the assumption of \texttt{Diameter.bounded} reads
\[
 \forall i,j,k,l,\qquad k\ne l\quad\Longrightarrow\quad \norm{g_i-g_j}\le |p_k-p_l|.
\]
The proof transfers the bound to the bottleneck table along a chain from $k$ to $l$. It then applies the double sum estimate to the difference of the probability vectors.

\lead{Colorings} In \texttt{Coloring.simultaneous} the existential quantifier on $\phi$ precedes the number of colors, the coloring and the color distances. The predicate \texttt{Threshold} uses reachability at each scale. Consecutive steps may use different sites of the same color. The theorem \texttt{pushforward} proves Corollary~\ref{cor:colors} for every dominated positive ultrametric, including the threshold table.

\lead{Abstract disks} The three theorems in \texttt{Intrinsic.OrderFree} are \texttt{full\_map}, \texttt{three\_vertices} and \texttt{polygon\_target}. They start from the intrinsic cell structure on page~\pageref{sec:verification}, allowing overlapping sheets. The planar proof on page~\pageref{sec:leanwolenski} constructs the geometry directly from boundary segments. Both arguments use the same intrinsic extension theorem.

\lead{Omitting one corner} In \texttt{Moments.FanSix}, the results \texttt{six\_faces} and \texttt{distinct\_ends} identify the disk of Section~\ref{sec:complete}. The radial corner $o$ has index $0$ and $a_j$ has index $j+1$. For rim vertices at least three steps apart, \texttt{far} proves distance two. A piecewise affine function bounds the length of every walk from below and the path via $o$ attains the bound.

The proof of \texttt{data\_short} combines this computation with the chord bounds for closer pairs. The centroid identity in the target gives \texttt{no\_center}, hence \texttt{no\_extension}. The theorem \texttt{one\_corner\_obstruction} includes compactness and \cat{} comparison for the target, and excludes a nonexpanding extension of the data on all but one corner.

\clearpage
\phantomsection\label{sec:leansquare}
\pdfbookmark[2]{Minimum trees and the square mixture}{lean-square}
\subsection*{Minimum trees and the square mixture}
\lead{Every minimum tree} The definition \texttt{Network.IsMST} requires a spanning edge set $F$ with $n-1$ edges and Euclidean length $M(P)$. The predicate \texttt{HasEdge} allows either orientation. For distinct sites, \texttt{every\_mst\_edge} proves eligibility for each edge of any such $F$. The formal proof uses the chain of inequalities
\[
 H\le \sum_{ij\in F} b_{ij}\le\sum_{ij\in F}|p_i-p_j|=M(P)=H.
\]
The first inequality follows from the tree bound for the ultrametric. Strict inequality at even one edge in the second step is impossible.

\lead{Prescribing an edge} Conversely, \texttt{eligible\_in\_mst} begins with a specified eligible edge and extends the two-site tree while preserving equality with the height sum. The theorem \texttt{eligible\_iff\_some\_mst} gives the equivalence for pairs and \texttt{eligible\_union} identifies the unions of closed segments. Thus \texttt{theorem11\_mst} uses a single field for every edge of every MST. The equilateral example \texttt{tied\_eligible\_can\_be\_absent} gives one MST containing a given edge and another omitting it.

At each $t\ge0$, \texttt{mst\_components} identifies reachability along MST edges of length at most $t$ with reachability in the full threshold graph. The formal predicate \texttt{Reach} uses the squared threshold $t^2$. The non-strict inequality includes all ties. The theorem \texttt{sharp\_mst\_approximation} gives $M(P)\le K S(P)$ with equality for the equilateral triangle, as in Remark~\ref{rem:significance}.

\lead{The square field} In \texttt{SquareMixture}, \texttt{product\_isometry} checks the two rhombus maps of Section~\ref{sec:square}. The results \texttt{barycentric}, \texttt{supports} and \texttt{center} describe the two sets of coordinates and their average. The identity \texttt{cut\_formula} reduces the norm to half the $\ell^1$ distance. The estimate \texttt{half\_variation} groups the opposite pairs as on page~\pageref{sec:squareproof}, yielding \texttt{improved\_bound}. The declaration \texttt{extension} checks the projected field on the plane, including all eligible traces, and \texttt{attained} verifies the equality pair.

In \texttt{SquareExact.lean}, \texttt{SquareMixture.exact\_square} yields Proposition~\ref{prop:square}. It proves equality of the two distances on the field's image and uses \texttt{IsLeast} for each set of admissible Lipschitz constants. Both sets refer to the same fixed field.

\lead{From a field to a network} In \texttt{Network.field\_network\_bound}, the hypotheses on a probability field are its site values and the cut bound with $C>0$. The existing contact inequality has coefficient $K$. Applying it with distance $(C/K)|x-y|$ gives $M(P)/C\le S(P)$ without any trace assumption. The declarations \texttt{square\_mst} and \texttt{square\_bound} give $M(P)=3$ and Corollary~\ref{cor:square} for the unit square.

\lead{Further checks} After the build on page~\pageref{sec:replay}, run
\begin{flushleft}
\begingroup\small\ttfamily
lake env python3 ../check\_supplements.py\\
lake env python3 ../check\_extension.py
\endgroup
\end{flushleft}
The first script compares the reports for \texttt{Diameter}, \texttt{Coloring} and \texttt{PolygonComparison}. The second checks the two main listings and \texttt{CheckVerification.lean}, which prints 164 types and audits the axiom dependencies of 117 results. All four square modules are included in the combined replay. Bibliographical comparisons and priority are outside these checks.

\small
\begin{thebibliography}{99}
\setlength{\itemsep}{1.0pt}\setlength{\parskip}{0pt}
\bibitem{AKP} S. Alexander, V. Kapovitch and A. Petrunin. \href{https://arxiv.org/abs/1012.5636v3}{Alexandrov meets Kirszbraun}. arXiv:1012.5636v3, Theorem~5.1.
\bibitem{AP} L. Ambrosio and D. Puglisi. \href{https://arxiv.org/abs/1609.01450}{Linear extension operators between spaces of Lipschitz maps and optimal transport}. arXiv:1609.01450, Definition~2.7 and Theorem~2.14.
\bibitem{Arora} S. Arora. \href{https://doi.org/10.1145/290179.290180}{Polynomial time approximation schemes for Euclidean traveling salesman and other geometric problems}. \emph{J. ACM} \textbf{45} (1998), 753--782, Section~3.1.
\bibitem{Bar} I. Bardamov. \href{https://arxiv.org/abs/2612.20640v1}{The Steiner ratio of the Euclidean plane}. Preprint, arXiv:2612.20640v1. See the \href{https://github.com/teorth/optimizationproblems/pull/1076}{replay submission}.
\bibitem{BH} M. R. Bridson and A. Haefliger. \emph{Metric Spaces of Non-Positive Curvature}. Grundlehren der mathematischen Wissenschaften 319, Springer, 1999.
\bibitem{BDS} E. Bru\`e, S. Di Marino and F. Stra. \href{https://arxiv.org/abs/1801.07533}{Linear Lipschitz and $C^1$ extension operators through random projection}. arXiv:1801.07533, Sections~3--4.
\bibitem{CP} M. Carioni and A. Pluda. \href{https://arxiv.org/abs/1805.11397v2}{On different notions of calibrations for minimal partitions and minimal networks in $\R^2$}. arXiv:1805.11397v2.
\bibitem{tri} L. P. Chew. Constrained Delaunay triangulations. \emph{Algorithmica} \textbf{4} (1989), 97--108.
\bibitem{Wet} P. O. de Wet. \href{https://doi.org/10.5784/24-2-66}{The Steiner ratio for points on a triangular lattice}. \emph{ORiON} \textbf{24} (2008), 185--193.
\bibitem{DH} D.-Z. Du and F. K. Hwang. \href{https://doi.org/10.1007/BF01758755}{A proof of the Gilbert--Pollak conjecture on the Steiner ratio}. \emph{Algorithmica} \textbf{7} (1992), 121--135.
\bibitem{project} Gilbert--Pollak formal proof project. \href{https://github.com/cxd000369-a11y/gilbert-pollak-formal-proof/blob/8f3a60e1f8593230953048a79756d80ef225b814/paper/manuscript.pdf}{The Gilbert--Pollak Inequality: A Proof and Formal Verification}. Version 1.0.0 (2026), revision \textnormal{8f3a60e}, Sections 4, 5 and 10. \href{https://github.com/cxd000369-a11y/gilbert-pollak-formal-proof/blob/8f3a60e1f8593230953048a79756d80ef225b814/lean/GP/Problem.lean}{Lean statement}.
\bibitem{even} Gilbert--Pollak formal proof project. \href{https://github.com/cxd000369-a11y/gilbert-pollak-formal-proof/blob/7ef59bc2d01786295a6350f5c19c9527fe115df4/paper/even/GP-199.pdf}{The Gilbert--Pollak inequality for even terminal sets}. Version 2.0.0 (2026), Chinese manuscript, revision 4.1. See the \href{https://github.com/cxd000369-a11y/gilbert-pollak-formal-proof/blob/7ef59bc2d01786295a6350f5c19c9527fe115df4/docs/even/statement.md}{English statement of Theorems A, E and P}, revision \textnormal{7ef59bc}. \href{https://github.com/cxd000369-a11y/gilbert-pollak-formal-proof/blob/7ef59bc2d01786295a6350f5c19c9527fe115df4/lean/GPEven/Problem.lean}{Lean statements}.
\bibitem{GP} E. N. Gilbert and H. O. Pollak. \href{https://doi.org/10.1137/0116001}{Steiner minimal trees}. \emph{SIAM J. Appl. Math.} \textbf{16} (1968), 1--29.
\bibitem{GR} J. C. Gower and G. J. S. Ross. \href{https://academic.oup.com/jrsssc/article/18/1/54/6882518}{Minimum spanning trees and single linkage cluster analysis}. \emph{J. Roy. Statist. Soc. Ser. C} \textbf{18} (1969), 54--64.
\bibitem{He} J. He. \href{https://github.com/jeffreyhe2048/gilbert-pollak-conjecture/blob/bb283d56a510dc34237cbcacf2c32218ee3d79d9/manuscript/An_Ultrametric_Proof_of_the_Gilbert-Pollak_Conjecture.pdf}{An ultrametric proof of the Gilbert--Pollak conjecture}. Preprint, version 2 (2026).
\bibitem{Hen} A. Henriksson. \href{https://zenodo.org/records/25219998}{The Steiner ratio of the Euclidean plane is $\sqrt3/2$}. Revised preprint, version 3 (2026). See also the \href{https://github.com/ad-he-nx/gilbert-pollak-lean/tree/738705d43b74dd3577b23b6feb992b02df645be8}{proof guide and repository}. \href{https://github.com/ad-he-nx/gilbert-pollak-lean/blob/738705d43b74dd3577b23b6feb992b02df645be8/Challenge.lean}{Lean statement}.
\bibitem{IT} A. O. Ivanov and A. A. Tuzhilin. \href{https://arxiv.org/abs/1402.6079}{Du--Hwang characteristic area: Catch-22}. arXiv:1402.6079 (2014).
\bibitem{Ke} Y. Ke. \href{https://github.com/keyisi2006/gilbert-pollak/blob/6e490cdfa1712345026f90daf57c8a3799cdd0b0/paper/steiner-ratio-en.pdf}{An alternating-sum refinement of the Gilbert--Pollak inequality and its equality cases}. Version 1.0.0 (2026), revision \textnormal{6e490cd}. \href{https://github.com/keyisi2006/gilbert-pollak/blob/6e490cdfa1712345026f90daf57c8a3799cdd0b0/lean/Problem.lean}{Lean statements}.
\bibitem{LS} U. Lang and V. Schroeder. Kirszbraun's theorem and metric spaces of bounded curvature. \emph{Geom. Funct. Anal.} \textbf{7} (1997), 535--560.
\bibitem{MM} A. Marchese and A. Massaccesi. \href{https://arxiv.org/abs/1408.2696}{The Steiner tree problem revisited through rectifiable $G$-currents}. arXiv:1408.2696.
\bibitem{MV} M. Mathey-Prevot and A. Valette. \href{https://arxiv.org/abs/2110.02115}{Wasserstein distance and metric trees}. arXiv:2110.02115, Theorem~1.4.
\bibitem{McShane} E. J. McShane. \href{https://doi.org/10.1090/S0002-9904-1934-05978-0}{Extension of range of functions}. \emph{Bull. Amer. Math. Soc.} \textbf{40} (1934), 837--842.
\bibitem{RR} J. C. Rozum and L. M. Rocha. \href{https://arxiv.org/abs/2403.12705}{The ultrametric backbone is the union of all minimum spanning forests}. arXiv:2403.12705.
\bibitem{TongLean} G. Tong. \href{\LeanReleaseURL}{Lean formalization of simultaneous Lipschitz extension of ultrametric potentials}. GitHub, \texttt{cdslabamotong/ultrametric-potentials-lean}, v0.32.0 (2026), commit \href{https://github.com/cdslabamotong/ultrametric-potentials-lean/commit/c1b30a258660a8cf92170abd8895464aa675f6fc}{\texttt{c1b30a2}}.
\bibitem{Wol} F. Wolenski. \href{https://arxiv.org/abs/1808.09734v1}{Thurston's metric on Teichm\"uller space of semi-translation surfaces}. arXiv:1808.09734v1 (2018), pp.~3, 26, 31 and 40--42.
\bibitem{Zeng} J. Zeng. \href{https://hexagonmath.org/2612.01790v1}{On the Steiner ratio conjecture of Gilbert and Pollak}. Hexagon:2612.01790v1 (2026). \href{https://github.com/ji-zeng/gilbert-pollak-lean/blob/9066970ee75515b3e9d2c644b4df87c812b3e2f3/PROOF.md}{A guide to the proof of the Gilbert--Pollak inequality}. Project proof guide, Sections 2--7. \href{https://github.com/ji-zeng/gilbert-pollak-lean/blob/9066970ee75515b3e9d2c644b4df87c812b3e2f3/audit/Target.lean}{Lean statement}.
\end{thebibliography}
\end{document}